\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,left=27mm,right=27mm,top=26mm,bottom=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}

\usepackage{amsmath,amssymb,amsthm}
\usepackage[protrusion=true,expansion=false]{microtype}
\usepackage{needspace,setspace,enumitem}
\usepackage{array,booktabs,placeins}
\usepackage[dvipsnames]{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,
 urlcolor=MidnightBlue,bookmarksnumbered=true,hyperfootnotes=false]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Integral decompositions of the diagonal and retract rationality},
 pdfauthor={Nuno Filipe Cardoso},pdfsubject={R-equivalence, decompositions of the diagonal and rational parametrizations},
 pdfkeywords={R-equivalence, decomposition of the diagonal, retract rationality, rational parametrization, norm equation, specialization}}
\setlist{itemsep=2pt,topsep=4pt,parsep=0pt}
\allowdisplaybreaks[2]
\makeatletter
\renewcommand\subsubsection{\@startsection{subsubsection}{3}{\z@}%
  {-3.25ex\@plus -1ex\@minus -.2ex}%
  {-\fontdimen2\font}%
  {\normalfont\normalsize\bfseries}}
\makeatother
\newtheorem{theorem}{Theorem}[subsection]
\renewcommand{\thetheorem}{\ifnum\value{subsection}>0 \thesubsection\else\thesection\fi.\arabic{theorem}}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\introprooflink}[1]{#1}
\newcommand{\linkintroto}[1]{\def\introprooflink##1{\hyperlink{proof:#1}{##1}}}
\newtheoremstyle{introstatement}{\topsep}{\topsep}{\itshape}{}%
  {\bfseries}{.}{.5em}%
  {\thmname{#1}\thmnumber{ \introprooflink{#2}}\thmnote{ \textnormal{(#3)}}}
\theoremstyle{introstatement}
\newtheorem{introtheorem}{Theorem}[section]

\newtheorem{introcorollary}[introtheorem]{Corollary}
\newtheorem{introquestion}[introtheorem]{Question}
\makeatletter
\newenvironment{mainproof}[2]
  {\begin{proof}[\normalfont\itshape\Hy@raisedlink{\hypertarget{proof:#2}{}}Proof of #1~\ref{#2}]}
  {\end{proof}}
\makeatother
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\CC}{\mathbf C}
\newcommand{\QQ}{\mathbf Q}

\newcommand{\ZZ}{\mathbf Z}
\newcommand{\PP}{\mathbf P}
\newcommand{\Aff}{\mathbf A}
\newcommand{\FF}{\mathbf F}
\newcommand{\OO}{\mathcal O}

\newcommand{\CH}{\operatorname{CH}}
\newcommand{\DR}{D_R}
\newcommand{\DCH}{D_{\mathrm{CH}}}
\newcommand{\Dunir}{D_{\mathrm{unir}}}
\newcommand{\Tor}{\operatorname{Tor}}
\newcommand{\ind}{\operatorname{ind}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Nm}{\operatorname{N}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Br}{\operatorname{Br}}

\newcommand{\rhoodd}{\rho_R^{\mathrm{odd}}}
\numberwithin{equation}{section}
\title{\shortstack[c]{Integral decompositions of the diagonal\\and retract rationality}}
\author{Nuno Filipe Cardoso}
\date{}

\begin{document}
\maketitle
\begingroup
\renewcommand{\thefootnote}{}
\endgroup
\begin{abstract}
We construct a smooth projective threefold over \(\QQ\) with an integral decomposition of the diagonal and a degree-two unirational parametrization. Its complexification is retract irrational. This answers a question of Schreieder in the smallest possible dimension among smooth projective rationally connected complex varieties.

A \emph{witness degree} is the degree of a finite extension of the function field over which a chain of rational curves joins the generic point to a fixed point defined over the ground field. For smooth projective rationally connected complex varieties of positive dimension, the set of witness degrees is a stable birational invariant. For our complex threefold, the witness degrees and the parametrization degrees are precisely the positive even integers.

For each odd \(n\geq3\) we construct a retract irrational complex fourfold with parametrizations of degrees \(2\) and \(n\). Its least odd witness degree is \(n\), so these fourfolds represent infinitely many stable birational classes. Allowing the dimension to grow, we realize every \(N\geq2\) as the least witness degree of a complex variety with coprime parametrizations. For every \(N\geq2\), a separate construction over \(\QQ\) gives a variety whose witness and parametrization degrees are precisely the positive multiples of \(N\). We also construct a smooth fourfold \(X\) of Fano type over \(\QQ\) for which both sets on \(X^m\) equal \(2^m\ZZ_{>0}\) for every \(m\geq1\). In the arithmetic statements we choose comparison points that lift rationally to the given parametrizations. The obstructions come from Brauer classes that constrain rational chains on the special fibre.
\end{abstract}
\pagestyle{plain}
\setcounter{tocdepth}{1}
\begingroup
\normalsize
\setstretch{1.035}
\setlength{\parskip}{0pt}
\hypersetup{linktoc=page}
\makeatletter
\renewcommand{\l@section}{\@dottedtocline{1}{0pt}{1.5em}}
\makeatother
\tableofcontents
\endgroup

\clearpage
\section{Introduction}

Schreieder asked whether a smooth projective rationally connected complex variety can admit an integral decomposition of the diagonal without being stably rational~\cite[Question~11.1]{SchreiederSurvey}. We construct such a threefold. It admits a degree-two unirational parametrization but is not even retract rational.

Let \(X\) be a smooth projective rationally connected complex variety of positive dimension. Write \(K=\CC(X)\), let \(\eta_X\) be the generic point and fix \(o\in X(\CC)\). An integral Chow-theoretic decomposition of the diagonal, or \emph{integral diagonal} for short, amounts to the equality \([\eta_X]=[o_K]\) in \(\CH_0(X_K)\). Over \(\CC\) any two points of \(X\) can be joined by a chain of rational curves, so the choice of \(o\) is immaterial. Can we join \(\eta_X\) to \(o_K\) by such a chain over \(K\)?

Let \(\DR(X)\) be the set of degrees of finite extensions \(L/K\) over which such a chain exists. We call these \emph{witness degrees} (Definition~\ref{def:witness-degrees}). A chain consists of maps \(\PP^1_L\to X_L\), the value at \(\infty\) of each agreeing with the value at \(0\) of the next. Over an open subset of the cover corresponding to \(L/K\), the chain spreads out to join the covering map to the constant map with value \(o\).

For comparison, \(\DCH(X)\) records the degrees over which the Chow equality holds, and \(\Dunir(X)\) the degrees of dominant rational maps \(\PP^{\dim X}\dashrightarrow X\).

\subsection{The threefold counterexample}\label{subsec:degree-notation}

\linkintroto{thm:threefold}
\begin{introtheorem}[A threefold with only even witness degrees]\label{thm:threefold}
There is a smooth projective threefold \(X\) over \(\QQ\) with an integral diagonal and a degree-two unirational parametrization over \(\QQ\). Its complexification has
\[
 \Dunir(X_{\CC})=\DR(X_{\CC})=2\ZZ_{>0}.
\]
In particular \(X_{\CC}\) is retract irrational.
\end{introtheorem}

Joining lifts in the source of a parametrization gives a rational chain, and each chain gives a Chow relation. Thus over \(\CC\) we have
\[
 \Dunir(X)\subseteq\DR(X)\subseteq\DCH(X).
\]
The last two sets are stable birational invariants, whereas \(\Dunir\) can change under stabilization (Section~\ref{subsec:stable-degrees}). In Theorem~\ref{thm:threefold} we have \(\DCH(X_{\CC})=\ZZ_{>0}\).

Degree one in these three sets means rationality, universal \(R\)-triviality and an integral diagonal, respectively. The middle condition says that \(X(F)/R\) is a singleton for every extension \(F/\CC\) (Proposition~\ref{prop:invariance}). Stable rationality implies retract rationality, which implies universal \(R\)-triviality. Over \(\CC\), rationally connected curves and surfaces are rational.

Our construction over \(\QQ\) uses the following tower.
\[
 \underbrace{Y}_{\text{rational}}\ \overset{2}{\dashrightarrow}\ 
 X\ \overset{3}{\dashrightarrow}\ \underbrace{Z}_{\text{rational}}.
\]
The cover by \(Y\) gives a degree-two witness. The quotient \(Z\) gives the Chow relation.

\Needspace{7\baselineskip}
Choose \(y_0\in Y(\QQ)\) in the \'etale open of the tower and let \(o\) be its image in \(X\). The stabilizer of one sheet of \(X\dashrightarrow Z\) in \(S_3\) interchanges the other two. Thus the fibre over the image of \(\eta_X\) consists of \(\eta_X\) and a degree-two point lifting to \(Y\), which contributes \(2[o]\) by transfer. Over the image of \(o\) all three points lift to \(Y\) and have class \([o]\). Moving the fibre along a line in a rational chart of \(Z\) gives \([\eta_X]+2[o]=3[o]\) over \(\QQ(X)\), even if the curves above the line have positive genus.

The integral diagonal forces \(\Br(X_{\CC})=0\)~\cite[Theorem~1.1]{ABBB}. The Brauer class that rules out odd witness degrees appears on a conic surface in characteristic \(13\).

A witness over \(\CC(X)\) and its chain involve only finitely many coefficients. We specialize first to a number field and then at a place above \(13\). Four factors in the conic equation coalesce along a curve \(D\), the \emph{marker}. Blowing up separates them on an exceptional line over the generic point of \(D\). The generic point of \(X\) specializes to that of the conic surface \(S\) over this line. We choose \(y_0\) so that \(o\) reduces on the old component away from \(D\) (Corollary~\ref{cor:threefold-chow}).

To reach the reduction of \(o\), a chain starting at the generic point of \(S\) must pass through the crossing in Figure~\ref{fig:threefold-crossing}. Until then each link projects into the exceptional component by irreducibility. Its projection to \(D\) is constant because \(D\) has positive genus. The link thus lies on \(S\), where a quaternion class \(\gamma\) has constant evaluation along rational links. Its value is nonzero at the generic point and zero at the crossing. Hence every residue witness splits \(\gamma\) and has even degree. The original degree, a weighted sum of these degrees, is even as well.

\begin{figure}[!htbp]
 \centering
 \small
 \setlength{\unitlength}{1pt}
 \begin{picture}(414,92)
  \put(22,76){\makebox(0,0)[l]{Exceptional line over \(\eta_D\)}}
  \put(332,76){\makebox(0,0)[c]{Old component}}
  \put(22,48){\line(1,0){220}}
  \qbezier(242,48)(276,56.5)(310,65)
  \put(310,65){\line(1,0){80}}
  \put(42,44){\line(0,1){8}}
  \put(88,44){\line(0,1){8}}
  \put(134,44){\line(0,1){8}}
  \put(180,44){\line(0,1){8}}
  \put(42,33){\makebox(0,0){\(w=0\)}}
  \put(88,33){\makebox(0,0){\(1\)}}
  \put(134,33){\makebox(0,0){\(2\)}}
  \put(180,33){\makebox(0,0){\(3\)}}
  \put(111,15){\makebox(0,0){Degenerate conics}}
  \put(242,48){\circle*{4}}
  \put(248,33){\makebox(0,0){\(w=\infty\)}}
  \put(248,15){\makebox(0,0){\(\gamma=0\) on the crossing conic}}
  \put(367,65){\circle*{4}}
  \put(367,47){\makebox(0,0){Image of \(\bar o\)}}
  \put(367,33){\makebox(0,0){\(r=1\)}}
 \end{picture}
 \caption{The crossing in the blown-up special base. The chain starts at the generic point of the conic surface \(S\) over the exceptional line, where \(\gamma\ne0\). At the crossing \(\gamma\) vanishes. The comparison point reduces above \(r=1\) on the old component. See Section~\ref{subsec:threefold-crossing}.}
 \label{fig:threefold-crossing}
\end{figure}

With \(o\) as in Section~\ref{subsec:threefold-degrees}, both degree sets remain \(2\ZZ_{>0}\) after every extension of \(\QQ\). Over a field \(k\) we write \(\DR(X;k,o)\) and \(\Dunir(X;k)\). For \(F/k\), let \(o_F\) denote the base change of \(o\) and \(o_F^m=(o_F,\ldots,o_F)\) on \(X_F^m\).

\subsection{Coprime parametrizations and witness degrees}

Over \(\CC\), two parametrizations of coprime degrees give an integral diagonal by transfer. Voisin raised the possibility of stable irrationality in this setting~\cite[p.~1620]{Voisin}. Yang, Yu and Zhu constructed nonrational cubic threefolds with such parametrizations and asked whether a smooth projective complex variety admitting them can be stably irrational~\cite[Question~1.4]{YYZ}.

In Theorem~\ref{thm:threefold} the odd-degree map goes to a rational variety. For the fourfolds \(X_n\) of Theorem~\ref{thm:coprime} it comes from one. A quadratic cover splits the conic and a degree-\(n\) cover lets us eliminate a base variable. Both sources are rational.

Write \(\rho_R\) for the least witness degree and \(\rhoodd\) for the least odd one, taking \(\min\varnothing=\infty\). For \(S\subseteq\ZZ_{>0}\), let \(\langle S\rangle_+\) denote all nonempty finite sums from \(S\), with repetition.

\Needspace{11\baselineskip}
\linkintroto{thm:coprime}
\begin{introtheorem}[Coprime parametrizations]\label{thm:coprime}
For each odd integer \(n\geq3\), there is a smooth projective fourfold \(X_n\) over \(\CC\) with unirational parametrizations of degrees \(2\) and \(n\). For \(m\geq1\), set \(B_m=\{2^i n^{m-i}\mid 0\leq i\leq m\}\). Then \(X_n^m\) has an integral decomposition of the diagonal and
\[
 \bigcup_{b\in B_m} b\ZZ_{>0}
 \subseteq \Dunir(X_n^m)
 \subseteq \DR(X_n^m)
 \subseteq \langle B_m\rangle_+.
\]
The least degree is \(2^m\) and the least odd degree is \(n^m\) in both sets. In particular, each \(X_n\) fails universal \(R\)-triviality and is therefore retract irrational and stably irrational.

For \(n=3\), a variant gives a smooth projective fourfold \(X\) over \(\QQ\) with parametrizations of degrees \(2\) and \(3\) and an integral diagonal over \(\QQ\). Let \(o\in X(\QQ)\) have a rational lift in the domain of definition of the degree-two parametrization in Section~\ref{subsec:coprime-over-q}. For every \(m\geq1\) and every extension \(F/\QQ\), each of the two sets \(D=\DR(X_F^m;F,o_F^m)\) and \(D=\Dunir(X_F^m;F)\) satisfies
\[
 \bigcup_{b\in B_m}b\ZZ_{>0}
 \subseteq D
 \subseteq \langle B_m\rangle_+,
 \qquad B_m=\{2^i3^{m-i}\mid 0\leq i\leq m\}.
\]
\end{introtheorem}

The fourfolds \(X_n\) answer the question of Yang, Yu and Zhu. To compare them with the threefold, let \(g_R(X)=\gcd\DR(X)\) and let \(\Tor(X)\) be the order of \([\eta_X]-[o_K]\) in \(\CH_0(X_K)\). Transfer gives \(\Tor(X)\mid g_R(X)\mid\rho_R(X)\). Here \(\Tor=1\) throughout, but the pair \((g_R,\rho_R)\) changes from \((2,2)\) on the threefold to \((1,2)\) on each \(X_n\).

The least odd witness degree distinguishes the \(X_n\) up to stable birational equivalence. More generally, \((\rho_R,\rhoodd)=(2^m,n^m)\) recovers both \(m\) and \(n\). On a product, a chain over a residue field projects to each factor. Independence of the obstructions forces the residue degree to be divisible by an element of \(B_m\). Several fields can occur, hence the additive upper bound.

Why does coprimality suffice for the Chow relation? Put \(\alpha=[\eta_X]-[o_K]\). Two parametrizations of coprime degrees \(d_1,d_2\) give \(d_1\alpha=d_2\alpha=0\) by transfer to \(\CH_0(X_K)\). Thus \(\alpha=0\) by B\'ezout's identity. The two chains, however, are defined over different extensions of \(K\). They need not yield a chain over \(K\), as the fourfolds \(X_n\) show. The threefold of Theorem~\ref{thm:threefold} has only even parametrization degrees, leaving the following question open.

\begingroup
\renewcommand{\introprooflink}[1]{#1}
\begin{introquestion}\label{q:coprime-threefold}
Let \(X\) be a smooth projective complex threefold admitting two unirational parametrizations of coprime degrees. Must \(X\) be universally \(R\)-trivial?
\end{introquestion}
\endgroup

The answer is yes for the Fermat cubic threefold \(X_{\mathrm{ferm}}\), singled out by Schreieder~\cite[\S11.1]{SchreiederSurvey} in his discussion of stable rationality. Its integral diagonal follows from Voisin's argument~\cite[proof of Theorem~4.5]{Voisin} and from a more general result of Colliot-Th\'el\`ene~\cite[Introduction and Theorem~3.8]{CTCubics}. Besides the classical degree-two parametrization, it admits one of degree three by Yang, Yu and Zhu~\cite[Remark~3.6]{YYZ}.

In Example~\ref{ex:fermat} we join the generic point of \(X_{\mathrm{ferm}}\) to \([1:-1:0:0:0]\) by six rational links over \(\CC(X_{\mathrm{ferm}})\). This proves universal \(R\)-triviality and leaves open whether the Fermat cubic is retract rational or stably rational. Since it is irrational by Clemens and Griffiths~\cite{CG}, we obtain
\[
 \Dunir(X_{\mathrm{ferm}})\subsetneq\DR(X_{\mathrm{ferm}})=\DCH(X_{\mathrm{ferm}})=\ZZ_{>0}.
\]
Thus degree one separates \(\Dunir\) from \(\DR\) on the Fermat cubic and \(\DR\) from \(\DCH\) on the threefold of Theorem~\ref{thm:threefold}.

\Needspace{8\baselineskip}
\subsection{Prescribed degree sets and minima}

For the next fourfolds every parametrization has even degree. The odd degree in the Chow argument comes from a multisection over a rational surface. Its function field makes the generic fibre rational, so moving the multisection cycle along the base gives the second Chow relation. Two quotients of a product of genus-two curves give multisections of degrees three and nine. We also give complex models with a transcendental shift.

\Needspace{8\baselineskip}
\linkintroto{thm:even-fourfolds}
\begin{introtheorem}[Two quadratic norm fourfolds]\label{thm:even-fourfolds}
For \(d=3,9\) the explicit conic bundle of Section~\ref{subsec:quadratic-arithmetic} has a smooth projective geometrically integral model \(V_d\) over \(\QQ\) with an integral diagonal and a degree-two parametrization over \(\QQ\). Its fibration over a rational surface has a multisection of degree \(d\) over whose function field the generic fibre is rational. For every \(o\in V_d(\QQ)\) with a rational lift in the domain of this parametrization, and every extension \(F/\QQ\), one has
\[
 \DR((V_d)_F;F,o_F)=\Dunir((V_d)_F;F)=2\ZZ_{>0}.
\]
\end{introtheorem}

\Needspace{8\baselineskip}
We return to the quotient method. This time the map from the rational source has degree three and the map to the rational quotient has degree four.

\linkintroto{thm:tetrahedral}
\begin{introtheorem}[Tetrahedral fourfolds]\label{thm:tetrahedral}
The plane action over \(k=\QQ\) in Section~\ref{subsec:tetra-plane} and the action on \(\PP^1\times\PP^1\) over \(k=\QQ(i,\sqrt{-3})\) in Section~\ref{subsec:tetra-product} each give a smooth projective geometrically integral fourfold \(T\) with an integral diagonal and a degree-three unirational parametrization over \(k\). If \(o\in T(k)\) lifts to a \(k\)-point in the domain of this parametrization, then for every extension \(F/k\)
\[
 \DR(T_F;F,o_F)=\Dunir(T_F;F)=3\ZZ_{>0}.
\]
\end{introtheorem}

A single array of cyclic norm equations produces the next two theorems. The array groups equations by their common base covers. Each row uses two base coordinates in addition to one shared parameter, and an entry \(d\) contributes \(d-1\) free norm coordinates. A single row \((2,3)\), for instance, gives a degree-six source in dimension six. The first theorem gives the degree sets over \(\CC\). The second gives the fields over which the construction works and, for every \(N\geq2\), a realization over \(\QQ\).

\Needspace{7\baselineskip}
\linkintroto{thm:prescribed-degrees}
\begin{introtheorem}[Exact degree sets]\label{thm:prescribed-degrees}
Let \((d_{ji})\) have \(r\) nonempty rows of integers \(d_{ji}\geq2\), pairwise coprime within each row, and put \(N=\prod_{j,i}d_{ji}\). There is a smooth projective unirational complex variety \(X\) of dimension
\[
 1+2r+\sum_{j,i}(d_{ji}-1)
\]
with an integral decomposition of the diagonal and \(\DR(X)=\Dunir(X)=N\ZZ_{>0}\).
\end{introtheorem}

\linkintroto{thm:arithmetic-degrees}
\begin{introtheorem}[Fields of definition]\label{thm:arithmetic-degrees}
Fix an array as in Theorem~\ref{thm:prescribed-degrees}. There is a smooth projective variety \(X\) of dimension \(1+2r+\sum_{j,i}(d_{ji}-1)\) over \(k=\QQ(\zeta_N+\zeta_N^{-1})\), where \(\zeta_N\) is a primitive \(N\)-th root of unity. One can take \(k=\QQ\) whenever each row is of one of the following types. In the list \(b_j\) is the product of the entries of row \(j\).
\begin{enumerate}[label=\textup{(\roman*)}]
 \item A row of distinct primes with \(\gcd(b_j,\varphi(b_j))=1\), where \(\varphi\) is Euler's totient.
 \item The singleton \(4\).
 \item A pair \((2,p)\) for a prime \(p\equiv3\pmod4\).
\end{enumerate}
In each case \(X\) has an integral decomposition of the diagonal and a degree-\(N\) unirational parametrization over \(k\). For every \(o\in X(k)\) with a \(k\)-rational lift in the domain of definition of the parametrization in Section~\ref{subsec:prescribed-arithmetic}, and every extension \(F/k\), one has
\[
 \DR(X_F;F,o_F)=\Dunir(X_F;F)=N\ZZ_{>0}.
\]
In particular every \(N\geq2\) occurs over \(\QQ\) by taking a singleton row for each prime factor counted with multiplicity.
\end{introtheorem}

In these examples \(g_R=\rho_R=N\) and \(\Tor=1\). For \(N=2,3\) the smallest dimensions in the array construction are four and five, respectively (Proposition~\ref{prop:array-dimension}). Theorems~\ref{thm:threefold} and~\ref{thm:tetrahedral} realize the same degree sets in dimensions three and four.

The product argument also prescribes the minimum while keeping the gcd equal to one. For each prime factor of \(N\), counted with multiplicity, take a variety with two parametrizations. The smaller degrees multiply to \(N\), and the larger ones multiply to a degree prime to \(N\). Independence of the residue obstructions gives the lower bound on the minimum.

\Needspace{7\baselineskip}
\linkintroto{thm:prescribed-minimum}
\begin{introtheorem}[Prescribed least degree]\label{thm:prescribed-minimum}
For every integer \(N\geq2\) there is a smooth projective complex variety \(X\) of dimension \(2\sum_{q\mid N}q\,v_q(N)\), with unirational parametrizations of coprime degrees, one of degree \(N\). Here \(q\) runs over the prime divisors of \(N\) and \(v_q(N)\) is its exponent. The invariants are
\[
 \Tor(X)=g_R(X)=1,\qquad \rho_R(X)=N.
\]
\end{introtheorem}

\subsection{A smooth fourfold of Fano type}

The even-degree obstruction also occurs on a smooth variety of Fano type. A normal projective variety \(X\) is of Fano type if some effective rational divisor \(\Delta\) makes \((X,\Delta)\) Kawamata log terminal and \(-(K_X+\Delta)\) ample. Here the norm model supplies the diagonal decomposition and the witness bound. To obtain Fano type we construct a smooth projective model of its function field. On the crepant resolution the anticanonical class has degree zero on the exceptional curves. An effective boundary gives the required ample anti-log canonical class.

\Needspace{8\baselineskip}
\linkintroto{thm:fano}
\begin{introtheorem}[Fano type and products]\label{thm:fano}
There is a smooth projective fourfold \(X\) of Fano type over \(\QQ\), with an integral decomposition of the diagonal and a degree-two unirational parametrization over \(\QQ\). Let \(o\in X(\QQ)\) have a rational lift in the domain of definition of the degree-two parametrization constructed in Section~\ref{subsec:fano-field} and transferred to \(X\) in Section~\ref{subsec:fano-descent}. For every \(m\geq1\) and every extension \(F/\QQ\),
\[
 \DR(X_F^m;F,o_F^m)=\Dunir(X_F^m;F)=2^m\ZZ_{>0}.
\]
The products \(X^m\) are of Fano type and have integral decompositions of the diagonal over \(\QQ\).
\end{introtheorem}

Thus the least witness degree is unbounded among varieties of Fano type with an integral diagonal, as the dimension grows.

\Needspace{9\baselineskip}
\subsection{The two uses of specialization}

A degeneration prescribes the place at which we specialize. A witness can then give a chain over each of several residue fields, and the original degree is the sum of the residue degrees, each counted with its ramification index. We use specialization of rational chains as in Colliot-Th\'el\`ene, who refers to Madore for the projective case~\cite[Theorem~6.1]{CTSpecialization}. When removing a projective-space factor to prove stable birational invariance, we are free to choose the place. Hilbert irreducibility gives a single residue field of the full degree.

The examples in Table~\ref{tab:degree-invariants} differ in how we specialize the generic point. In the crossing test it specializes to the exceptional component of a blow-up (Lemma~\ref{lem:brauer-or-root}). In the marked-point test a flag first takes it to a marked point in characteristic zero (Lemma~\ref{lem:mark-valuation}). After reduction, the norm equation forces an algebra to split when the chain leaves the marker (Lemma~\ref{lem:confinement}). In both cases Proposition~\ref{prop:additive-degree-bounds} carries the degree restriction back to the original function field.

\begin{table}[!htbp]
\centering
\caption{Witness degrees, parametrization degrees, and rationality invariants. Each example has an integral diagonal and \(\Tor(X)=1\).}
\label{tab:degree-invariants}
\small
\setlength{\tabcolsep}{3pt}
\medmuskip=2mu
\thickmuskip=3mu
\renewcommand{\arraystretch}{1.23}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.160\linewidth}
    >{\raggedright\arraybackslash}p{.144\linewidth}
    >{\raggedright\arraybackslash}p{.160\linewidth}
    >{\raggedright\arraybackslash}p{.181\linewidth}
    >{\raggedright\arraybackslash}p{.199\linewidth}
    >{\raggedright\arraybackslash}p{.090\linewidth}@{}}
\toprule
\textbf{Theorem} & \textbf{Dimension} & \textbf{Ground field}
  & \textbf{Witness degrees}\newline\(\DR\)
  & \textbf{Parametrization degrees}\newline\(\Dunir\) & \((g_R,\rho_R)\) \\
\midrule
\ref{thm:threefold} Threefold & \(3\) & \(\QQ\) (\S\ref{subsec:threefold-degrees})
  & \(2\ZZ_{>0}\) & \(2\ZZ_{>0}\) & \((2,2)\) \\[2pt]
\ref{thm:coprime} Coprime fourfolds & \(4\) & \(\CC\), with a \(\QQ\)-variant for \(n=3\)
  & \(\DR\supseteq 2\ZZ_{>0}\cup n\ZZ_{>0}\)\newline
    \(\DR\subseteq\langle 2,n\rangle_+\)
  & \(\Dunir\supseteq 2\ZZ_{>0}\cup n\ZZ_{>0}\)\newline
    \(\Dunir\subseteq\langle 2,n\rangle_+\)
  & \((1,2)\)\newline \(\rhoodd=n\) \\[2pt]
\ref{thm:even-fourfolds} Quadratic norm fourfolds & \(4\) & \(\QQ\)
  & \(2\ZZ_{>0}\) & \(2\ZZ_{>0}\) & \((2,2)\) \\[2pt]
\ref{thm:tetrahedral} Tetrahedral fourfolds & \(4\) & \(\QQ\) and \(\QQ(i,\sqrt{-3})\)
  & \(3\ZZ_{>0}\) & \(3\ZZ_{>0}\) & \((3,3)\) \\[2pt]
\ref{thm:prescribed-degrees}--\ref{thm:arithmetic-degrees} Cyclic norm arrays
  & \(1+2r\)\newline\({}+\sum_{j,i}(d_{ji}-1)\)
  & \(\CC\), \(\QQ(\zeta_N+\zeta_N^{-1})\),\newline
    \(\QQ\) for the specified rows
  & \(N\ZZ_{>0}\) & \(N\ZZ_{>0}\) & \((N,N)\) \\[2pt]
\ref{thm:prescribed-minimum} Prescribed least degree & \(2\sum_{q\mid N}q\,v_q(N)\) & \(\CC\)
  & Minimum \(N\) & Minimum \(N\), with a degree prime to~\(N\)
  & \((1,N)\) \\[2pt]
\ref{thm:fano} Fano-type powers & \(4m\) & \(\QQ\)
  & \(2^m\ZZ_{>0}\) & \(2^m\ZZ_{>0}\) & \((2^m,2^m)\) \\
\bottomrule
\end{tabular}
\par\smallskip
\parbox{\linewidth}{\raggedright
The row for Theorem~\ref{thm:coprime} concerns \(X_n\), and the last row concerns \(X^m\). Over number fields the degree assertions hold after every extension of the ground field, with the comparison point specified in the corresponding result.}
\end{table}

\FloatBarrier
\smallskip
\noindent\emph{Organization of the proofs.}
Section~\ref{subsec:threefold-maps} gives the Chow relation by applying Lemma~\ref{lem:quotient} to the quotient tower. Sections~\ref{subsec:threefold-marker}--\ref{subsec:threefold-crossing} construct the special fibre and use Lemma~\ref{lem:brauer-or-root} to rule out odd witness degrees there. Proposition~\ref{prop:additive-degree-bounds} carries the parity obstruction back to characteristic zero in Section~\ref{subsec:threefold-degrees}. The product argument of Section~\ref{sec:coprime} reappears in Section~\ref{sec:minima} to prescribe the least witness degree.
\Needspace{12\baselineskip}
\subsection{\texorpdfstring{\(\Aff^1\)-connectedness}{A1-connectedness}}

Asok separated stable \(\Aff^1\)-connectedness from \(\Aff^1\)-connectedness using surfaces of nonnegative Kodaira dimension and their products with projective spaces~\cite[\S2.3]{Asok}. These examples are not rationally connected. Theorem~\ref{thm:threefold} gives the same separation on a unirational threefold. Here stabilization refers to the motivic \(\PP^1\)-suspension spectrum.

\linkintroto{cor:a1-example}
\begin{introcorollary}\label{cor:a1-example}
There is a smooth projective unirational complex threefold that is stably \(\Aff^1\)-connected and fails to be \(\Aff^1\)-connected.
\end{introcorollary}

\section{Witness degrees and specialization}\label{sec:foundations}

A variety is an integral separated scheme of finite type over a field. Ground fields have characteristic zero unless we specify a residue field. The variety \(X\) is stably rational over \(k\) if \(X\times_k\PP^s_k\) is \(k\)-rational for some \(s\). It is retract rational if the identity on a nonempty open \(U\subset X\) factors through a nonempty open \(V\subset\Aff^s_k\) by \(k\)-morphisms \(U\to V\to U\).

\subsection{Degree sets and the generic point}\label{subsec:degree-sets}

Let \(T\) be a proper scheme over a field \(F\). For \(x,y\in T(F)\), a \emph{link} from \(x\) to \(y\) is an \(F\)-morphism \(f\colon\PP^1_F\to T\) such that \(f(0)=x\) and \(f(\infty)=y\). We may also start with a rational map defined at both endpoints, since properness extends it to the whole line. Its endpoints are directly \(R\)-equivalent in Manin's sense~\cite[Chapter~II, \S14]{Manin}. Write \(\sim_R\) for the equivalence relation generated by links. For a finite extension \(L/F\) write \(x_L,y_L\) for the base changes and define
\[
 \begin{aligned}
 \DR^T(x,y;F)&=\{[L:F]\mid L/F\text{ finite and }x_L\sim_R y_L\},\\
 \DCH^T(x,y;F)&=\{[L:F]\mid L/F\text{ finite and }[x_L]=[y_L]\text{ in }\CH_0(T_L)\}.
 \end{aligned}
\]
We call \(L\) a witness field for the corresponding relation. Each degree in either set comes from a single field, which may be inseparable in positive characteristic. We omit \(T\) when the target is clear.

\begin{definition}[Witness degrees]\label{def:witness-degrees}
Let \(X/k\) be smooth, projective and geometrically integral, let \(o\in X(k)\), and put \(K=k(X)\). The \emph{witness degree set} of \((X,o)\) consists of the degrees of finite extensions of \(K\) over which \(\eta_X\) and \(o_K\) are \(R\)-equivalent. In the notation above this is
\[
 \DR(X;k,o)=\DR^X(\eta_X,o_K;K).
\]
Write \(\rho_R(X;k,o)\) for the least witness degree and \(\rhoodd(X;k,o)\) for the least odd witness degree, taking \(\min\varnothing=\infty\) in both cases. If \(\DR(X;k,o)\) is nonempty, let \(g_R(X;k,o)=\gcd\DR(X;k,o)\).
\end{definition}

The corresponding Chow degree set is \(\DCH(X;k,o)=\DCH^X(\eta_X,o_K;K)\). The \(R\)-class of \(o\) determines both sets. For the Chow set even the class of \(o\) in \(\CH_0(X)\) suffices. We write \(\Dunir(X;k)\) for the set of degrees of dominant rational \(k\)-maps \(\PP^{\dim X}_k\dashrightarrow X\).

For rationally connected complex varieties all constant points lie in one \(R\)-class. We then write \(\DR(X)\) and similarly for the other invariants. A chain joins \(\eta_X\) to \(o_K\) over an algebraic closure of \(K\). Its finitely many coefficients generate a finite extension of \(K\) whose degree belongs to \(\DR(X)\).

Over an extension \(F/k\) we view the generic and comparison points over \(F(X)\). To track degrees, let \(L/F_0\) be finite and \(F_1/F_0\) any extension. If \(L/F_0\) is separable, then \(L\otimes_{F_0}F_1\) is a product of fields \(L_i\). The same holds for arbitrary finite \(L/F_0\) when \(F_1/F_0\) is separable algebraic, as happens when we extend perfect residue constants to their algebraic closure. A relation over \(L\) holds in each factor, and the degrees \([L_i:F_1]\) sum to \([L:F_0]\). At a valuation the sum counts residue degrees with their ramification multiplicities (Section~\ref{subsec:chain-specialization}).

Apply this in characteristic zero to \(F(X)/K\). Each original degree is a sum of new witness degrees, so the new gcd divides the old one whenever the latter is defined. The least summand is at most the original degree. If the original degree is odd, at least one summand is odd. Neither minimum can increase.

A parametrization keeps its degree when the constants are extended. For a dominant rational map \(\phi\colon\PP^{\dim X}_k\dashrightarrow X\), the degree \([k(\PP^{\dim X}_k):\phi^*k(X)]\) is the rank of the finite flat map on suitable dense opens. On base change both varieties remain integral and the rank stays the same. In particular every degree in \(\Dunir(X;k)\) still occurs over \(F\).

\smallskip
\noindent\textit{The Chow torsion order.}
Put \(\delta_X=[\eta_X]-[o_K]\), with the dependence on \(o\) understood. Recall that the torsion order \(\Tor(X;k)\) is the order of \([\eta_X]\) modulo the image of \(\CH_0(X)\) in \(\CH_0(X_K)\) \cite[Definition~1.1 and Lemma~1.3]{ChatzistamatiouLevine}. For its description in terms of birational motives, see Kahn~\cite[Lemma~2.6 and Proposition~2.8(d)]{KahnTorsion}. We use order \(1\) for the zero class and \(\infty\) for a class of infinite order.

We can compute the order by subtracting any rational comparison point. For \(N\geq1\) and a zero-cycle \(z\) on \(X\), localization at the generic point of the first factor identifies \(N[\eta_X]=[z_K]\) with the existence of a decomposition
\[
 N[\Delta_X]=[X\times z]+[Z]\quad\text{in }\CH_{\dim X}(X\times X),
 \qquad \operatorname{Supp}(Z)\subset D\times X
\]
for a cycle \(Z\) and a proper closed subset \(D\subsetneq X\). To compute its action on \(\alpha\in\CH_0(X_F)\) for any \(F/k\), move \(\alpha\) off \(D_F\). The term \(Z_F\) acts by zero on this representative, leaving \(N\alpha=\deg(\alpha)[z_F]\). Taking \(F=k\) and \(\alpha=[o]\) gives \([z]=N[o]\). Thus \(N[\eta_X]\) comes from \(\CH_0(X)\) precisely when \(N\delta_X=0\).

The same action formula, with \(z=N[o]\), shows that \(N\delta_X=0\) forces \(N\) to kill every degree-zero class over every extension \(F/k\). For the converse, take \(F=K\) and use the class \(\delta_X\) itself. In particular, because \(o_F\) has degree one for every \(F/k\), the vanishing of \(\delta_X\) is equivalent both to universal \(\CH_0\)-triviality and to the existence of an integral decomposition of the diagonal. For this equivalence, see Colliot-Th\'el\`ene and Pirutka~\cite[Proposition~1.4]{CTP} and Schreieder's survey~\cite[Proposition~2.18]{Schreieder}.

\Needspace{7\baselineskip}
\smallskip
\noindent\textit{Transfer and divisibility.}
Each link supplies a Chow relation by pushing forward the divisor \([0]-[\infty]\). Adding these relations along a chain cancels the intermediate endpoints. If \(\delta_X\) vanishes over a finite extension \(L/K\), Chow transfer gives \([L:K]\delta_X=0\). Thus the torsion order divides every witness degree. When \(\DR(X;k,o)\) is nonempty, it follows that
\begin{equation}\label{eq:degree-inclusions}
 \DR(X;k,o)\subseteq\DCH(X;k,o)\subseteq\Tor(X;k)\ZZ_{>0},
 \qquad \Tor(X;k)\mid g_R(X;k,o)\mid\rho_R(X;k,o).
\end{equation}
The last divisibility follows from the definition of the gcd.

\subsection{Specialization of a chain}\label{subsec:chain-specialization}

When a degeneration prescribes a place of \(F\), a witness field can have several places above it. The endpoints extend over each valuation ring by properness. Resolving the map from the projective line over that ring gives a chain over its residue field. The ramification multiplicities record how those residue degrees add up to the original degree.

\begin{lemma}[Specialization]\label{lem:specialization}
Let \(A\) be an excellent discrete valuation ring with fraction field \(F\) and residue field \(\kappa\), and let \(\mathcal T\) be projective over \(A\). Take \(x,y\in\mathcal T_F(F)\) with reductions \(\bar x,\bar y\in\mathcal T_\kappa(\kappa)\). For a finite extension \(L/F\) of degree \(d\), write \(\kappa_i/\kappa\) and \(e_i\) for the residue field extensions and ramification indices at the places of \(L\) above \(A\). Then
\[
 d=\sum_i e_i[\kappa_i:\kappa].
\]
If \(x_L\sim_R y_L\) in \(\mathcal T_L\), then \(\bar x_{\kappa_i}\sim_R\bar y_{\kappa_i}\) in \(\mathcal T_{\kappa_i}\) for every \(i\). If \([x_L]=[y_L]\) in \(\CH_0(\mathcal T_L)\), then \([\bar x_{\kappa_i}]=[\bar y_{\kappa_i}]\) in \(\CH_0(\mathcal T_{\kappa_i})\) for every \(i\).
\end{lemma}

\begin{proof}
Excellence makes the normalization of \(A\) in \(L\) finite. It is torsion-free over \(A\) and so is free of rank \(d\). Its localizations \(A_i\) at the maximal ideals are discrete valuation rings. Reduction modulo a uniformizer \(\pi\) of \(A\) gives a \(\kappa\)-algebra of dimension \(d\). The summand at \(i\) has \(e_i\) successive quotients isomorphic to \(\kappa_i\), giving the degree formula. Properness extends \(x,y\) to sections over \(A\), whose pullbacks to \(A_i\) reduce to \(\bar x_{\kappa_i},\bar y_{\kappa_i}\).

Fix \(i\) and consider one link \(\PP^1_L\to\mathcal T_L\). Following Colliot-Th\'el\`ene \cite[Theorem~6.1]{CTSpecialization}, who also refers to Madore for the projective case, view it as a rational map from the regular surface \(\PP^1_{A_i}\). Blowing up closed points in the special fibre resolves this map~\cite{Stacks}, \href{https://stacks.math.columbia.edu/tag/0C5H}{Tag~0C5H}.

The original special fibre is a line over \(\kappa_i\). Each blow-up at a rational point adds another such line, between the two branches if the centre is a node. An exceptional curve over a nonrational centre has no \(\kappa_i\)-points. Inductively, the rational points of the resolved fibre all lie in a connected union of projective lines over \(\kappa_i\) meeting at rational points. The reductions of the sections at \(0\) and \(\infty\) can therefore be joined along that union, and its image yields the required chain in \(\mathcal T_{\kappa_i}\). Apply this to every link at every place.

For a Chow relation, apply Fulton's specialization of zero-cycles over each \(A_i\)~\cite[\S20.3]{Fulton}. One may first take the flat closure of the generic fibre and then push the specialized relation into the full special fibre. For the specialization of such relations, see also Colliot-Th\'el\`ene~\cite[Theorem~6.2]{CTSpecialization} and Koll\'ar~\cite[p.~689]{Kollar}.
\end{proof}

In terms of degree sets, the lemma gives
\begin{equation}\label{eq:witness-sum}
 \DR(x,y;F)\subseteq
 \left\langle\DR(\bar x,\bar y;\kappa)\right\rangle_+ .
\end{equation}
Here \(\langle S\rangle_+\) consists of the nonempty finite sums of elements of \(S\), and the residue degree at place \(i\) is counted \(e_i\) times. The same inclusion holds for the Chow degree sets.

Regular parameters at the generic point of a subvariety give a succession of discrete valuations. We use them to specialize the generic point of a smooth variety to the generic point of that subvariety, keeping the comparison point constant in the projective target.

\begin{lemma}[Specialization to a subvariety]\label{lem:mark-valuation}
Let \(X\) be smooth and projective over \(k\), let \(f\colon X\to T\) be a morphism to a projective \(k\)-scheme, and let \(M\subsetneq X\) be an integral subvariety with generic point \(m\). If \(o\in X(k)\), then
\[
 \DR^X(\eta_X,o;k(X))
 \ \subseteq\
 \left\langle\DR^T(f(m),f(o);k(M))\right\rangle_+ .
\]
On the right, both points are viewed over \(k(M)\).
\end{lemma}

\begin{proof}
At the generic point \(m\) of \(M\), choose regular parameters \(u_1,\ldots,u_c\) in \(R=\mathcal O_{X,m}\), where \(c=\operatorname{codim}_X M\). Put \(R_i=R/(u_1,\ldots,u_i)\) for \(0\leq i\leq c\). For \(i<c\), the localization of \(R_i\) at \((u_{i+1})\) is an excellent discrete valuation ring with fraction field \(\operatorname{Frac}(R_i)\) and residue field \(\operatorname{Frac}(R_{i+1})\). In this way we pass from \(k(X)\) to \(R_c=k(M)\).

Along this sequence, the two sections are induced by \(f\) on \(\operatorname{Spec}(R)\) and by the constant point \(f(o)\). Push the original chain to \(T\) and apply \eqref{eq:witness-sum} at each step, ending with the pair \(f(m),f(o)\) over \(k(M)\). Iterating the sums gives the stated inclusion.
\end{proof}

To reduce an example defined over \(\QQ\) at an arithmetic prime, we first specialize the finitely many coefficients of the witness and its chain to a number field. Choosing a closed point of a parameter space preserves the total degree, with one summand for each field factor of the specialized witness. The argument works over any characteristic-zero field.

\begin{lemma}[Specialization of constants]\label{lem:number-field-to-complex}
Let \(k\) have characteristic zero, let \(M/k\) be geometrically integral, and let \(T/k\) be projective. Fix \(x,y\in T(k(M))\). For any extension \(\Omega/k\), every degree in \(\DR(x,y;\Omega(M))\) is a sum of degrees in \(\DR(x,y;k_1(M))\) for some finite extension \(k_1/k\). In both sets we use the points obtained by base change from \(k(M)\).
\end{lemma}

\begin{proof}
Choose a subfield \(k'\subseteq\Omega\), finitely generated over \(k\), such that a given degree-\(d\) witness over \(\Omega(M)\) and its chain descend to \(k'(M)\). The descended witness is a separable extension of \(k'(M)\) of degree \(d\). Take a smooth integral \(k\)-scheme \(S\) of finite type with function field \(k'\). The witness field gives a finite \'etale cover of rank \(d\) over a nonempty open of \(S\times_k M\). Shrink the open so that the links extend to morphisms from projective lines over the cover and the prescribed endpoint equalities hold throughout.

The projection of the open contains a nonempty open of \(S\). Choose a closed point in it, with residue field \(k_1\) finite over \(k\). By geometric integrality the fibre open contains the generic point of \(M_{k_1}\). The finite cover there gives a product of fields of total degree \(d\) over \(k_1(M)\), and the chain persists in each factor. Their degrees give the desired sum.
\end{proof}

A bound over algebraically closed residue constants has to survive three operations. Specializing the constants can split the witness field. At the prescribed valuation we count all places of each resulting field, with ramification weights. Extending the residue constants to their algebraic closure can split the residue fields again. Each operation expresses a degree as a sum, so the bound needs to be closed under addition.

The model \(\mathcal M\) supplies the valuation on the field over which the two points are defined. Smoothness at the generic point of its chosen component keeps the local ring a discrete valuation ring after extending the constants. Projectivity of \(\mathcal T\) lets the two endpoints extend there and allows us to apply Lemma~\ref{lem:specialization} to the chain.

\begin{proposition}[An additive bound from one special fibre]\label{prop:additive-degree-bounds}
Let \(A\) be an excellent discrete valuation ring with fraction field \(k\) of characteristic zero and perfect residue field \(\kappa\). Let \(\mathcal T\) be projective over \(A\), and let \(\mathcal M\) be of finite type over \(A\), with geometrically integral generic fibre \(M\). Suppose the special fibre of \(\mathcal M\) has a geometrically integral component \(D\), with its reduced structure, at whose generic point \(\mathcal M\) is smooth over \(A\). Let \(x,y\in\mathcal T_k(k(M))\), with reductions \(\bar x,\bar y\) at this generic point. If all witness degrees for \(\bar x,\bar y\) over \(\overline{\kappa}(D)\) lie in an additive set \(S\subseteq\ZZ_{>0}\), then the witness degrees for \(x,y\) over \(F(M)\) lie in \(S\) for every extension \(F/k\).
\end{proposition}

\begin{proof}
First let \(k_1/k\) be finite. Choose a valuation ring \(A_1\) above \(A\), with residue field \(\kappa_1\subset\overline{\kappa}\). In \(\mathcal M_{A_1}\) the local ring at the generic point of \(D_{\kappa_1}\) is an excellent discrete valuation ring by smoothness and geometric integrality. Its fraction and residue fields are \(k_1(M)\) and \(\kappa_1(D)\). By properness the two points extend over this ring, with reductions obtained by base change from \(\bar x,\bar y\).

Take a witness field for the pair over \(k_1(M)\) and specialize the chain at every place above this discrete valuation. Since \(\overline{\kappa}(D)/\kappa_1(D)\) is separable algebraic, tensoring each residue field with \(\overline{\kappa}(D)\) gives a product of fields. Each factor retains a chain, so its degree lies in \(S\) by hypothesis. The factor degrees sum to the residue degree. Now sum the residue degrees with their ramification multiplicities as in Lemma~\ref{lem:specialization}. Additivity puts the original degree in \(S\).

By Lemma~\ref{lem:number-field-to-complex}, a witness degree over an arbitrary \(F(M)\) is a sum of witness degrees over \(k_1(M)\) for some finite \(k_1/k\). Each summand belongs to \(S\), so additivity finishes the proof.
\end{proof}

We will apply the proposition at primes of number fields and at valuations where a parameter specializes to zero. The variety \(M\) can be the generic fibre of a norm model or a subvariety carrying the marked point. In the latter case we reach \(M\) first by Lemma~\ref{lem:mark-valuation}.

\subsection{Stable birational invariance and parametrizations}\label{subsec:stable-degrees}

For stabilization, we must recover a witness of the same degree over \(k(X)\) from one over \(k(X)(t)\). The freedom to choose the place of \(t\) lets us use Hilbert irreducibility and obtain a single residue field of the full degree. The positive-dimension hypothesis matters. Over \(\CC\) a point has witness degree set \(\{1\}\), while \(\PP^1\) has witness degree set \(\ZZ_{>0}\).

\begin{proposition}[Stable invariance and the degree-one criterion]\label{prop:invariance}
Let \(X/k\) be smooth, projective and geometrically integral of positive dimension, with \(k\) of characteristic zero and \(o\in X(k)\).
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
 \item Each of \(\DR(X;k,o)\) and \(\DCH(X;k,o)\) is unchanged on passing to a smooth projective birational model with the corresponding comparison point in a common open. Each is also unchanged on replacing \((X,o)\) by \((X\times_k\PP^s_k,(o,p))\) for \(p\in\PP^s(k)\). The torsion order is preserved by these operations. Thus \(\DR(X),\DCH(X)\) and \(\Tor(X)\) are stable birational invariants of smooth projective rationally connected complex varieties of positive dimension.
 \item The variety \(X\) is universally \(R\)-trivial if and only if \(1\in\DR(X;k,o)\). Retract rationality and stable rationality each imply this condition.
 \item For a unirational parametrization of degree \(d\), the images of the \(k\)-points of its domain of definition lie in a single \(R\)-class. For \(o\) in that class one has \(d\in\DR(X;k,o)\). Over an algebraically closed ground field this holds for every \(o\).
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{(1) Birational maps and stabilization.}
On smooth proper models the common open identifies \(R\)-equivalence classes by birational invariance~\cite[Corollary~6.6.6]{KahnSujatha}, and likewise for \(\CH_0\)~\cite[Example~2.13]{Schreieder}. Over every finite extension of the common function field, these identifications carry the two endpoint classes to their counterparts. They therefore identify the degree sets and, over the function field itself, preserve the order of \(\delta_X\). For a rationally connected complex variety the comparison point can be suppressed, since all complex points lie in the same \(R\)-class.

Put \(K=k(X)\) and project \(X\times\PP^1\) to \(X\). The images of the generic and comparison points are \((\eta_X,o_K)\) viewed over \(K(t)\). A chain on \(X\) can be lifted at a fixed line coordinate and then joined to the two endpoints along fibres of the projection. On zero-cycles the projection induces an isomorphism by the projective bundle formula. Thus a witness \(L/K\) for either relation gives a witness \(L(t)/K(t)\) of the same degree on the product.

\Needspace{4\baselineskip}
For the reverse implication, let a witness of degree \(d\) over \(K(t)\) be generated by a root of a monic irreducible polynomial \(f\). The field \(K\) is Hilbertian, being a finite separable extension of a rational function field of positive transcendence degree \cite[pp.~229--265]{FriedJarden}. Hilbert irreducibility lets us choose \(t_0\in K\) at which the coefficients are regular, the discriminant is a unit, and the specialized polynomial is irreducible of degree \(d\). Over the discrete valuation ring at \(t_0\), the algebra defined by \(f\) is consequently finite \'etale with a single residue field of degree \(d\) over \(K\). Lemma~\ref{lem:specialization} gives the relation for the original pair over this field.

Specialization at \(t=0\) is a left inverse to restriction on \(\CH_0\) of the constant variety and so preserves the order of \(\delta_X\). With a factor \(\PP^s\) the projection identifies the relations and the Chow class with those on \(X\) over \(K(t_1,\ldots,t_s)\). The one-variable argument removes the variables successively.

\emph{(2) Degree one and rationality.}
The generic-point criterion follows, for example, from Kahn and Sujatha's description of \(R\)-equivalence in the birational category~\cite[Theorem~8.5.1]{KahnSujatha}. See also Hotchkiss and Stapleton~\cite[Lemma~8.1]{HotchkissStapleton}. Given \(\eta_X\sim_R o_K\), extend the chain to \(F(X)\) for any \(F/k\) and apply Lemma~\ref{lem:mark-valuation} to the identity on \(X_F\) and the subvariety \(\{x\}\) for any \(x\in X(F)\). The specialized degree is recorded as a sum of positive integers equal to one, so there is a single summand and \(x\sim_R o_F\). The converse is universal \(R\)-triviality applied over \(K\).

If \(U\to V\to U\) exhibits retract rationality, take a \(k\)-point of the affine open \(V\), which exists because \(k\) is infinite. Its image in \(U\) gives a comparison point with a lift to \(V_K\), and the section \(U\to V\) lifts the generic point as well. The line joining the lifts maps rationally to \(X_K\) and extends to a link by properness. Applying the criterion with this comparison point gives universal \(R\)-triviality. For stable rationality, the same conclusion follows over every \(F/k\) from birational invariance of \(X(F)/R\) and projection from the projective-space factor.

\emph{(3) Parametrizations.}
The line joining two \(k\)-points in the domain of definition maps rationally to \(X\) and extends to a link by properness. Thus their images are in one \(R\)-class. If \(L/K\) is the extension induced by a degree-\(d\) parametrization, the generic point of the source lifts \(\eta_X\) over \(L\). Joining this lift to a rational lift of the comparison point gives the witness \(L/K\) of degree \(d\). It also works for every point of that \(R\)-class. Over an algebraically closed ground field there is only one class, since the unirational target is rationally connected.
\end{proof}

The parametrization degree set \(\Dunir\) can change under stabilization. A stably rational but nonrational complex threefold \(X\) as in~\cite[p.~284]{BCTSSD} satisfies \(1\notin\Dunir(X)\) and \(1\in\Dunir(X\times\PP^s)\) for some \(s>0\).

\begin{corollary}[Multiples of degrees]\label{cor:degree-multiples}
For a smooth projective geometrically integral variety \(X/k\) of positive dimension with a comparison point, each of \(\DR(X;k,o)\), \(\DCH(X;k,o)\) and \(\Dunir(X;k)\) contains every positive multiple of each of its elements.
\end{corollary}

\begin{proof}
Starting from a witness \(L/k(X)\), choose a divisorial valuation of \(L\), which is possible since \(L\) has positive transcendence degree over \(k\). An Eisenstein polynomial then gives a further extension \(L'/L\) of any prescribed degree \(m\geq1\). The same relation holds over \(L'\), now of degree \(m[L:k(X)]\) over \(k(X)\). For a parametrization, multiply the degree by \(m\) by precomposing with the \(m\)-th power map in one affine coordinate of the source.
\end{proof}

In particular, a nonempty witness degree set equals \(g_R\ZZ_{>0}\) exactly when \(g_R\) is attained, that is, \(g_R=\rho_R\). The next consequence will give exact degree sets from a divisibility bound and a single parametrization.

\begin{corollary}[Exact degrees from a parametrization]\label{cor:exact-degrees}
Let \(X/k\) be smooth, projective and geometrically integral of positive dimension, over a field of characteristic zero. Suppose a degree-\(d\) unirational parametrization of \(X\) has a rational lift of \(o\in X(k)\). If \(\DR(X_F;F,o_F)\subseteq d\ZZ_{>0}\) for every extension \(F/k\), then
\[
 \DR(X_F;F,o_F)=\Dunir(X_F;F)=d\ZZ_{>0}
 \qquad\text{for every }F/k.
\]
\end{corollary}

\begin{proof}
Over each \(F/k\), the given parametrization and lift realize \(d\) in both sets by Proposition~\ref{prop:invariance}. Their positive multiples follow from Corollary~\ref{cor:degree-multiples}. For any other parametrization over \(F\), extend the constants to an algebraic closure. The degree stays the same and becomes a witness degree for the image of \(o\) by Proposition~\ref{prop:invariance}. It is therefore divisible by \(d\) by the bound over that closure.
\end{proof}

\Needspace{9\baselineskip}
\begin{example}[The Fermat cubic threefold]\label{ex:fermat}
Let \(X_{\mathrm{ferm}}\subset\PP^4_{\CC}\) be given by \(\sum_{i=0}^4 x_i^3=0\), and write \(e_i\) for the coordinate vectors. We join its generic point \(p\) to \([e_0-e_1]\) in six links over \(K=\CC(X_{\mathrm{ferm}})\). Three links come from reflections, two from secants through \(p\) and the last from a line defined over \(\CC\).

For distinct points \(x,y\) of \(X_{\mathrm{ferm}}\), write \(\tau_y(x)\) for the third intersection of the line \(xy\) with the cubic, provided the line is not contained in it. If \(a^3=1\), the reflection \(r_{ij}(a)\) replacing \((x_i,x_j)\) by \((a^{-1}x_j,ax_i)\) and fixing the other coordinates is \(\tau_A\) for \(A=[e_i-ae_j]\). Indeed, it preserves the cubic, and \(x-r_{ij}(a)x\) is proportional to \(e_i-ae_j\). For general \(x\) the line \(Ax\) is a secant, since \(x\) lies outside the tangent hyperplane at \(A\).

Two such centres \(A,B\) on disjoint pairs of coordinates span a line on the cubic. For general \(x\), the point \(y=\tau_A(x)\) is again general, since the reflection is an involution. The plane spanned by \(y\) and \(AB\) cuts out \(AB\) and a residual conic through \(y\). As \(q\) varies on \(AB\), the line \(yq\) meets the conic again at \(\tau_y(q)\). This map is defined at \(A\) and \(B\) and extends over \(AB\) by properness. It gives a single link from \(\tau_y(A)=x\) to \(\tau_y(B)=\tau_B\tau_A(x)\).

We choose three pairs of reflections whose product \(\sigma\) puts \(p,\sigma p,\sigma^2p\) on a common secant. The first pair also determines the last link. Write \(h_1\) for its product and fix a homogeneous representative of \(p\). With the linear lifts above, \(p-h_1p\) lies in the \(-1\) eigenspace of \(h_1\), whose projectivization is a line on the cubic.

For a primitive cube root of unity \(\zeta\), set
\[
 h_1=r_{01}(1)r_{23}(1),\qquad
 h_2=r_{02}(1)r_{13}(\zeta),\qquad
 h_3=r_{03}(1)r_{12}(\zeta^2).
\]
Put \(g=h_2h_1\) and \(\sigma=h_3g\). Direct multiplication gives
\[
 gp=(p_3,\zeta^2p_2,p_1,\zeta p_0,p_4),\qquad
 \sigma=\operatorname{diag}(\zeta,\zeta,\zeta,1,1).
\]
The three pairs of reflections give successive links through \(p,h_1p,gp,\sigma p\). Applying \(\sigma^{-1}\) and reversing their order joins \(p\) to \(\sigma^2p\).

The points \(p,\sigma p,\sigma^2p\) lie on a common secant. Indeed, scaling the first three coordinates of \(p\) by \(s\) and the last two by \(t\) restricts the cubic to a nonzero multiple of \(s^3-t^3\). Thus \(\tau_p(\sigma p)=\sigma^2p\).

\Needspace{9\baselineskip}
Since \(\tau_p\) is undefined at \(p\), we apply it only to the last two links of the original chain. The polar \(\sum_i p_i^2(Mp)_i\) contains \(p_0^2p_1\) for \(M=h_1\) and \(p_0^2p_3\) for \(M=g\). Neither polynomial is a multiple of the Fermat equation, so both are nonzero at the generic point. Hence \(\tau_p\) is defined at all three endpoints. The two images extend to links by properness. In reverse order they join \(\sigma^2p\) to
\[
 \tau_p(h_1p)=[p-h_1p]=[p_0-p_1:p_1-p_0:p_2-p_3:p_3-p_2:0].
\]
Indeed, \([p-h_1p]\) is distinct from both endpoints of the secant and lies on the line spanned by \(e_0-e_1\) and \(e_2-e_3\). Rescaling \(p\) rescales the difference by the same factor. Following this line completes the chain
\[
 p\longrightarrow\sigma^{-1}gp\longrightarrow\sigma^{-1}h_1p
 \longrightarrow\sigma^2p\longrightarrow\tau_p(gp)
 \longrightarrow\tau_p(h_1p)\longrightarrow[e_0-e_1].
\]
Proposition~\ref{prop:invariance}\textup{(2)} and Corollary~\ref{cor:degree-multiples} give universal \(R\)-triviality and \(\DR(X_{\mathrm{ferm}})=\ZZ_{>0}\).

Taking the product with \(\PP^1\) gives a comparison in dimension four. Both \(X_{\mathrm{ferm}}\times\PP^1\) and \(X_3\) of Theorem~\ref{thm:coprime} admit parametrizations of degrees two and three, yet their least witness degrees are one and two, respectively.
\end{example}

\subsection{Two methods for the Chow class}

The two constructions below move different cycles along a line in a rational base. For a fibration, we move the cycle supplied by a finite cover over which the generic fibre becomes stably rational. For a map to a rational quotient, we move the whole fibre. In either case the inverse image of the line can have positive genus. Pulling back a principal divisor and pushing it down to \(X\) still gives a Chow relation.

\begin{lemma}[Moving a finite fibre]\label{lem:moving-fibre}
Let \(V\) be an open of affine space over \(k\), let \(P\to V\) be finite \'etale, and let \(P\to X\) be a morphism with \(X\) proper over \(k\). For every extension \(K/k\) and \(v_0,v_1\in V(K)\), the two fibre cycles pushed to \(X_K\) agree in \(\CH_0(X_K)\).
\end{lemma}

\begin{proof}
For distinct \(v_0,v_1\), pull the finite \'etale cover back to the part of the line through them in \(V_K\). Normalize the completed line in the field of each component. The resulting proper curves map to \(X_K\) by properness, so we can pull the principal divisor \([v_1]-[v_0]\) back to these curves and push it to \(X_K\). The pushforward is the difference of the two fibre cycles. When the points coincide there is nothing to compare.
\end{proof}

A degree-\(n\) parametrization already gives one annihilator of the generic Chow class. A degree-\(q\) cover of a rational base gives another if it makes the generic fibre stably rational.

\begin{lemma}[Transfers from a parametrization and a cover]\label{lem:transfer}
Let \(X\to B\) be a dominant morphism of smooth projective geometrically integral varieties over a characteristic-zero field \(k\). Suppose \(B\) is rational and the generic fibre is geometrically integral. If \(X\) admits a unirational parametrization of degree \(n\), and the generic fibre becomes stably rational over a finite extension \(E/k(B)\) of degree \(q\), then
\[
 \Tor(X;k)\mid\gcd(n,q).
\]
In particular, coprime degrees give an integral diagonal.
\end{lemma}

\begin{proof}
Put \(K=k(X)\). Take a \(k\)-point in the domain of the parametrization and let \(o\) be its image. Over the degree-\(n\) field of the parametrization the generic point lifts to the rational source, where it can be joined to the chosen point. Transfer gives \(n\delta_X=0\).

The generic fibre is regular since \(X\) is smooth, and therefore smooth over \(k(B)\) in characteristic zero. It is projective as well. Over \(E\), a product of the fibre with projective space has an open isomorphic to a nonempty open of affine space. Since \(E\) is infinite, this open has an \(E\)-point, which projects to an \(E\)-point of the fibre. If its image on the generic fibre has residue field \(E_0\subseteq E\), the resulting multisection has degree \([E_0:k(B)]\). Pushing the \(E\)-point down to the generic fibre counts its image with multiplicity \([E:E_0]\), giving a cycle of degree \(q\).

The \(E\)-point extends to a morphism to \(X\) from the normalization of a suitable base open \(V\) in \(E\). We shrink \(V\) to an open of affine space over which the normalization is a finite \'etale cover of degree \(q\). Geometric integrality makes \(EK\) a field of degree \(q\) over \(K\). The lift of \(\eta_X\) and the chosen point lie in the same smooth projective stably rational fibre over \(EK\), so their Chow classes agree. Pushing to \(X_K\) identifies \(q[\eta_X]\) with the pushforward of the fibre cycle of the cover above the image of \(\eta_X\) in \(V_K\).

By Lemma~\ref{lem:moving-fibre} this cycle equals the base change of the fibre cycle over any point of \(V(k)\). Such points exist because \(k\) is infinite and \(V\) is an open of affine space. Thus \(q[\eta_X]\) comes from \(\CH_0(X)\), and \(\Tor(X;k)\) divides \(q\).
\end{proof}

The quotient method uses a fibre containing \(\eta_X\) with multiplicity one. The subgroup condition in the next lemma makes every other point lift to the rational cover over its own residue field. Thus all terms in the fibre cycle except \([\eta_X]\) can be expressed as multiples of \([o_K]\).

\begin{lemma}[Pullback from a rational quotient]\label{lem:quotient}
Let \(k\) have characteristic zero and \(Y\) be a smooth projective \(k\)-rational variety. Let \(G\) be a finite group acting faithfully on \(k(Y)\) over \(k\). Suppose a subgroup \(H\subset G\) is \emph{malnormal}, meaning \(H\cap gHg^{-1}=\{1\}\) for every \(g\notin H\). Let \(X,Z\) be smooth projective models of \(k(Y)^H,k(Y)^G\), with \(Z\) rational over \(k\). There is a finite \'etale tower
\[
 Y^\circ\longrightarrow X^\circ\longrightarrow Z^\circ
\]
on dense opens of these models, with \(Y^\circ\to Z^\circ\) a \(G\)-torsor and \(X^\circ=Y^\circ/H\). For every \(y_0\in Y^\circ(k)\) with image \(o\in X^\circ(k)\), one has \([\eta_X]=[o_{k(X)}]\) in \(\CH_0(X_{k(X)})\). In particular \(X\) has an integral decomposition of the diagonal.
\end{lemma}

\begin{proof}
Normalize \(Z\) in the two larger fields. Remove the branch locus and the images of the complements of the opens on which the normalizations agree with \(Y,X\). On the remaining open the models give the stated finite \'etale tower. Shrink it further so that \(Y^\circ,Z^\circ\) lie in affine coordinate charts of the rational varieties \(Y,Z\).

Put \(L=k(Y)\), \(K=L^H=k(X)\), and \(d=[G:H]\). Above the image of \(\eta_X\) in \(Z^\circ(K)\), the geometric fibre in \(X^\circ\) identifies with \(G/H\) via the embeddings of \(K\) into \(L\) over \(k(Z)\), with \(\Gal(L/K)=H\) acting on the left. The identity coset gives \(\eta_X\). For any other coset \(gH\), malnormality makes its stabilizer \(H\cap gHg^{-1}\) trivial. Each remaining orbit therefore gives a closed point with field \(L\) and a lift in \(Y^\circ(L)\). In the \(S_3\) and \(A_4\) towers below, there is one such orbit, of size two for \(S_3\) and three for \(A_4\).

Join such a lift to \(y_0\) in the affine chart of \(Y\) and extend the image in \(X_L\) by properness. Tracing the resulting relation to \(K\) gives \(|H|[o_K]\) for that closed point. Hence the full fibre has class \([\eta_X]+(d-1)[o_K]\).

Above the image of \(y_0\) in \(Z^\circ(k)\), the \(G\)-torsor splits and all \(d\) points in the fibre of \(X^\circ\) lift to \(Y^\circ(k)\). The line argument now gives the fibre class \(d[o_K]\). Equating it with \([\eta_X]+(d-1)[o_K]\) by Lemma~\ref{lem:moving-fibre} for \(X^\circ_K\to Z^\circ_K\) yields \([\eta_X]=[o_K]\).
\end{proof}

\subsection{Rational chains above a divisor}

In the special fibres used below, we compare a point above the generic point of a divisor \(D\), the marker, with a point away from it. The geometry of \(D\) prevents a link from moving along the marker. The Brauer class controls how the chain can leave. Lemma~\ref{lem:confinement} treats a class that splits off \(D\), and Lemma~\ref{lem:brauer-or-root} treats a class whose evaluation is zero at the crossing of two components.

\begin{lemma}[Confinement]\label{lem:confinement}
Let \(T\to B\) be projective over a field \(k\), let \(D\subset B\) be an integral divisor, and let \(\mathcal A\) be an Azumaya algebra on an open \(B^\circ\) meeting \(D\). Suppose every field-valued point of \(T\) above \(B^\circ\setminus D\) splits the pullback of \(\mathcal A\). For each extension \(F/k(D)\), let \(b_F\in D(F)\) be the point induced by the generic point of \(D\). Assume that every morphism \(\PP^1_F\to D_F\) through \(b_F\) is constant. If \(b_F^*\mathcal A\) is nonsplit, every \(R\)-chain in \(T_F\) beginning above \(b_F\) has constant projection to \(B_F\).
\end{lemma}

\begin{proof}
Suppose a link beginning above \(b_F\) projects outside \(D_F\). Its projection starts inside \(B^\circ\), so the generic point of the parameter line lies over \(B^\circ\setminus D\) and splits the algebra. At the starting point, the algebra extends over the local ring as an Azumaya algebra. The relative Severi--Brauer scheme is proper, since it is cut out by the right-ideal condition in a Grassmannian. A point over the fraction field thus specializes to an \(F\)-point, contradicting nonsplitting at \(b_F\).

The link therefore projects into \(D_F\), and by hypothesis its projection is constant. Each successive link starts above \(b_F\) with the same nonsplit algebra, so the entire chain has constant projection.
\end{proof}

If \(D\) is geometrically non-uniruled, a nonconstant rational curve through the point induced by the generic point would spread to a covering family. This verifies the geometric hypothesis of the lemma. One can also verify it using a dominant generically finite map from \(D\) to a product of positive-genus curves. By L\"uroth's theorem, the composition with each curve is constant, so the projected link lies over the generic image, where the fibre is finite. For a curve \(D\) it suffices that its smooth projective normalization have positive genus.

On the exceptional component of a blow-up, the obstructing class has order \(q\) at the generic point. Its evaluation is constant along a link and vanishes at infinity. In the applications the two components meet there, so a nonzero evaluation prevents a chain from reaching the crossing.

\begin{lemma}[Brauer evaluation on a cyclic norm model]\label{lem:norm-evaluation}
Let \(E/F\) be a cyclic field extension of degree \(q\) with generator \(\sigma\), and let \(P_0,P_1\in F[w]\) be coprime monic polynomials of degree \(q\). Take the projective norm model over \(\PP^1_w\) given at finite \(w\) by
\[
 \Nm_{E/F}(U)=P_0(w)P_1(w)W^q
\]
and at infinity by dividing \(U\) by \(w^2\). For each extension \(L/F\) with \(E\otimes_F L\) a field, the cyclic algebra classes \((E/F,\sigma,P_0(w))\) and \(-(E/F,\sigma,P_1(w))\) give an evaluation at \(L\)-points of this model. The evaluation is constant along \(R\)-links and vanishes at \(w=\infty\). If both polynomials split over \(F\) with simple roots and \(q\) is invertible in \(F\), the class at the generic point of the model has order \(q\).
\end{lemma}

\begin{proof}
Fix \(L\) as in the statement. At an \(L\)-point, \(W=0\) forces all the other coordinates to vanish, since the norm on the field \(E\otimes_F L\) vanishes only at zero. In the finite chart, coprimality implies that one of \(P_0(w),P_1(w)\) is nonzero. Evaluate using the cyclic algebra of the first wherever it is defined and the negative of the cyclic algebra of the second wherever it is defined. The two prescriptions agree on the overlap because \(P_0(w)P_1(w)\) is the norm of \(U/W\).

At infinity the entries can be normalized to \(w^{-q}P_i(w)\), since \(w^q\) is the norm of a scalar. The normalized entries are both one there by monicity, and the evaluation vanishes.

Now pull back these representatives along a link over \(L\). The norm relation holds at the generic point, where \(W\ne0\). At every point of the parameter line some finite-chart entry or normalized entry at infinity is a unit, giving an Azumaya representative over the local ring because \(E/F\) is finite \'etale. Thus the class on \(\PP^1_L\) is unramified, even for \(w\) constant at a root of one polynomial. The endpoints have equal values by \(\Br(\PP^1_L)=\Br(L)\).

\emph{Order of the class.}
Put \(P=P_0P_1\). Over \(E(w)\) the affine generic norm fibre has coordinates \(x_0,\ldots,x_{q-1}\) satisfying \(\prod_i x_i=P\), with \(\sigma\) cycling the \(x_i\). Eliminating one coordinate exhibits its ring as a Laurent polynomial ring in \(q-1\) variables.

To test whether a power of \(P_0\) becomes a norm, let \(f\) be a rational function on the torus with norm in \(F(w)^\times\). Its divisor has conjugates summing to zero. On each orbit of prime divisors this is the condition that the coefficients sum to zero, so \(\operatorname{div}(f)=(1-\sigma)D\) for some divisor \(D\). Factoriality gives \(D=\operatorname{div}(g)\). Replace \(f\) by \(f\,\sigma(g)/g\) to remove its divisor while preserving its norm. The resulting function is a monomial times a constant, and every \(x_i\) has norm \(P\). Consequently the norms lying in \(F(w)^\times\) form the group
\[
 \Nm_{E(w)/F(w)}(E(w)^\times)\cdot P^{\ZZ}.
\]
Geometric integrality of the generic norm fibre ensures that the \(a\)-th multiple of the class vanishes at the generic point exactly when \(P_0^a\) belongs to this group. If \(P_0^a=\Nm(c)P^m\), take the order at a simple \(F\)-rational root of \(P_1\). Norms from \(E(w)\) have order divisible by \(q\) there, which gives \(q\mid m\). The order at a simple \(F\)-rational root of \(P_0\) then gives \(q\mid a\). Thus the class has order \(q\).
\end{proof}

The crossing argument also applies when the norm value contains a factor \(h(v)^q\). Whenever \(h(v)\ne0\), rescaling the norm coordinates removes it. A field that supports a chain leaving the component must therefore split the Brauer class or contain a root of \(h\).

\begin{lemma}[The norm obstruction at a crossing]\label{lem:brauer-or-root}
Let \(T\to B\to B_0\) be projective over \(k\), and let a reduced component \(B_{\rm ex}\) of \(B\) have reduced image \(D\) in \(B_0\). Write \(F=k(D)\), and let \(S\) be the fibre of \(T\times_B B_{\rm ex}\to D\) at the generic point. Assume that over every extension of \(F\), any map from a projective line to \(D\) through the point of \(D\) induced by its generic point is constant.

Let \(E/F\) be cyclic of prime degree \(q\) invertible in \(F\), with generator \(\sigma\). Suppose \(S\) is the projective norm model over \(\PP^1_w\times\PP^1_v\) given by
\[
 \Nm_{E/F}(U)=P_0(w)P_1(w)h(v)^qW^q,
\]
where the \(P_i\) are monic of degree \(q\) with simple disjoint roots in \(F\), and \(h\) is monic. At infinity in \(w\) or \(v\), divide the norm coordinates by \(w^2\) or \(v^{\deg h}\), respectively. We also allow the model over \(\PP^1_w\) alone, with \(h=1\). Suppose \(w=\infty\) contains the locus in \(S\) projecting to other components of \(B\). Then \(\gamma=(E/F,\sigma,P_0(w))\) has order \(q\) in \(\Br(F(S))\). If over an extension \(L/F(S)\) there is a chain in \(T_L\) from the generic point of \(S\) to a point projecting outside \(B_{\rm ex}\), then \(\gamma_L=0\) or \(h\) has a root in \(L\).
\end{lemma}

\begin{proof}
Let \(S_0\) denote the model for \(P_0P_1\) over the \(w\)-line. Dividing the norm coordinates by the homogenization of \(h\) gives a morphism to \(S_0\) away from its zeros. In particular, \(F(S)=F(S_0)(v)\) when \(v\) is present and \(F(S)=F(S_0)\) otherwise. Lemma~\ref{lem:norm-evaluation} gives order \(q\) for \(\gamma\), and a purely transcendental extension preserves it.

Suppose \(\gamma_L\ne0\) and \(h\) has no root in \(L\). The \'etale algebra \(E\otimes_F L\) comes from a cyclic extension of prime degree, so it either remains a field or splits. Splitting would make \(\gamma_L\) vanish. The map to \(S_0\) is defined at all \(L\)-points of \(S\), including \(v=\infty\), where the homogenized value of \(h\) is one by monicity. Its rational composite with a link extends over the parameter line by properness. The evaluation pulled back from Lemma~\ref{lem:norm-evaluation} is therefore constant along links and vanishes at \(w=\infty\).

A link in \(T_L\) starting in \(S_L\) with nonzero value starts at finite \(w\), so its projection meets only \(B_{\rm ex}\) at the starting point. Irreducibility and reducedness of the parameter line force the projection to factor through \(B_{\rm ex}\), and the hypothesis on \(D\) makes its projection to \(D_L\) constant. The link thus stays in \(S_L\) and its endpoint still has nonzero value. Since the value at the generic point is \(\gamma_L\), this applies to every successive link and keeps the chain over \(B_{\rm ex}\).
\end{proof}

A chain on a product projects to a chain in each factor. Its witness field must split the algebra at every marker that the projected chain leaves. Taking the tensor product turns these simultaneous splitting conditions into one divisibility condition on the degree.

\begin{lemma}[Splitting at several marked subvarieties]\label{lem:marked-splitting}
Let \(T\) be projective over \(k\), with morphisms to finitely many projective schemes \(T_j\to B_j\). On each \(B_j\) let \(D_j\) and \(\mathcal A_j\) satisfy the hypotheses of Lemma~\ref{lem:confinement}. Let \(F/k\) be a field extension and suppose \(x,y\in T(F)\) project to \(b_j(x),b_j(y)\) in \(B_j(F)\), with \(b_j(x)\) induced by the generic point of \(D_j\) and \(b_j(y)\ne b_j(x)\). Then every witness field for \(x,y\) splits all the \(F\)-algebras \(b_j(x)^*\mathcal A_j\), and
\[
 \DR(x,y;F)\ \subseteq\
 \ind\!\left(\bigotimes_j b_j(x)^*\mathcal A_j\right)\ZZ_{>0}.
\]
\end{lemma}

\begin{proof}
Project a chain over a witness \(L/F\) to each \(T_j\). It starts over the point of \(D_j(L)\) induced by the generic point, via \(k(D_j)\subseteq F\subseteq L\), and ends over a different point of \(B_j\). Lemma~\ref{lem:confinement} forces \(b_j(x)^*\mathcal A_j\) to split over \(L\). Thus \(L\) splits the tensor product and its degree is divisible by the index displayed above.
\end{proof}

\subsection{Models for norm equations}\label{subsec:norm-model}

To evaluate the crossing class we need a projective model with the crossing retained in its special fibre. Blowing up the base separates the coincident factors and gives candidate equations in the exceptional charts. Flatness identifies those equations with the closure of the generic norm model.

\emph{Flat norm charts.}
The monicity of the norm in its scalar coordinate gives the needed flatness. Choose a local basis of the finite locally free algebra of rank \(q\) containing \(1\), and write \(N(U_0\cdot1+U')=\det(U_0 I+m_{U'})\), where \(m_{U'}\) is multiplication by \(U'\). This is monic in \(U_0\), so the equation \(N(U)=P\) defines a flat chart. For \(N(U)=PW^q\), take the charts on which \(W\) or a norm coordinate other than \(U_0\) is nonzero. They cover the hypersurface because \(N(1)=1\), and the same monicity argument applies in each chart. Over a base flat over the integral parameter ring, the generic fibre of such a chart is therefore schematically dense.

\emph{The exceptional chart.}
When \(2q\) factors of the norm value coalesce in the special fibre, the blow-up displays their first-order separation in the coordinate \(y=r/\pi\). Its other chart locates the crossing at \(y=\infty\), the point used in the Brauer evaluation.

\begin{lemma}[Separating the norm factors]\label{lem:norm-blowup}
Let \(A\) be an excellent discrete valuation ring with uniformizer \(\pi\) and residue field \(\kappa\). Let \(B\) be an integral projective \(A\)-scheme with an open \(B^\circ\) smooth over \(A\), and let \(D^\circ\) be a smooth integral divisor on \(B^\circ_\kappa\). On \(B^\circ\) take the projective equation
\[
 N(U)=P W^q ,
\]
where \(N\) is the norm of a rank-\(q\) finite \'etale algebra \(\mathcal E\). The coordinates \(U\) take values in \(\mathcal E\otimes\mathcal L\) for a line bundle \(\mathcal L\), and \(P\) is a section of \(\mathcal L^{\otimes q}\). Near \(D^\circ\), suppose \(P=H\prod_{j=0}^{2q-1}(r-\pi e_j)\) in local trivializations, with \(r\) cutting out \(D^\circ\) transversely on the special fibre and \(\bar H\ne0\) at its generic point.

There is a projective model of the generic norm hypersurface over the blow-up of \(B\) along the closure of \(D^\circ\). Over \(F=\kappa(D^\circ)\) the exceptional line has coordinate \(y=r/\pi\), and the norm model on it has finite chart
\[
 N(U_\pi)=\bar H\prod_{j=0}^{2q-1}(y-\bar e_j)\,W^q .
\]
The crossing with the strict transform of the old special fibre is at \(y=\infty\), where the normalized norm value is \(\bar H\). The total model is smooth over \(A\) at the generic point of this exceptional norm fibre. These descriptions persist under finite extensions of the valuation ring, at each generic point of the base-changed marker.
\end{lemma}

\begin{proof}
Let \(\mathcal I\) be the invertible ideal of the centre on the blow-up over \(B^\circ\), with local generator \(\gamma\). Each of the \(2q\) factors \(r-\pi e_j\) belongs to \(\mathcal I\). Scaling the norm coordinates to \(U_\gamma=U/\gamma^2\) gives a regular equation \(N(U_\gamma)=(P/\gamma^{2q})W^q\) in the projective bundle of lines in \((\mathcal E\otimes\mathcal L\otimes\mathcal I^2)\oplus\mathcal O\). Extend the dual bundle as a coherent sheaf on the full projective blow-up. The schematic closure of the generic norm model in its projectivization, with the convention of one-dimensional quotients, gives the desired projective model.

The blow-up is flat over \(A\), and the divided norm equations are flat over the blow-up. Thus the schematic closure has those equations in both charts. In \(r=\pi y\) the factors become \(y-e_j\). In the chart \(\pi=r\lambda\) they become \(1-\lambda e_j\), and the special base is \(r\lambda=0\). Over the marker the two components meet at \(\lambda=0\), where the normalized norm value is \(\bar H\).

The first chart is smooth along the exceptional divisor by transversality of \(r\), and the right-hand side of the norm equation is nonzero at its generic point. After an \'etale splitting the chart \(W=1\) has a product equation with nonzero value. This makes the norm fibre smooth and geometrically integral there, and the local ring of the total model at its generic point is an excellent discrete valuation ring. After a ramified base change with \(\pi=u\pi_1^e\) for a unit \(u\) and a new uniformizer \(\pi_1\), the second chart has equation \(r\lambda=u\pi_1^e\). Its special fibre still has \(r\lambda=0\), and the first chart remains smooth at the exceptional generic point by base change.
\end{proof}

For the parametrizations we will also need to simplify the generic equation. When a polynomial and its translate occur with complementary exponents, and all but one factor of the polynomial form a norm, the norm factors can be absorbed into the coordinates. The remaining norm value is a ratio of linear factors.

\begin{lemma}[Cancelling shifted norm factors]\label{lem:shifted-norm}
Let \(L\) be a finite \'etale algebra of rank \(d\) over a field \(F\), with norm \(N\). Suppose the nonzero polynomial \(g(z)\) has the form \((z-\theta)N(h(z))\), where \(\theta\in F\) and \(h\in L[z]\). For \(c,s\in F^\times\), the change of coordinates over \(F(z)\) given by
\[
 U=h(z)h(z-s)^{d-1}(z-\theta-s)U'
\]
transforms the equation \(N(U)=c\,g(z)g(z-s)^{d-1}\) into
\[
 N(U')=c\,\frac{z-\theta}{z-\theta-s}.
\]
For \(N(U)=c\,g(z)^{d-1}g(z-s)\) the corresponding change gives \(N(U')=c(z-\theta-s)/(z-\theta)\).
\end{lemma}

\begin{proof}
The multiplier of \(U'\) has nonzero norm and is therefore invertible over \(F(z)\). Taking its norm cancels the two norm factors. The remaining powers simplify to the first ratio because \(N(z-\theta-s)=(z-\theta-s)^d\). The second formula follows by using \(z-s\) as the variable and \(-s\) as the shift.
\end{proof}

\Needspace{9\baselineskip}
\section{The arithmetic threefold}\label{sec:threefold}

We construct the tower \(Y\dashrightarrow X\dashrightarrow Z\) of the introduction starting with its rational target \(Z\). Comparing fibres over \(Z\) will give the Chow equality. To exclude odd witness degrees we then specialize at \(13\) and study chains on a conic surface.

\subsection{The two quotient maps}\label{subsec:threefold-maps}

Over \(\QQ(b,r)\) take the conic \(\xi^2-b\eta^2=f(r)\) with \(0\ne f\in\QQ[r]\). Its total space \(Z\) is rational since \(b=(\xi^2-f(r))/\eta^2\). The cubic base change \((b,z)\mapsto(b,r(b,z))\) gives \(X\). Adjoining \(\sqrt b\) splits the conic and gives the rational double cover \(Y\).

We choose the base change so that \(Y\dashrightarrow Z\) is an \(S_3\)-cover and the divisor \(r=0\) has positive genus on the new base after reduction at \(13\). The group action will allow us to apply Lemma~\ref{lem:quotient}, and the divisor will serve as the marker. Both requirements are met by
\[
 r=b^2+1+\frac{b(9z^2-b)}{z(z^2-b)}.
\]

\begin{proposition}[The quotient tower]\label{prop:threefold-tower}
Let \(p=13\), let \(r\) be the displayed function of \(b,z\), and set \(f(r)=\prod_{j=0}^{3}(r-jp)\). The conic
\begin{equation}\label{eq:threefold-norm}
 \xi^2-b\eta^2=f(r)W^2
\end{equation}
over \(\QQ(b,z)\) has function field \(\QQ(X)\) for a smooth projective threefold \(X\) over \(\QQ\). There is a degree-two parametrization \(Y\dashrightarrow X\) from a rational threefold \(Y\) and a degree-three map \(X\dashrightarrow Z\) to a rational threefold \(Z\). The tower is induced by \(H\subset G\), with \(H\simeq C_2\) and \(G\simeq S_3\).
\end{proposition}

\begin{proof}
\emph{The action on the base.}
Take independent variables \(u,t\). Let \(J(u,t)=(-u,1/t)\) and let \(R(t)=-1/(t+1)\) act trivially on \(u\). The relations \(R^3=J^2=1\) and \(JRJ=R^{-1}\) give \(G\simeq S_3\), with \(H=\langle J\rangle\). The function \(b=u^2\) is invariant. To find a second invariant, we multiply \(u\) by a function of \(t\) fixed by \(R\) and negated by inversion. Summing the inversion-odd function \(t-1/t\) over the powers of \(R\) gives
\[
 \beta(t)=\sum_{j=0}^{2}\left(R^j(t)-\frac{1}{R^j(t)}\right)
 =\frac{(t-1)(2t+1)(t+2)}{t(t+1)} .
\]
Cyclic permutation fixes the sum, and inversion negates it because it conjugates \(R\) to \(R^{-1}\).

Thus \(u\beta(t)\) is invariant. Adding \(b^2+1\) to form \(r\) leaves the field generated with \(b\) unchanged. With this shift the projection of the marker \(r=0\) to the \(b\)-line is totally ramified over the four roots of a quartic, forcing the genus to be at least two (Lemma~\ref{lem:threefold-marker}). Over \(\QQ(b,r)\) we recover \(u\) from \(u^2=b\) and \(t\) from the cubic equation \(\beta(t)=(r-b^2-1)/u\). The degree is at most six, and the six automorphisms force equality. Thus \(\QQ(u,t)^G=\QQ(b,r)\). The intermediate field is easier to see in the coordinates
\[
 z=u\frac{t+1}{t-1},
 \qquad t=\frac{z+u}{z-u}.
\]
The involution fixes \(z\) and changes the sign of \(u\), so \(\QQ(u,t)^H=\QQ(b,z)\). Substituting \(t=(z+u)/(z-u)\) into \(b^2+1+u\beta(t)\) recovers the displayed formula for \(r\).

\emph{The two rational varieties.}
Over \(\QQ(b,r)\) the conic \eqref{eq:threefold-norm} is geometrically integral because \(b\) and \(f(r)\) are nonzero. Taking its function field thus preserves the degrees in the base tower.

On \(W=1\), pass to \(\QQ(u,t)\) and write \(U=\xi+u\eta\), \(V=\xi-u\eta\). The equation \(UV=f(r)\) determines \(V\), leaving the rational field \(\QQ(u,t,U)\) of \(Y\). Since the action fixes \(\xi,\eta\) and \(J\) exchanges \(U,V\), taking \(H\)-invariants gives the conic field over \(\QQ(b,z)\) that defines \(X\). The \(G\)-invariants give the rational field of \(Z\) computed above. The tower is
\[
 Y\dashrightarrow X\dashrightarrow Z,\qquad
 \deg(Y/X)=2,\qquad \deg(X/Z)=3 .
\]
\end{proof}

We need one comparison point for the Chow equality and the specialization. Taking it from the split source gives the lift required for the quotient argument. A congruence then puts its reduction away from the exceptional component.

\begin{corollary}[The integral diagonal and comparison point]\label{cor:threefold-chow}
In the rational chart of \(Y\) with coordinates \(u,t,U\), choose \(y_0\in Y(\QQ)\) in the common open of Lemma~\ref{lem:quotient}, subject to \((u,t,U)\equiv(1,2,1)\pmod{13}\). Its image \(o\in X(\QQ)\) satisfies \([\eta_X]=[o_{\QQ(X)}]\) in \(\CH_0(X_{\QQ(X)})\) and lifts to the degree-two parametrization. Its reduction in the norm chart has \(b=1\), \(z=3\), and \(r=1\). The congruences can be imposed together with membership in any smaller nonempty open of the rational chart.
\end{corollary}

\begin{proof}
The congruences specify a Zariski dense set of rational triples, so they are compatible with the required open conditions on \(y_0\). Substitution in \(b=u^2\), \(z=u(t+1)/(t-1)\) and \(r=b^2+1+u\beta(t)\) gives \(b=1,z=3,r=1\) on reduction. Since \(U\), \(2\) and \(2u\) are units, the formulas \(V=f(r)/U\), \(\xi=(U+V)/2\) and \(\eta=(U-V)/(2u)\) also give integral values.

An order-two subgroup of \(S_3\) is malnormal, and both \(Y\) and \(Z\) are rational. The two fibre classes in Lemma~\ref{lem:quotient} are therefore \([\eta_X]+2[o_{\QQ(X)}]\) and \(3[o_{\QQ(X)}]\). Their equality gives the integral diagonal.
\end{proof}

\subsection{The marker at \(13\)}\label{subsec:threefold-marker}

The crossing argument needs two properties of the marker. Its positive genus prevents rational links from moving along it, and \(b\) must remain nonsquare in its function field.

\begin{lemma}[Genus and nonsquareness]\label{lem:threefold-marker}
Let \(k\) have characteristic zero or \(13\). On the open of the \((b,z)\)-plane where \(r\) is defined, the curve \(r=0\) is geometrically integral. Its smooth projective model \(M/k\) has genus at least two, and the function \(b\) gives a separable degree-three map \(M\to\PP^1_b\). The element \(b\) is nonsquare in the geometric function field.
\end{lemma}

\begin{proof}
Work over \(\overline{k}\). Write \(A=b^2+1\) and \(H=A^2+27b\). Clearing the denominator in \(r=0\) gives
\[
 Az^3+9bz^2-bAz-b^2=0 .
\]
The substitution \(x=Az+3b\) brings this to \(x^3-bHx+2b^2H=0\) over \(\overline{k}(b)\).

The quartic \(H\) has four simple nonzero roots. Indeed, \(H(0)=1\), and a repeated root would satisfy \(A^2=-27b\) and \(4bA=-27\). Hence \(A=4b^2\), so \(3b^2=1\) and \(16b=-81\). Squaring the latter equality and using \(3b^2=1\) gives \(256=27^3\), impossible in characteristic zero or \(13\).

At each root of \(H\), the cubic in \(x\) is Eisenstein. Hence the cover is integral over \(\overline{k}(b)\) and totally ramified at the four roots. The polynomial in \(z\) is primitive over \(\overline{k}[b]\) since \(A\) and \(9b\) are coprime, so the marker is geometrically integral. We can take its smooth projective model over the perfect prime field and extend scalars to \(k\). The four ramification points give \(2g(M)-2\ge -6+8=2\) by Riemann--Hurwitz. Finally, \(b\) is nonsquare in \(\overline{k}(b)\) and cannot become a square in the degree-three extension \(\overline{k}(M)\).
\end{proof}

\subsection{The two charts of the special fibre}

The chart \(w=r/p\) of the blow-up of \((p,r)\) separates the roots at \(0,1,2,3\). We also keep the chart at infinity. It records where the exceptional component meets the old special fibre, so it is needed to test whether a chain can leave.

\begin{proposition}[A projective model at \(13\)]\label{prop:threefold-model}
Let \(A=\ZZ_{(13)}\), \(p=13\), and let \(o\) be the comparison point of Corollary~\ref{cor:threefold-chow}. There is a projective \(A\)-model \(\mathcal X\) with generic fibre birational to \(X\), mapping to the blow-up \(\mathcal B\) of the original projective base along the closure of \((p,r)\). Write \(k_0\) for the residue field, \(D\) for the closure of the marker \(r=0\) in the original special base, and \(E\) for the exceptional component of the special base over \(D\). Let \(M\) be the smooth projective model of \(D\) and \(F=k_0(M)\). Over the generic point of \(D\), the part of \(\mathcal X_{k_0}\) lying above \(E\) is the smooth projective conic bundle \(S\) over \(\PP^1_F\) given at finite \(w\) by
\[
 \xi_p^2-b\eta_p^2=w(w-1)(w-2)(w-3)W^2 .
\]
It meets the part lying above the old component along the conic at \(w=\infty\). At the generic point of \(S\), the total model \(\mathcal X\) is smooth over \(A\) and has residue field \(F(S)\). The reduction of \(o\) projects off \(D\) in the original special base. These assertions also hold after base change to the valuation ring of a number field at any place above \(13\), using the marker and its function field over the new residue field.
\end{proposition}

\begin{proof}
Work where \(b,z,z^2-b\) are units. The numerator of \(r\) is cubic in \(z\). By separability of the cover in Lemma~\ref{lem:threefold-marker}, its \(z\)-derivative is nonzero at the generic point of the marker. Removing the singular locus of the marker retains the reduction of \(o\) at \(b=1,z=3,r=1\).

Apply Lemma~\ref{lem:norm-blowup} on \(B=\PP^1_A\times_A\PP^1_A\), taking \(q=2\), the algebra \(u^2=b\), the four factors \(r-jp\), and \(H=1\). Geometric integrality comes from Lemma~\ref{lem:threefold-marker}, and transversality from the derivative above. The exceptional chart \(w=r/p\) has norm value
\[
 P(w)=w(w-1)(w-2)(w-3).
\]
The four roots are distinct in characteristic \(13\), so \(P'(w)\ne0\) at each degenerate conic. This gives smoothness at the vertices and hence on all of \(S\). In the chart \(\lambda=p/r\), the normalized norm value \(\prod_{j=0}^3(1-j\lambda)\) equals \(1\) at \(\lambda=0\), giving the crossing conic in Figure~\ref{fig:threefold-crossing}. Lemma~\ref{lem:norm-blowup} also gives the exceptional valuation and the equations after base change.
\end{proof}

\subsection{The obstruction on the exceptional surface}\label{subsec:threefold-crossing}

Let \(M\) be the smooth projective model of the marker \(D\) and put \(F=\overline{\FF}_{13}(M)\). At the exceptional valuation the generic point of \(X\) specializes to that of the conic surface \(S/F\) over \(\eta_D\) (Proposition~\ref{prop:threefold-model}). After extending the residue constants to \(\overline{\FF}_{13}\), the residue field is \(F(S)\). The point \(o\) reduces to \(\bar o\) above \(r=1\) on the old component.

Consider the quaternion class
\[
 \gamma=(b,w(w-1))=(b,(w-2)(w-3))\quad\text{in }\Br(F(S)).
\]
The two expressions agree because the product of the second entries is a norm on \(S\). The four roots are distinct and \(b\) is nonsquare in \(F\) by Lemma~\ref{lem:threefold-marker}, so \(\gamma\) has order two by Lemma~\ref{lem:norm-evaluation}. At \(w=\infty\) we can replace \(w(w-1)\) by \(1-1/w\), which takes the value \(1\). Thus \(\gamma\) vanishes at the crossing.

Let \(L/F(S)\) be a finite extension on which \(\gamma\) remains nonzero. As in Lemma~\ref{lem:brauer-or-root}, consider a link starting at a point of \(S_L\) with nonzero evaluation. There \(w\) is finite, so the link starts away from the crossing. By irreducibility its projection to the special base lies in the exceptional component. Its projection to \(D\) is constant since it passes through \(\eta_D\) and \(M\) has positive genus. Thus the link lies on \(S_L\), where evaluation is constant by Lemma~\ref{lem:norm-evaluation}. Its endpoint is again away from the crossing. Inductively, no chain from the generic point of \(S\) can leave this surface.

Every residue witness \(L/F(S)\) reaching \(\bar o\) therefore splits \(\gamma\). For the quaternion division algebra \(Q\) representing \(\gamma\), the isomorphism \(Q\otimes_{F(S)}L\simeq M_2(L)\) makes \(L^2\) a left \(Q\)-vector space. Hence \(4\mid\dim_{F(S)}L^2=2[L:F(S)]\), giving evenness without any separability assumption.

\subsection{The exact degree sets}\label{subsec:threefold-degrees}

\emph{Arithmetic form of Theorem~\ref{thm:threefold}.}
Let \(X\) be a smooth projective \(\QQ\)-model of the function field of the conic \eqref{eq:threefold-norm} over \(\QQ(b,z)\), with \(p=13\) and \(r\) as above. Then \(X\) has an integral diagonal and a degree-two unirational parametrization over \(\QQ\). For every \(o\in X(\QQ)\) with a rational lift in the domain of the parametrization of Proposition~\ref{prop:threefold-tower} and every extension \(F/\QQ\),
\[
 \DR(X_F;F,o_F)=\Dunir(X_F;F)=2\ZZ_{>0}.
\]

\begin{mainproof}{Theorem}{thm:threefold}
Let \(\mathcal X\) be the norm model of Proposition~\ref{prop:threefold-model}. Resolve the graph to obtain \(X\leftarrow\widetilde X\to\mathcal X_{\QQ}\) with \(\widetilde X\) smooth and projective. In Corollary~\ref{cor:threefold-chow} choose \(y_0\) so that its image \(o_0\) lies in the common open of the three models and the finite \'etale tower. The fibre comparison for the malnormal subgroup of \(S_3\) gives \([\eta_X]=[(o_0)_{\QQ(X)}]\). The congruences in the corollary ensure that \(o_0\) reduces away from the marker.

We may compute witness degrees on \(\widetilde X\) by birational invariance and push the chains to \(\mathcal X_{\QQ}\). The marker and both generic conics are geometrically integral, so the same holds for the generic fibre and the component above \(E\). The model is smooth at the generic point of this component by Proposition~\ref{prop:threefold-model}. Since every residue witness has even degree by Section~\ref{subsec:threefold-crossing}, Proposition~\ref{prop:additive-degree-bounds} with \(\mathcal M=\mathcal T=\mathcal X\) gives the same parity over every extension of \(\QQ\).

The quadratic parametrization with lift \(y_0\) attains degree two. Corollary~\ref{cor:exact-degrees} now gives both exact degree sets for \(o_0\). Every point \(o\) with a rational lift to this parametrization is \(R\)-equivalent to \(o_0\) by Proposition~\ref{prop:invariance}. This equivalence persists over every extension of \(\QQ\), giving the assertion for \(o\).
\end{mainproof}

\begin{remark}[Specialization of the quadratic witness]
At the exceptional valuation of Proposition~\ref{prop:threefold-model}, \(b\) is a unit. The quadratic witness adjoins its square root. Since \(b\) is nonsquare in \(F\) and \(S\) is geometrically integral over \(F\), the residue extension over \(F(S)\) still has degree two. It splits \((b,w(w-1))\), as the crossing obstruction requires.
\end{remark}

\begin{mainproof}{Corollary}{cor:a1-example}
The threefold \(X_{\CC}\) of Theorem~\ref{thm:threefold} is unirational. Its integral diagonal gives universal \(\CH_0\)-triviality, hence stable \(\Aff^1\)-connectedness by \cite[Lemma~2.1.3 and Theorem~2.2.1]{Asok}.

By the generic-point criterion~\cite[Remark~2.3.5]{Asok}, \(\Aff^1\)-connectedness would give a chain from the generic point to a constant point over \(\CC(X)\) itself. This would make \(1\) a witness degree, contrary to Theorem~\ref{thm:threefold}.
\end{mainproof}

\section{Fourfolds with coprime parametrizations}\label{sec:coprime}

The conic bundle now has an extra base variable \(v\). The polynomial in \(v\) gives a base cover of odd degree for the second parametrization. It also introduces an alternative in the crossing argument. If a chain leaves the exceptional component, its field of definition splits a Brauer class or contains a root of this polynomial. On a product, the same field has to meet one of the two conditions in each factor.

\subsection{The norm equation and its parametrizations}\label{subsec:coprime-covers}

The two covers of the \(b\)-line arise from a single dihedral action. Fix an odd integer \(n\geq3\) and a primitive \(n\)-th root of unity \(\zeta_n\). On the \(u\)-line let the rotation and reflection act by \(u\mapsto\zeta_n u\) and \(u\mapsto u^{-1}\). Put
\[
 r=u^n,\qquad \theta=u+u^{-1},\qquad b=r+r^{-1}=T_n(\theta),
\]
where \(T_n\) is the monic polynomial determined by \(T_n(u+u^{-1})=u^n+u^{-n}\). The quotients by the rotation and the reflection have coordinates \(r\) and \(\theta\), respectively. They map to the common quotient, the \(b\)-line, with degrees \(2\) and \(n\).

For the degeneration we choose a marker of prime degree \(\ell\nmid n\), for instance \(\ell=2\). The degree-\(n\) cover then retains its degree over the marker. In the independent variables \(b,z,v\), set
\[
\begin{aligned}
 a&=b^2-4, & h_b(v)&=T_n(v)-b,\\
 F(b)&=\frac{(b-1)(b-3)}{(b-4)(b-5)},&
 g_b(z)&=z^\ell-F(b),\\
 c_t(b,z)&=\prod_{j=0}^{3}g_b(z-jt),&
 \Delta_t(b)&=\frac{ta}{b^2}.
\end{aligned}
\]
Choose \(t_*\in\CC\) transcendental over \(\QQ\) and take \(t=t_*\). Let \(X_n\) be a smooth projective model of the conic over \(\CC(b,z,v)\) with affine equation
\begin{equation}\label{eq:coprime-norm}
 U^2-aV^2=c_t(b,z)h_b(v)h_b(v-\Delta_t(b)).
\end{equation}
The right-hand side is nonzero, so the generic conic is geometrically integral. Each base extension in the two computations below therefore gives a function field extension of the same degree.

\emph{The degree-two parametrization.}
On the \(r\)-line we have \(\sqrt a=r-r^{-1}\). The product of \(U+\sqrt a V\) and \(U-\sqrt a V\) is prescribed by \eqref{eq:coprime-norm}, so either factor determines the other. This gives a rational source with coordinates \(r,z,v,U+\sqrt a V\).

\emph{The odd-degree parametrization.}
Over the \(\theta\)-line the quadratic extension \(\CC(\theta)(\sqrt a)=\CC(u)\) has the reflection as its involution, since inversion negates \(r-r^{-1}\). It pairs the roots
\[
 \theta_j=\zeta_n^j u+\zeta_n^{-j}u^{-1}\qquad (j\in\ZZ/n)
\]
of \(h_b\) by \(j\mapsto-j\). As \(n\) is odd, only \(\theta_0=\theta\) is fixed. Let \(Q(v)\) be the product of one monic linear factor from each pair. Then \(h_b(v)=(v-\theta)\Nm(Q(v))\), where the norm is from \(\CC(u)\) to \(\CC(\theta)\).

Shifting \(v\) gives the same factorization for the translated polynomial. After the change of coordinates in Lemma~\ref{lem:shifted-norm}, the only occurrence of \(v\) is in the quotient of the two remaining linear factors
\begin{equation}\label{eq:coprime-linear-fractional}
 U'^2-aV'^2=c_t(b,z)\frac{v-\theta}{v-\theta-\Delta_t(b)} .
\end{equation}
Solving for \(v\) leaves \(U',V'\) as independent coordinates over \(\CC(\theta,z)\). The source is therefore rational, of degree \(n\) by the base cover \(b=T_n(\theta)\).

By Proposition~\ref{prop:invariance}, both parametrizations give witnesses for a common comparison point. Transferring in \(\CH_0\) shows that the generic Chow class is killed by both \(2\) and \(n\). Their coprimality gives the integral diagonal.

\subsection{A degeneration in prime norm degree}\label{subsec:prime-degeneration}

View the complex fourfolds as base changes from \(\QQ(t)\) via \(t\mapsto t_*\). At the place \(t=0\), both shifts \(t\) and \(\Delta_t(b)\) vanish on the open where \(b\) is a unit. For the model over \(\QQ\) in Section~\ref{subsec:coprime-over-q}, we set \(t=17\) and reduce at \(17\).

As in the threefold, the blow-up separates the factors in \(z\) along an exceptional line. The factors in \(v\) reduce to a power of one polynomial. We do the calculation for a prime norm degree \(q\), using \(2q\) factors in \(z\), so that it also applies to Section~\ref{sec:minima}.

\emph{The family over a valuation ring.}
Let \(A\) be an excellent discrete valuation ring with uniformizer \(\tau\), and let \(q\) be a prime invertible in \(A\). Write \(\mathbf b=(b_1,\ldots,b_d)\) for the rational base coordinates. On an open over \(A\), suppose \(a\) is a unit and the monic polynomials \(g_{\mathbf b}(z),h_{\mathbf b}(v)\) have regular coefficients and degrees \(e,n\), respectively. Require also that \(g_{\mathbf b}(z)=0\) be finite \'etale there. Write \(N_a(U)\) for the norm in the algebra obtained by adjoining \(u\) with \(u^q=a\), expressed in the basis \(1,u,\ldots,u^{q-1}\). For a regular \(\delta\) vanishing modulo \(\tau\), take the norm value
\[
 \left(\prod_{j=0}^{2q-1}g_{\mathbf b}(z-j\tau)\right)
 h_{\mathbf b}(v)^{q-1}h_{\mathbf b}(v-\delta).
\]
Both fourfold models use \(q=2\), with \(\tau=t\) and \(\delta=\tau a/b^2\), taking \(t\) as a uniformizer at the respective place. The prime-degree blocks in Section~\ref{sec:minima} use \(\delta=\tau\).

\emph{The blow-up and its proper norm model.}
On the projective base \((\PP^1_A)^{d+2}\), homogenize in \(z,v\) above the chosen \(\mathbf b\)-open, with norm coordinates in \(\mathcal O(2e,n)\). The centre of the blow-up lies over \(g_{\mathbf b}(z)=0\) and carries the whole \(v\)-line. Forgetting \(v\) gives the marker \(D\), whose geometry will confine the projected links. A link over the generic point of \(D\) can still move in \(v\) and reach a root of \(h_{\mathbf b}\). The roots of \(g_{\mathbf b}\) are simple, so the centre is transverse and the finite \(z\)-chart has \(r=g_{\mathbf b}(z)\) as a local parameter there. Writing \(g_{\mathbf b}(z-j\tau)=r-\tau e_j\) and expanding modulo \(\tau^2\) gives \(\bar e_j=jg'_{\mathbf b}(\xi)\) at the generic root \(\xi\).

Modulo \(\tau\), the \(v\)-factors contribute \(h_{\mathbf b}(v)^q\). To normalize the \(z\)-factors, take \(w=(r/\tau)/g'_{\mathbf b}(\xi)\) and divide the rescaled norm coordinates by \(g'_{\mathbf b}(\xi)^2\). This gives the exceptional equation
\begin{equation}\label{eq:relative-marked-norm}
 N_a(U)=P_q(w)h_{\mathbf b}(v)^qW^q,\qquad
 P_q(w)=\prod_{j=0}^{2q-1}(w-j).
\end{equation}
The crossing is at \(w=\infty\), with norm value \(h_{\mathbf b}(v)^q\) after normalizing by \(w^{2q}\).

Let \(k\) be an algebraic closure of the residue field. In our applications its characteristic is zero or greater than \(2q-1\), so the roots of \(P_q\) are distinct. Here and below we use a smooth proper model of the geometrically integral marker \(D\) in the \((\mathbf b,z)\)-base.

We require that, over every extension \(L/k(D)\), any morphism \(\PP^1_L\to D_L\) through the point induced by the generic point of \(D\) be constant. The condition also confines links in the marker closure. Indeed, a link through its generic point induces a rational map to \(D\) on the common open, and properness extends that map to the whole line. Constancy on \(D\) forces constancy of the original projection.

In \eqref{eq:coprime-norm}, the four simple tame branch points of \(z^\ell=F(b)\) give \(2g(D)-2=-2\ell+4(\ell-1)\) by Riemann--Hurwitz. Thus \(g(D)=\ell-1>0\), giving the required constancy already for a double cover of genus one. The arithmetic marker below also has positive genus. For Section~\ref{sec:minima} the same argument applies to each curve in the product defining the marker.

Over \(F_D=k(D)\), work on the component \(Z\) over the exceptional divisor. On \(W=1\) and \(h_{\mathbf b}(v)\ne0\), divide the norm coordinates by \(h_{\mathbf b}(v)\). It follows that \(k(Z)\) is the function field of the norm variety
\begin{equation}\label{eq:relative-surface}
 N_a(U)=P_q(w)
\end{equation}
with \(v\) adjoined freely. The split norm over the generic \(w\) is a product equation with nonzero right-hand side, giving geometric integrality and hence regularity of \(k(Z)\) over \(F_D\).

Lemma~\ref{lem:norm-blowup} supplies the exceptional valuation, also after extending the valuation ring. To choose a comparison section away from the centre, take constant \(\mathbf b\) in the good open and \(z=v=\infty\). The homogeneous factors take value one there by monicity, so we can use \([U:W]=[1:0:\cdots:0:1]\), and the \(g_{\mathbf b}\)-factor at infinity keeps the section off the centre.

\subsection{The relative Brauer class and the field-degree alternative}\label{subsec:alternative}

Work in the exceptional field \(k(Z)\) of \eqref{eq:relative-surface} and suppose \(a\) is not a \(q\)-th power in \(F_D=k(D)\). Separate the first \(q\) factors of \(P_q\) as \(P_0\) and the other \(q\) as \(P_1\). The class for the crossing is
\[
 \gamma=(a,P_0(w))_q\in\Br(k(Z)).
\]
The two polynomials have simple disjoint roots, and \(F_D(\sqrt[q]{a})/F_D\) is cyclic of degree \(q\). The projection to \(D\) comes from blowing down and forgetting \(v\), with the crossing at \(w=\infty\). Lemma~\ref{lem:brauer-or-root} applied to \eqref{eq:relative-marked-norm} gives order \(q\) for \(\gamma\). Over a field with no root of \(h_{\mathbf b}\), the rescaling by \(h_{\mathbf b}(v)\) is available at every rational point, using its monic homogenization at \(v=\infty\). The Brauer evaluation then confines a chain to the exceptional component unless the field splits \(\gamma\). Thus a residue witness must split \(\gamma\) or contain a root of \(h_{\mathbf b}\).

\emph{The minimum and least odd degree for one fourfold.}
For the complex example at \(t=0\), the marker cover \(z^\ell=F(b)\) has degree \(\ell\) and is \'etale above \(b=2\) since \(F(2)\) is finite and nonzero. Thus \(a=b^2-4\) has valuation one at a point of \(D\) above \(b=2\) and is nonsquare in \(F_D\). The map \(v\mapsto T_n(v)\) has degree \(n\), so \(h_b\) is irreducible over \(k(b)\). Coprimality with \(\ell\) preserves its degree over \(F_D\), and regularity of \(k(Z)/F_D\) preserves it over \(k(Z)\).

The Brauer class has order two, so a splitting field has even degree. An odd residue witness must therefore contain a root of \(h_b\), whose degree over \(k(Z)\) is \(n\). Thus \(n\) divides the degree of that residue witness. In particular, degree one is impossible. Proposition~\ref{prop:additive-degree-bounds} puts each original witness degree in the additive set generated by \(2\) and \(n\). Indeed, we can push the chain to the proper norm model on a common smooth resolution, and the model has geometrically integral generic fibre and is smooth over the valuation ring at the generic point of \(Z\). Every odd degree in this additive set has an odd summand of size at least \(n\). The parametrizations attain both \(2\) and \(n\). This proves \(\rho_R(X_n)=2\) and \(\rhoodd(X_n)=n\), and \(g_R(X_n)=1\) follows from coprimality.

\Needspace{10\baselineskip}
\subsection{Independent obstructions on products}\label{subsec:coprime-products}

On a product, one extension has to satisfy the crossing condition in every factor. The factors in which the class splits contribute the index of their tensor product. The others contribute the degree of the compositum of their root fields. Work over the same algebraically closed residue field \(k\) with independent base coordinates. In factor \(i\), write \(q_i,D_i,Z_i\) for the norm prime, the marker and the exceptional component. Suppose \(h_i\) is separable and irreducible of degree \(n_i\) over \(k(\mathbf b_i)\), and write \(H=k(\prod_i Z_i)\). We assume
\begin{enumerate}[label=\textup{(\roman*)}]
 \item The degree \([k(D_i):k(\mathbf b_i)]\) is prime to \(n_i\).
 \item Some prime divisor on a model of \(D_i\) has valuation one on \(a_i\).
\end{enumerate}
Condition (i) preserves the root degrees on passage to the marker. To see what (ii) does, restrict the norm variables to scalars. This leaves a cyclic cover of each \(w\)-line that is independent of the marker coordinates. We can then give the \(a_i\) independent valuations and still retain those covers in the residue field.

\begin{lemma}[Independent parameters]\label{lem:independent-index}
Let \(F\) have a valuation \(v\) with ring \(A\), residue field \(\kappa\), and value group \(\Lambda\) free abelian of finite rank with a lexicographic order. Let \(a_1,\ldots,a_r\in F^\times\) have values forming part of a basis of \(\Lambda\). For \(1\le j\le r\), let \(L_j/F\) be cyclic of degree \(b_j\) with generator \(\sigma_j\), and let \(B_j\subset L_j\) be a \(\sigma_j\)-stable \(A\)-subalgebra free of rank \(b_j\). Suppose
\[
 \left(\bigotimes_{j=1}^r B_j\right)\otimes_A\kappa
\]
is a field, where the tensor product inside parentheses is over \(A\). Then the tensor product of the cyclic algebras \((L_j/F,\sigma_j,a_j)\) is division.
\end{lemma}

\begin{proof}
Put \(B=\bigotimes_j B_j\) and choose an \(A\)-basis. For a nonzero element of \(F\otimes_A B\), take the minimum valuation of its coefficients. Dividing by a coefficient of this value gives an element of \(B\) with nonzero reduction. Products of such reductions stay nonzero in the field \(B\otimes_A\kappa\), so the minimum defines a multiplicative valuation. In particular \(F\otimes_A B\) is a finite-dimensional domain and hence a field. Each \(\sigma_j\) preserves the valuation through its action on \(B\) and its bijection on the residue field.

Now write coefficients on the left in \(F\otimes_A B\). The cyclic generators \(x_j\) act on them by \(\sigma_j\) and satisfy \(x_j^{b_j}=a_j\). With weights \(v(a_j)/b_j\) on these generators, the basis monomials \(x_1^{e_1}\cdots x_r^{e_r}\), \(0\le e_j<b_j\), have distinct weights modulo \(\Lambda\). A nonzero sum has a unique least term. The least terms of two sums multiply to the unique least term of the product, since the automorphisms preserve valuations and the generating relations preserve weights. There are no zero divisors, so the tensor product is division.
\end{proof}

\begin{lemma}[Independent symbols and root fields]\label{lem:independent-marked-symbols}
Under (i) and (ii), the tensor product of the classes \(\gamma_i\) for \(i\in I\) has index \(\prod_{i\in I}q_i\) over \(H\) for any subset \(I\). Adjoining one root of \(h_i\) for each \(i\) in any subset \(J\) gives an extension of \(H\) of degree \(\prod_{i\in J}n_i\).
\end{lemma}

\begin{proof}
\emph{The index.}
In the norm chart \eqref{eq:relative-surface}, the scalar locus \(U_i=s_i\cdot 1\) has function field \(k(D_i\times C_i\times\PP^1_{v_i})\), where \(C_i\) is the cyclic curve \(s_i^{q_i}=P_{q_i}(w_i)\). At its generic point the derivative \(q_i s_i^{q_i-1}\) is nonzero, so the product of the scalar loci has a regular local ring in the product of the norm charts. In this ring both entries \(a_i,P_{i,0}(w_i)\) of each symbol are units.

It suffices to prove division over the function field of the product of the scalar loci. Indeed, the tensor product of the symbol algebras extends to an algebra free of finite rank over the local ring. In the projective space of its elements, the equation \(\det(L_x)=0\), where \(L_x\) is left multiplication by \(x\), cuts out the nonzero zero divisors up to scalar. By properness, an \(H\)-point of this locus specializes along a flag of regular parameters to a point over the scalar function field.

On that field, take the flag given by the divisors of \textup{(ii)} in the selected factors \(D_i\). Each \(a_i\) has value one at its own divisor and stays a unit along the others, so the selected values form a basis of the value group.

Write \(P_{i,0},P_{i,1}\) for the two factors of \(P_{q_i}\). Valuations at a root of each factor show that \(P_{i,0}(w_i)\) and \(P_{q_i}(w_i)\) are independent in \(k(w_i)^\times/k(w_i)^{\times q_i}\). In particular, \(P_{i,0}(w_i)\) remains a non-\(q_i\)-th-power on \(C_i\).

Passing to the divisor in any selected \(D_i\) leaves all the \(C_i\) and \(v_i\) factors independent. The covers of \(C_i\) obtained by adjoining \(\sqrt[q_i]{P_{i,0}(w_i)}\) are integral over the algebraically closed field \(k\). Their product remains integral after including the other factors, so the compositum of the residue extensions has degree \(\prod_{i\in I}q_i\).

Each \(P_{i,0}(w_i)\) is a unit along this flag. Exchange the generators in each symbol and invert the cyclic automorphism to use \(\sqrt[q_i]{P_{i,0}(w_i)}\) in the coefficient field and \(a_i\) as the parameter. Adjoining these unit roots to the valuation ring gives coefficient algebras whose tensor product has field reduction by the preceding calculation. Lemma~\ref{lem:independent-index} gives division of degree \(\prod_{i\in I}q_i\) on the scalar locus and hence over \(H\).

\emph{The root fields.}
By (i), the degree \(n_i\) of a root field survives passage to \(k(D_i)\), and it survives the regular extension to \(k(Z_i)\). The product of the resulting integral root covers over \(k\) is integral, so its generic algebra over \(H\) is a field of degree \(\prod_{i\in J}n_i\). It embeds into every field containing the chosen roots.
\end{proof}

Over a field that is not algebraically closed, the choice of comparison point matters. A parametrization gives a witness for any point in the \(R\)-class reached by its rational source.

\begin{proposition}[Degree bounds on a product]\label{prop:product-degree-bounds}
Take a product \(X=\prod_i X_i\) of smooth projective models of the generic fibres in Section~\ref{subsec:prime-degeneration} over a common valuation ring as in Proposition~\ref{prop:additive-degree-bounds}, with fraction field \(K\). Let \(o=(o_i)_i\) come from the comparison sections there. Assume the marker and valuation conditions (i) and (ii) above and suppose each \(n_i\) is prime to every \(q_j\). For a subset \(I\) of the factors put
\[
 b_I=\left(\prod_{i\in I}q_i\right)\left(\prod_{i\notin I}n_i\right),
 \qquad B=\{b_I:I\text{ a subset of the factors}\}.
\]
Each residue witness over algebraically closed constants has degree divisible by some \(b_I\). For every extension \(F/K\) this gives
\[
 \DR(X_F;F,o_F)\subseteq\langle B\rangle_+.
\]
Suppose that for each \(i\) there are parametrizations of \((X_i)_F\) of degrees \(q_i\) and \(n_i\), both sending an \(F\)-point of their respective domains to the \(R\)-class of \((o_i)_F\). Then \(\DR(X_F;F,o_F)\) contains every \(b_I\) and its positive multiples.
\end{proposition}

\begin{proof}
\emph{Divisibility on the special fibre.}
Let \(L/H\) witness a chain from the exceptional generic point of the product to the comparison point. Projecting the chain to each factor imposes all the conditions on this one field \(L\). Let \(I\) consist of the indices for which \(L\) splits \(\gamma_i\). In every other factor \(L\) contains a root of \(h_i\) by Lemma~\ref{lem:brauer-or-root}. Thus both the index of the tensor product for \(I\) and the compositum degree for its complement divide \([L:H]\). Lemma~\ref{lem:independent-marked-symbols} computes these two coprime numbers, giving
\begin{equation}\label{eq:ordered-factor-bound}
 b_I\mid[L:H].
\end{equation}

\emph{Specialization and attainment.}
The product model over the valuation ring has geometrically integral generic fibre and a geometrically integral component given by the product of the exceptional components. It is smooth at the generic point of this component by the charts of Section~\ref{subsec:prime-degeneration}. The two endpoints reduce to the pair used in \eqref{eq:ordered-factor-bound}. A common smooth projective resolution lets us push chains to the product model. Apply Proposition~\ref{prop:additive-degree-bounds} with this model for both \(\mathcal M\) and \(\mathcal T\). The original degree is a weighted sum of residue degrees, each divisible by some \(b_I\), with \(I\) possibly different for each field. This gives the bound \(\langle B\rangle_+\) over every extension of \(K\).

For the last assertion, taking one rational source per factor gives a parametrization of degree \(b_I\). The images of the \(F\)-points in its domain lie in the \(R\)-class of \(o_F\), since the componentwise relations give a relation on the product. Proposition~\ref{prop:invariance} gives the witness and Corollary~\ref{cor:degree-multiples} gives its positive multiples.
\end{proof}

For two factors with \(q_i=2\) and \(n_i=3\), the possible divisors from \eqref{eq:ordered-factor-bound} are \(4,6,9\). They correspond to splitting both quaternion classes, splitting just one and adjoining a root in the other factor, or adjoining roots in both. The additive bound on the original degree therefore allows \(10=4+6\). This equality alone gives no field of degree ten carrying a chain.

\begin{mainproof}{Theorem}{thm:coprime}
The marker checks in Section~\ref{subsec:alternative} give both conditions (i) and (ii) at the place \(t=0\). Since \(n\) is odd, Proposition~\ref{prop:product-degree-bounds} applies to \(m\) copies of the same family with independent base coordinates. Over \(\CC\) all comparison points are in the same \(R\)-class by unirationality. For \(B_m=\{2^i n^{m-i}:0\leq i\leq m\}\), we obtain
\begin{equation}\label{eq:coprime-ordered-sandwich}
 \bigcup_{b\in B_m}b\ZZ_{>0}\ \subseteq\
 \Dunir(X_n^m)\ \subseteq\ \DR(X_n^m)\ \subseteq\ \langle B_m\rangle_+ .
\end{equation}
The least generator of \(\langle B_m\rangle_+\) is \(2^m\), and an odd sum must contain the only odd generator \(n^m\). The product parametrizations attain both, so \(\rho_R(X_n^m)=2^m\) and \(\rhoodd(X_n^m)=n^m\). Transfer from the coprime degrees \(2^m,n^m\) gives the integral diagonal. Since \(2^m>1\), each power fails universal \(R\)-triviality and is retract irrational and stably irrational. The arithmetic case follows in Section~\ref{subsec:coprime-over-q}.

\subsection{The explicit pair over \texorpdfstring{\(\QQ\)}{Q}}\label{subsec:coprime-over-q}

For the version over \(\QQ\), we choose a comparison point that lifts rationally to both sources. The quadratic twist gives such a point and preserves the quaternion obstruction on reduction at \(17\).

Let \(X/\QQ\) be a smooth projective model of \eqref{eq:coprime-norm} with the data
\[
 n=3,\qquad \ell=5,\qquad
 F(b)=\frac{\prod_{j=3}^{7}(b-j)}{\prod_{j=8}^{12}(b-j)},\qquad
 a=3(4-b^2),\qquad t=17 .
\]
The conic \(x^2=3(4-b^2)\) contains \((2,0)\), so it gives a rational quadratic cover splitting the norm. The cubic \(h_b(v)=v^3-3v-b\) has discriminant \(27(4-b^2)=9a\). After adjoining a root \(\theta\), the remaining two factors form a norm from the extension by \(\sqrt a\). The cancellation in \eqref{eq:coprime-linear-fractional} gives a rational source of degree three over \(\QQ\).

\emph{A common comparison point.}
Substitute \(b=T_3(\theta)\) in the conic. The identity
\[
 4-T_3(\theta)^2=(4-\theta^2)(\theta^2-1)^2
\]
reduces the search to the conic \(y^2=3(4-\theta^2)\) via \(x=(\theta^2-1)y\). The line \(y=2(\theta-2)\) through \((2,0)\) meets it again at \((\theta_*,y_*)=(2/7,-24/7)\), giving \(b_*=-286/343\) and \(x_*=1080/343\).

Above \(b_*\), take \(z=v=\infty\) and \([U:V:W]=[1:0:1]\). Monicity gives a smooth point \(o\) of the conic, and we choose \(X\) to retain this chart.

At the quadratic lift use the slope from \((2,0)\), the coordinates \(1/z,1/v\) and the normalized split coordinate, which is nonzero at \(x_*\). At the cubic lift use \(\theta,1/z\) and \(u=U'/z^{2\ell}, w=V'/z^{2\ell}\). The factor absorbed in Lemma~\ref{lem:shifted-norm} is monic of degree three in \(v\), so its normalized value at infinity is one. Thus \((u,w)=(1,0)\) at the lift. Since \(c_t\) is monic of degree \(4\ell\) in \(z\), its normalization \(C=c_t(b,z)/z^{4\ell}\) also has value one there.

Put \(A=(u^2-aw^2)/C\) and \(\Delta=\Delta_t(b)\). Equation~\eqref{eq:coprime-linear-fractional} gives
\[
 A=\frac{v-\theta}{v-\theta-\Delta},\qquad
 \frac{1}{v}=\frac{A-1}{A(\theta+\Delta)-\theta}.
\]
At the lift \(A=1\) and the denominator is \(\Delta_t(b_*)\ne0\). The inverse is therefore regular there, and both parametrizations reach \(o\).

The lifts give witness degrees two and three over every \(F/\QQ\). By products and Corollary~\ref{cor:degree-multiples}, all positive multiples of \(2^i3^{m-i}\) are witness degrees for \(o_F^m\). Transfer from the coprime degrees \(2^m,3^m\) gives the integral diagonal over \(\QQ\).

\emph{Reduction at \(17\).}
Apply the blow-up of \((17,g_b(z))\) from Section~\ref{subsec:prime-degeneration} with \(q=2\). At \(17\) the marker \(z^5=F(b)\) is geometrically integral with ten distinct simple branch points, so tame Riemann--Hurwitz gives \(2g-2=-10+10\cdot4=30\), or \(g=16\). The residue \(F(2)=11\) is finite and nonzero, making the marker cover \'etale over \(b=2\), where \(a=3(4-b^2)\) has valuation one. The separable map \(v\mapsto v^3-3v\) has degree three, prime to the marker degree five, so \(h_b\) stays irreducible on the marker. These are the marker and valuation hypotheses of Proposition~\ref{prop:product-degree-bounds}.

At \(o\) we have \(b_*\equiv1\pmod{17}\), with \(F(1)\equiv2\) and \(a\ne0\). Since \(z=\infty\), the reduction lies off the exceptional component.

Proposition~\ref{prop:product-degree-bounds} now bounds the witness degrees by \(\langle B_m\rangle_+\) over every \(F/\QQ\), where \(B_m=\{2^i3^{m-i}:0\leq i\leq m\}\). Any comparison point lifting rationally to the quadratic source is \(R\)-equivalent to \(o\) by Proposition~\ref{prop:invariance}, so the same bounds hold for its powers.

Product parametrizations realize each \(b\in B_m\) over \(F\), and raising one source coordinate to a power gives every positive multiple. Conversely, a parametrization over \(F\) retains its degree over an algebraic closure, where this degree is a witness degree by Proposition~\ref{prop:invariance}\textup{(3)}. The bound over that closure puts it in \(\langle B_m\rangle_+\).
\end{mainproof}

\section{Even parametrizations and odd multisections}\label{sec:quadratic-fourfolds}

In Section~\ref{sec:coprime} the odd-degree cover gave a parametrization of the total space. Here every parametrization has even degree. For the fourfolds \(V_3\) and \(V_9\) of Theorem~\ref{thm:even-fourfolds}, the odd degree comes from a multisection. The equation defines a conic over the base with coordinates \((a,c,z)\). Forgetting \(z\) gives a fibration in surfaces over the \((a,c)\)-plane, and it is this fibration that admits the multisection. The generic surface becomes rational over the function field of the multisection. Transfer now gives two Chow relations, one from the multisection and the other from a degree-two parametrization.

\subsection{A criterion over a valued field}\label{subsec:quadratic-norm}

The marker \(g(z)=0\) supplies the multisection and, after reduction, confines rational chains. Over the field of a root \(\theta\), we group the factors of \(g\) other than \(z-\theta\) into a quadratic norm. Lemma~\ref{lem:shifted-norm} then lets us solve for \(z\). On reduction the shifted factors coincide and the marked point becomes the vertex of a conic. If the reduced marker is non-uniruled, a chain from this vertex to the comparison point forces a quaternion to split. We use a prime shift over \(\QQ\) and a transcendental shift over \(\CC\).

\begin{proposition}[Quadratic norm criterion]\label{prop:quadratic-criterion}
Let \(A\) be an excellent discrete valuation ring with fraction field \(k\) of characteristic zero and perfect residue field \(\kappa\) of characteristic different from two. Let \(\pi\) be a uniformizer, take \(0\ne s\in\pi A\) and \(\mu\in A^\times\), and put \(K=k(a,c)\). Let \(g\in K[z]\) be monic of odd degree \(d\), with coefficients in the Gauss ring \(A[a,c]_{(\pi)}\). Assume that \(g\) is irreducible over \(\overline{k}(a,c)\), its reduction \(\bar g\) is irreducible and separable over \(\overline{\kappa}(a,c)\), and the reduced marker \(\bar g(z)=0\) is geometrically non-uniruled. For a root \(\theta\) of \(g\) put \(E=K(\theta)\), and suppose
\[
 g(z)=(z-\theta)\Nm_{E(\sqrt{\mu a})/E}(h(z))
 \qquad\text{for some }h\in E(\sqrt{\mu a})[z].
\]
Then a smooth projective model \(X\) of the conic bundle
\begin{equation}\label{eq:conic}
 U^2-\mu a V^2=c\,g(z)g(z-s)W^2
\end{equation}
has an integral decomposition of the diagonal and a degree-two parametrization over \(k\). Its generic fibre over the \((a,c)\)-surface becomes rational over the field of a multisection of degree \(d\). If \(o\in X(k)\) lifts to a \(k\)-point in the domain of the quadratic parametrization, then for every extension \(F/k\)
\[
 \DR(X_F;F,o_F)=\Dunir(X_F;F)=2\ZZ_{>0}.
\]
\end{proposition}

\begin{proof}
\emph{The model and the marked point.}
Use the base open on which \(a,c\) are units, \(z\) is finite, and the coefficients of \(g\) are regular. Section~\ref{subsec:norm-model} gives flatness of the conic chart, so the closure \(\mathcal T\) in \((\PP^1_A)^3\times\PP^2_A\) retains this open in both fibres. Resolve \(\mathcal T_k\) preserving its smooth locus.

Take \(x=[0:0:1]\) over \(z=\theta\) as the point to specialize. The derivative in \(z\) at \(x\) is \(c\,g'(\theta)g(\theta-s)\). The two monic irreducible translates have distinct coefficients of \(z^{d-1}\), since their difference is \(\pm ds\) with \(ds\ne0\). They have no common root, and \(g\) is separable in characteristic zero. The derivative is therefore nonzero. This puts \(x\) in the smooth locus of the generic model and gives a lift to \(X\) over \(E\).

The reduction of \(x\) explains why we keep the singular model \(\mathcal T\). On the open \(\bar gW\ne0\) of the special fibre, the coordinates \(u=U/(\bar gW)\) and \(v=V/(\bar gW)\) give \(c=u^2-\bar\mu a v^2\). Thus \(a,z,u,v\) parametrize this open rationally. The chain we must study starts outside it, at the vertex over the generic point of \(\bar g=0\).

\emph{The two Chow transfers.}
The quadratic cover adjoins \(u=\sqrt{\mu a}\). On \(W=1\), recovering \(a=u^2/\mu\) and solving the split equation for \(U-uV\) leaves rational coordinates \(u,c,z,U+uV\). Nonsquareness of \(\mu a\) and geometric integrality of the generic conic give degree two.

To produce the odd annihilator, first work over \(E\) on \(W=1\). Lemma~\ref{lem:shifted-norm} gives a norm coordinate \(w\) with
\[
 \Nm_{E(\sqrt{\mu a})/E}(w)=c\frac{z-\theta}{z-\theta-s}.
\]
The generic surface over \(K\) is geometrically integral since the conic over \(K(z)\) is geometrically integral. Solving for \(z\) leaves the two coordinates of \(w\) free, proving rationality of the surface over \(E\). The conic itself remains nonsplit over \(E(z)\). Indeed, \(\mu a\) stays nonsquare in the odd-degree extension \(E/K\), so norms from \(E(\sqrt{\mu a})(z)\) have even valuation at \(z=\theta\), whereas the right-hand side has valuation one.

The vertex \(x\) has residue field \(E\), since its \(z\)-coordinate is \(\theta\). It spreads to a multisection of degree \(d\) over the \((a,c)\)-plane. Since \(d\) is odd, Lemma~\ref{lem:transfer} gives the integral diagonal from the coprime degrees \(2\) and \(d\).

For the degree calculation choose \(o_0\) as the image of a \(k\)-point of the quadratic source on the common open of the smooth projective and norm models. Its reduction on the proper norm model projects to a constant point, distinct from the generic point of the marker.

\emph{The reduced pair.}
Over \(\overline{\kappa}\) the shifted and unshifted factors both reduce to \(\bar g(z)\). Off the marker we divide the norm coordinates by \(\bar g\), obtaining the Severi--Brauer conic of \((\bar\mu a,c)_2\). The quaternion has nonsquare residue \(\bar\mu a\) at \(c=0\) and thus index two. The marker extension has odd degree over \(\overline{\kappa}(a,c)\) and preserves this index.

Where \(a,c\) are units the quaternion is Azumaya. The point \(x\) reduces to the vertex above the generic point of the geometrically non-uniruled marker, and \(\bar o_0\) projects to a constant point. Lemma~\ref{lem:marked-splitting} forces a witness for this reduced pair to split the quaternion and hence to have even degree.

\emph{From the marker to \(X\).}
The hypotheses on \(g,\bar g\) make the marker \(g(z)=0\) finite \'etale after shrinking the \((a,c)\)-base over \(A\), with geometrically integral generic and special fibres. Specialization on \(\mathcal T\) at the generic point of the special marker gives the reduced pair above. Write \(D/k\) for the generic marker. Proposition~\ref{prop:additive-degree-bounds} then gives evenness for the marked pair over \(F(D)\) for every extension \(F/k\). The lift of \(x\) is defined over \(k(D)=E\), so Lemma~\ref{lem:mark-valuation} passes the divisibility from the marked pair to the generic pair on \(X_F\).

The quadratic source realizes degree two at \(o_0\). Corollary~\ref{cor:exact-degrees} gives both exact degree sets at this point after every extension \(F/k\). Proposition~\ref{prop:invariance} puts every \(o\) with a rational lift in the same \(R\)-class as \(o_0\), and this equivalence persists over \(F\).
\end{proof}

For a transcendental shift, take \(A=\overline{\QQ}[s]_{(s)}\) and \(\mu=1\), with \(g\) defined over \(\overline{\QQ}(a,c)\). Then \(\bar g=g\). Whenever the marker and factorization satisfy the criterion, any embedding taking \(s\) to a transcendental \(s_*\in\CC\) gives the even degree sets for \eqref{eq:conic} over \(\CC\). The comparison point is arbitrary because the complexification is unirational.

\subsection{Two covers from a genus-two curve}

Both markers come from a product of two genus-two curves. We compute their root fields and study their geometry over algebraically closed constants. The norm factorizations then descend to \(\QQ\). Let \(K_0\) be algebraically closed of characteristic different from two and three, and let
\[
 C\colon y^3=f(t),\qquad f(t)=\frac{(t-1)(t-2)}{(t+1)(t+2)}
\]
denote the smooth projective curve. The four simple branch points give genus two. The deck generator \(\sigma(t,y)=(t,\zeta_3 y)\) is inverted by the involution \(\tau(t,y)=(-t,y^{-1})\).

Over independent coordinates \(u,v\), adjoin \(y_1^3=f(u)\), \(y_2^3=f(v)\) and put \(a=u^2,\ c=v/u\). Valuations at \(u=1\) and \(v=1\) give independence of the Kummer classes. Thus \(K_0(u,v,y_1,y_2)\) over \(K_0(a,c)\) has group \(C_3^2\rtimes\langle\tau_\Delta\rangle\), where \(\tau_\Delta=(\tau,\tau)\) inverts both deck generators.

\emph{Degree nine.}
The sum \(\theta_9=y_1+y_1^{-1}+y_2+y_2^{-1}\) is fixed by \(\tau_\Delta\). Its four summands have distinct deck characters, and those characters detect both deck directions. The sum therefore has orbit of size nine and generates the fixed field of \(\tau_\Delta\). Eliminating the first of the two sums \(y_1+y_1^{-1}\) and \(y_2+y_2^{-1}\) gives the resultant
\begin{equation}\label{eq:explicit-polynomial}
\begin{split}
 A(w)&=\frac{2(w^2+13w+4)}{(w-1)(w-4)},\\
 g_9(z)&=\Res_x\!\left(x^3-3x-A(a),\ (z-x)^3-3(z-x)-A(ac^2)\right).
\end{split}
\end{equation}
Since \(A(t^2)=f(t)+f(t)^{-1}\), each sum satisfies the corresponding cubic. Taking one root of each cubic and adding them gives exactly the nine distinct conjugates of \(\theta_9\). Thus the resultant is irreducible and separable.

\emph{Degree three.}
The degree-three field comes from first taking invariants of the anti-diagonal deck group \(\langle(\sigma,\sigma^{-1})\rangle\). Its fixed field is \(K_0(u,v,\lambda)\), where \(\lambda=y_1y_2\) and \(\lambda^3=\Phi=f(u)f(v)\). The involution \(\tau_\Delta\) inverts \(\lambda\), so it fixes \(\theta_3=\lambda+\lambda^{-1}\). The two terms have distinct nontrivial characters in the remaining deck group, giving three conjugates. Since \(v=cu\), changing the sign of \(u\) over \(K_0(a,c)\) inverts \(\Phi\). Thus
\[
 \theta_3^3-3\theta_3=\lambda^3+\lambda^{-3}
 =\Phi+\Phi^{-1}=\operatorname{Tr}_{K_0(u,c)/K_0(a,c)}(\Phi).
\]
Writing \(\Phi=(P_0-uP_1)/(P_0+uP_1)\) and expanding the trace gives the monic minimal polynomial
\begin{equation}\label{eq:simpler-cubic}
 g_3(z)=z^3-3z-\frac{2(P_0^2+aP_1^2)}{(a-1)(a-4)(ac^2-1)(ac^2-4)},
 \quad
 \begin{aligned}
 P_0&=(a+2)(ac^2+2)+9ac,\\
 P_1&=3(ac^2+ac+2c+2).
 \end{aligned}
\end{equation}
Here \(P_0^2-aP_1^2=(a-1)(a-4)(ac^2-1)(ac^2-4)\).

\subsection{Non-uniruledness of the markers}

\emph{The elliptic quotient.}
The elliptic quotient provides a map from the degree-nine marker to a product of curves of positive genus. Since \(C/\langle\sigma\rangle\) is the \(t\)-line, \(H^1(C,\OO_C)\) has no trivial character. The involution \(\tau\) inverts \(\sigma\) and exchanges the two nontrivial character lines. Its invariant line is \(H^1(C/\langle\tau\rangle,\OO)\), so \(C/\langle\tau\rangle\) has genus one.

\emph{The degree-nine marker.}
The degree-nine marker is birational to \((C\times C)/\langle\tau_\Delta\rangle\). It maps generically finitely to the product of the genus-one quotients, proving geometric non-uniruledness in characteristic zero and at \(5\).

Over \(K_0\) the degree-nine marker dominates the cubic marker by a map of degree three, induced by
\(\langle\tau_\Delta\rangle\subset G=\langle(\sigma,\sigma^{-1}),\tau_\Delta\rangle\).
Non-uniruledness need not descend under a generically finite map. Neither elliptic projection descends, since the order-three automorphism \(\sigma\) cannot act over the degree-two quotient \(C\to C/\langle\tau\rangle\). We therefore study \(H^2(\OO)\) on a resolution of the cubic marker. In characteristic zero a nonzero class suffices. In characteristic \(7\) we also check that Frobenius acts bijectively on the line it spans.

\begin{lemma}[A non-uniruledness test for surface quotients]\label{lem:ordinary-quotient}
Let \(S\) be a smooth projective surface over an algebraically closed field \(k\) of characteristic \(p>0\), with an action of a finite group \(G\) of order prime to \(p\). Suppose \(H^1(S,\OO_S)^G=0\) and \(H^2(S,\OO_S)^G\) is a line with bijective Frobenius. Then a smooth projective model of \(S/G\) is non-uniruled.
\end{lemma}

\begin{proof}
The tame quotient has rational singularities \cite[Theorem~2]{ChatzistamatiouRulling}, so a projective resolution \(M\) has the same structure-sheaf cohomology as the quotient. Finiteness and averaging identify this cohomology with the invariant cohomology of \(S\), compatibly with Frobenius. The hypotheses give a one-dimensional space \(H^2(M,W\OO_M)_{\QQ}\) over the fraction field of \(W(k)\) by \cite[Proposition~4.1]{PatakfalviZdanowicz}. Since \(M\) is smooth, it is \(W\OO\)-rational, and uniruledness would force this group to vanish by \cite[Proposition~4.7]{PatakfalviZdanowicz}.
\end{proof}

\emph{The degree-three marker.}
The cubic marker is birational to \((C\times C)/G\). By K\"unneth the anti-diagonal cubic action has no invariants in \(H^1(C\times C,\OO)\). In \(H^2\) its invariant lines are the tensor squares of the two cubic character lines. The involution exchanges the squares, leaving a one-dimensional space \(H^2(C\times C,\OO)^G\). In characteristic zero the quotient has rational singularities \cite[Proposition~5.20 and Theorem~5.22]{KollarMori}, so a resolution has geometric genus one and is non-uniruled.

In characteristic \(7\), regard the equation \(y^3=f(t)\) as a quadratic in \(t\). It becomes
\[
 (y^3-1)t^2+3(y^3+1)t+2(y^3-1)=0,
\]
with discriminant \(f_6(y)=y^6+34y^3+1\). This gives the hyperelliptic equation \(Y^2=f_6(y)\). The polynomial is squarefree modulo \(7\) because \(T^2-T+1\) has distinct nonzero roots and each has three distinct cube roots. The Hasse--Witt matrix has entry \((i,j)\) equal to the coefficient of \(y^{7i-j}\) in \(f_6(y)^3\) for \(1\le i,j\le2\) \cite[pp.~257--258]{HarveySutherland}. Modulo \(7\), the cube \((y^6-y^3+1)^3\) has coefficients \(6\) in degrees \(6\) and \(12\), and only multiples of \(3\) can occur as exponents. The matrix is \(6I_2\). Frobenius is therefore bijective on \(H^1(C,\OO_C)\), hence on \(H^2(C\times C,\OO)\) by K\"unneth. It commutes with the group action and so remains bijective on the invariant line. Lemma~\ref{lem:ordinary-quotient} gives geometric non-uniruledness at \(7\).

\subsection{The models over \texorpdfstring{\(\QQ\)}{Q} and a transcendental shift}\label{subsec:quadratic-arithmetic}

\begin{mainproof}{Theorem}{thm:even-fourfolds}
To descend the norm factorization to \(\QQ(a,c)\), we need the quadratic field over which the remaining roots occur in conjugate pairs. The two radicals give degree nine over \(\QQ(\zeta_3,u,v)\), hence degree nine over \(\QQ(u,v)\) and disjointness from the constant quadratic extension. There is therefore an involution \(\iota\) of \(\QQ(\zeta_3,u,v,y_1,y_2)\) that conjugates \(\zeta_3\) and fixes \(u,v,y_1,y_2\). Together with the deck group and \(\tau_\Delta\), it gives the full group of order \(36\) over \(\QQ(a,c)\).

These automorphisms descend to the fixed field of the anti-diagonal deck group. We use the full field for \(d=9\) and the fixed field for \(d=3\), of degree \(4d\) in either case.

Both \(\tau_\Delta\) and \(\iota\) fix \(\theta_d\) and invert the deck group of order \(d\). Their product fixes every conjugate of \(\theta_d\), and also \(u\sqrt{-3}\), since each changes the sign of one factor. Over \(E=\QQ(a,c)(\theta_d)\) its fixed field is therefore \(E(\sqrt{-3a})\), by degree and because \(-3a\) remains nonsquare in the odd-degree extension \(E/\QQ(a,c)\). The remaining involution pairs the other conjugates by inversion in the odd-order deck group and fixes \(\theta_d\). One factor from each pair gives
\[
 g_d(z)=(z-\theta_d)\Nm_{E(\sqrt{-3a})/E}(h(z)).
\]

Choose \(p_3=7\) and \(p_9=5\). The coefficients of \(g_d\) are integral at the Gauss valuation at \(p_d\). The branch points of \(C\) remain distinct at these primes, so the root and orbit calculations also give geometric irreducibility and separability on reduction. The corresponding markers are non-uniruled by the preceding argument. With \(s=p_d\) and \(\mu=-3\), Proposition~\ref{prop:quadratic-criterion} applies to a smooth projective model \(V_d\) of the conic bundle
\[
 U^2+3aV^2=c\,g_d(z)g_d(z-p_d)W^2,\qquad d=3,9.
\]
The split chart in the proof of the proposition supplies the quadratic source.
\end{mainproof}

Over \(\CC\) use a transcendental shift with \(A=\overline{\QQ}[s]_{(s)}\), \(g=g_d\), and \(\mu=1\). Since \(-3\) is a square in the constants, the same pairing gives the norm factorization over \(\overline{\QQ}(a,c)(\theta_d)\). Both markers are non-uniruled in the characteristic-zero residue field, so the criterion applies to each version.

\section{Tetrahedral fourfolds}\label{subsec:tetrahedral}

Two tetrahedral actions give fourfolds with both degree sets equal to \(3\ZZ_{>0}\). We use the plane over \(\QQ\) for the first action and \(\PP^1\times\PP^1\) over \(\QQ(i,\sqrt{-3})\) for the second. In each case a subgroup of order three gives a cubic norm fourfold. As in Section~\ref{sec:threefold}, the rational source supplies the parametrization and comparison of fibres over the rational quotient gives the Chow relation. At \(13\) a blow-up separates six roots on an exceptional line. A Brauer class of order three on the norm fibre forces every witness degree to be divisible by three.

\subsection{A criterion for the cubic norm}

Let \(L\) be the function field of a rational surface over a number field \(k\), with a faithful \(k\)-action of \(G=N\rtimes H\simeq A_4\), where \(N\simeq C_2^2\) and \(H\simeq C_3\). Put \(F=L^H\). Choose a nonconstant \(r\in L^G\) and set \(p=13\) and \(f(r)=\prod_{j=0}^{5}(r-jp)\). Over \(F\) consider the hypersurface
\begin{equation}\label{eq:tetrahedral-norm}
 \Nm_{L/F}(\xi)=f(r)W^3 .
\end{equation}
Let \(T\) be a smooth projective \(k\)-model of its function field. On the split chart \(U_0U_1U_2=f(r)\) over \(L\), extend the \(G\)-action by letting \(N\) fix the three norm coordinates and a generator of \(H\) cycle them. Write \(Y\) for a smooth projective \(k\)-model of this chart and \(Z\) for a smooth projective \(k\)-model of its quotient by \(G\).

\Needspace{10\baselineskip}
\begin{proposition}[Cubic norms from a tetrahedral action]\label{prop:tetrahedral-criterion}
Suppose \(Z\) is \(k\)-rational. Choose \(y_0\in Y(k)\) in the common finite \'etale open of Lemma~\ref{lem:quotient}, with image \(o\in T(k)\) where \(T\) agrees with the norm chart.

Choose a place of \(k\) unramified over \(p=13\). Suppose the quotient base with function field \(F\) has a projective model with an open smooth over the valuation ring at that place. Require \(r\) to be regular and the cover with field \(L\) to be a finite \'etale \(H\)-torsor on that open. We impose two further conditions on the reduction.
\begin{enumerate}[label=\textup{(\roman*)}]
 \item In the special fibre of this open, \(r=0\) cuts out a geometrically integral curve \(D\), transversely at its generic point. Its smooth projective model has positive genus, and the cubic cover above its generic point remains a field after algebraic closure of the residue constants.
 \item The point \(o\) reduces on the norm chart over this open at a point with \(r\) a unit.
\end{enumerate}
Then \(T\) has an integral decomposition of the diagonal over \(k\). For every extension \(k'/k\), using the image \(o_{k'}\) of \(o\), one has
\[
 \DR(T_{k'};k',o_{k'})=\Dunir(T_{k'};k')=3\ZZ_{>0}.
\]
\end{proposition}

\begin{proof}
\emph{The Chow equality over \(k\).}
The split chart has rational function field \(L(U_0,U_1)\). Descent identifies its \(H\)-fixed field with that of \eqref{eq:tetrahedral-norm}, giving the tower \(Y\dashrightarrow T\dashrightarrow Z\) of degrees three and four. On the four vertices \(G/H\) of the tetrahedron, a generator of \(H\) fixes one vertex and cycles the other three. Thus \(H\) is malnormal. Over \(k(T)\) the two orbits give \(\eta_T\) and a point of degree three above its image. Since \(o\) lifts to \(y_0\), the fibre above its image splits into four rational points. Both ends of the tower are rational, so Lemma~\ref{lem:quotient} gives \([\eta_T]=[o_{k(T)}]\) in \(\CH_0(T_{k(T)})\).

\emph{The exceptional fibre at \(13\).}
Write \(k_0\) for the residue field of the chosen place and \(F_M=k_0(D)\). Condition (i) gives both transversality and a cubic \(E_M/F_M\) that remains a field over algebraically closed residue constants. Since the chosen place is unramified over \(13\), \(p\) is a uniformizer. Lemma~\ref{lem:norm-blowup} applies to the cubic algebra and the factors \(r-jp\), with \(q=3\) and unit factor \(1\). The resulting exceptional norm fibre \(S\) has norm value \(\prod_{j=0}^5(w-j)\) at finite \(w=r/p\) and normalized value \(1\) at \(w=\infty\), where it meets the other component. By (ii) the reduction of \(o\) lies off the marker. The generic point of \(S\) gives a valuation with residue field \(F_M(S)\), and the same description holds after base change at any place above the chosen one.

\emph{The obstruction at the crossing.}
A rational link starting in \(S\) at finite \(w\) projects into the exceptional base component by irreducibility. The marker has positive genus, so the link is constant over the marker and stays in \(S\). A chain to \(\bar o\), which lies off the marker, must reach the crossing at \(w=\infty\). Apply Lemma~\ref{lem:brauer-or-root} with the cyclic field \(E_M/F_M\), \(h=1\), and the factors \(P_0=w(w-1)(w-2)\) and \(P_1=(w-3)(w-4)(w-5)\). The class with parameter \(P_0\) has order three and vanishes at the crossing. Every residue witness must split it, so its degree is divisible by three.

\emph{The exact degrees.}
Resolve the characteristic-zero map from \(T\) to the proper norm model, preserving the common chart containing \(o\). We can use the norm model for both \(\mathcal M\) and \(\mathcal T\) in Proposition~\ref{prop:additive-degree-bounds}. Its generic fibre is geometrically integral by the split norm description. Lemma~\ref{lem:norm-blowup} gives geometric integrality of the exceptional component and smoothness over the valuation ring at its generic point. Since (i) keeps the Brauer obstruction valid over algebraically closed residue constants, the proposition carries the restriction \(3\ZZ_{>0}\) to every extension of \(k\).

The rational lift \(y_0\) realizes the witness degree three. Corollary~\ref{cor:exact-degrees} gives both exact degree sets at \(o\) over every extension of \(k\).
\end{proof}

The next two calculations apply to both actions in Sections~\ref{subsec:tetra-plane} and~\ref{subsec:tetra-product}.

\emph{Rationality of the full quotient.}
Put \(K=k(r)\). We record the cyclic order of the three coordinates by the unique projectivity \(M\) sending \(U_i\) to \(U_{i+1}\) modulo three. Its coefficients on the chart \(U_0U_1U_2=f\) are unchanged by choosing a different first coordinate in the cycle. Were \(M\) affine, the ratio of consecutive differences would be a cube root of unity. That ratio varies with the independent variables \(U_0,U_1\), so we may normalize the denominator to \(t-\beta\). The eigenvalues of \(M\) have ratio a primitive cube root of unity, which makes the determinant of a representing matrix the square of its trace. Writing \(\alpha\) for the leading numerator coefficient, we obtain
\[
 M(t)=\frac{\alpha t-m}{t-\beta},\qquad m=\alpha^2-\alpha\beta+\beta^2.
\]
Write \(s_1=\sum_i U_i\) and \(s_2=\sum_i U_iU_{i+1}\), with indices modulo three. The relations \(U_iU_{i+1}=\alpha U_i+\beta U_{i+1}-m\) give
\[
 s_2=(\alpha+\beta)s_1-3m,\qquad
 f=\alpha\beta s_1-(\alpha^3+\beta^3).
\]
The first identity comes from summing the relations. For the second, multiply the relation for \(U_0U_1\) by \(U_2\) and substitute the other two. If \(\alpha\beta=0\), the product identity makes both coefficients algebraic over \(K\), so \(U_1=M(U_0)\) would contradict the independence of \(U_0,U_1\). Thus \(\alpha\beta\ne0\), and we can solve for \(s_1,s_2\) over \(K(\alpha,\beta)\). Adjoining one root \(U_0\) of the resulting cubic then recovers the whole triple by iteration of \(M\). The cyclic fixed field is therefore \(K(\alpha,\beta)\), giving a projective interpretation of Masuda's cyclic invariants \cite[Theorem~2.2]{HoshiKang}.

In both models the \(N\)-invariant split field is \(K(U_0,U_1)(s)\), with one extra independent coordinate \(s\). This leaves a descent problem for a projective line. An order-three linear lift of the action on \(s\) descends the two-dimensional vector space, so the line over \(K(U_0,U_1)^H\) is split.

\emph{The genus of the quotient marker.}
Over algebraically closed residue constants, write \(\widetilde M\) for the smooth projective curve above the marker and \(M=\widetilde M/H\) for the marker itself. We need positive genus of \(M\) to confine the projected links and connectedness of \(\widetilde M\to M\) to obtain the Brauer class of order three.

In each construction below, \(\widetilde M\) is a connected Klein four cover of the projective line \(\widetilde M/N\), with nine branch points of inertia order two. The action of \(H\) on this line has two fixed points, and the Klein four cover is unramified above them. Thus the nine branch points form three free \(H\)-orbits. The full quotient \(\widetilde M/G\) is a projective line, and the composite \(G\)-cover has five branch values of inertia orders \(2,2,2,3,3\).

For the degree-four map \(M\to\widetilde M/G\), inertia acts on the same four vertices \(G/H\). An involution has cycle type \((2,2)\), and an element of order three has type \((3,1)\). Both contribute two to the tame ramification divisor, so Riemann--Hurwitz gives \(2g(M)-2=-8+5\cdot2=2\). Thus \(M\) has genus two, and the connected cyclic cover \(\widetilde M\to M\) supplies the cubic field in condition~\textup{(i)} of Proposition~\ref{prop:tetrahedral-criterion}.

\subsection{The plane action over \texorpdfstring{\(\QQ\)}{Q}}\label{subsec:tetra-plane}

Write \(\Pi\) for the parameter plane with coordinates \([x:y:z]\). Let the Klein group \(N\) act by sign changes modulo simultaneous negation, and let cyclic permutation generate \(H\). The quotient \(\Pi_N=\Pi/N\) is the plane with square coordinates \([a:b:c]=[x^2:y^2:z^2]\). Normalize \(a+b+c=1\) and translate by the fixed point of the permutation, setting \(A=a-1/3,\ B=b-1/3,\ C=c-1/3\). Since \(A+B+C=0\), the plane \(\Pi_N\) has rational coordinates \(r,t\) given by
\[
 t=B/A,\qquad r=\frac{ABC}{A^2+AB+B^2}-1,\qquad
 A=-\frac{(r+1)(1+t+t^2)}{t(1+t)} .
\]
Cyclic permutation fixes \(r\) and sends \(t\) to \(-(1+t)/t\). This projectivity admits the order-three lift with rows \((-1,-1)\) and \((1,0)\). The \(N\)-invariant split field is \(K(U_0,U_1)(t)\), so the quotient argument gives rationality of \(Z\) over \(\QQ\).

\emph{The comparison point at \(13\).}
Use the \(13\)-adic place of \(\QQ\). The congruences \([x:y:z]\equiv[1:2:3]\) and \(U_0\equiv U_1\equiv1\pmod{13}\) define a Zariski dense set in the rational split chart, so we may choose \(y_0\) there and in the common open. The normalized squares reduce to \(a=1,b=4,c=9\), giving \(A=5,B=8,C=0\) and \(r=-1\) with denominator a unit. The squares are distinct and nonzero, placing the reduction in the free open for \(H\). With \(r\) and the split coordinates units, its image satisfies (ii) of Proposition~\ref{prop:tetrahedral-criterion}.

\emph{The marker and its cubic cover.}
Work over algebraically closed constants of characteristic \(13\). On \(\Pi_N\) put \(S=a+b+c\) and \((A,B,C)=(a,b,c)-(S/3)(1,1,1)\). The closure of \(r=0\) is the cubic
\[
 \Phi=ABC-S(A^2+AB+B^2)=0.
\]
Since \(C=-A-B\), the coefficients of \(\Phi\) as a linear polynomial in \(S\) are coprime, so the cubic is integral. Projection from the node \([1:1:1]\) identifies the normalization with the \(t\)-line, where \(t=B/A\). The two tangent directions \(1+t+t^2=0\) give distinct points over the node, precisely the fixed points of \(H\). The Klein four cover obtained by adjoining \(\sqrt{a/c}\) and \(\sqrt{b/c}\) is unramified at both points since both ratios are units there.

Its branch points lie on the coordinate lines. On \(a=0\) we have
\[
 27\Phi=-(b+c)(7b^2-4bc+7c^2).
\]
The quadratic has discriminant \(-180\) and takes the value \(18c^2\) at \(b=-c\). Thus the three intersections are simple and avoid the coordinate vertices. Cyclic symmetry gives nine distinct branch points, each with inertia of order two. At the intersections with \(a=0\) and \(b=0\) the valuation pairs of \((a/c,b/c)\) are \((1,0)\) and \((0,1)\), respectively. The two square classes are independent, so the cover is connected. The common calculation now gives genus two for the quotient marker and geometric connectedness of its cubic cover.

Over \(\ZZ_{(13)}\) the base of the norm equation is \(\Pi/H\). The action on \(\Pi\) is free at the generic point of the lifted marker and at the reduction of \(y_0\). On this free open the map \(\Pi\to\Pi/H\) is a finite \'etale \(H\)-torsor. To test transversality we can therefore pull \(r\) back to \(\Pi\). The map \(\Pi\to\Pi_N\) is also \'etale at the generic point of the lifted marker, since \(abc\ne0\) there. On \(\Pi_N\), in the chart \(S=1\) with \(t\) fixed, \(\partial r/\partial A=-t(1+t)/(1+t+t^2)\) is a unit at that point. Thus \(r=0\) cuts the marker transversely, completing the verification of (i).

\subsection{The action on \texorpdfstring{\(\PP^1\times\PP^1\)}{the product of two lines}}\label{subsec:tetra-product}

Now take \(k=\QQ(i,\sqrt{-3})\) and put \(\zeta=(-1+\sqrt{-3})/2\). On the quotient by \(N\) we choose coordinates on which the generator of \(H\) acts by multiplication by \(\zeta\) and \(\zeta^{-1}\). Their product gives the invariant used to define \(r\).

On the \(t\)-line the Klein group \(N=\langle t\mapsto-t,\ t\mapsto1/t\rangle\) has invariant \(v=t^2+t^{-2}\). Define
\[
 z=\frac{v-2\sqrt{-3}}{v+2\sqrt{-3}},\qquad h(t)=\frac{t+i}{t-i}.
\]
The order-three projectivity \(h\) normalizes \(N\), cycling its nonidentity elements. It acts on \(v\) by \(v\mapsto 2(v-6)/(v+2)\). The three branch values \(v=\infty,2,-2\) have distinct inertia subgroups of order two. In the \(z\)-coordinate they are \(1,\zeta^2,\zeta\), respectively. Since \(h\) cycles them in this order, it acts by \(z\mapsto\zeta^{-1}z\).

On \(L=k(u,t)\), let \(N\) fix \(u\) and let \(\tau(u,t)=(\zeta u,h(t))\) generate \(H\). The product \(uz\) is invariant, so \(a=u^3\) and \(r=a+1+uz\) both lie in \(L^G\). Adjoining \(u\) to \(k(a,r)\) determines \(z\), after which \(t\) has degree four. This gives \([L:k(a,r)]\le12\), and the twelve automorphisms give equality and identify \(L^G=k(a,r)\). The three elements in the \(H\)-orbit of \(u\) show that \(u\) generates \(L/L^H\).

The \(N\)-invariant split chart has coordinates \(u,r,U_0,U_1\), with \(U_2=f(r)/(U_0U_1)\). The action on the extra coordinate \(u\) has linear lift \(\operatorname{diag}(\zeta,1)\), giving the rational quotient by the descent argument.

\emph{The comparison point at \(13\).}
The simple roots \(3\) of \(z^2+z+1\) and \(5\) of \(z^2+1\) modulo \(13\) lift to \(\QQ_{13}\). Use the resulting unramified place of \(k\), where \(\zeta\equiv3\) and \(i\equiv5\). Impose \(u\equiv1,\ t\equiv2,\ U_0\equiv U_1\equiv1\) in the rational split chart. These conditions define a Zariski dense set, so we may take \(y_0\) in the common finite \'etale open as well. On reduction \(v=1=2\sqrt{-3}\), giving \(z=0\) and \(r=2\). In particular \(a,f(r)\) are units and the image \(o\) reduces to the required norm chart with \(r\) a unit, as in (ii).

\emph{The marker and its cubic cover.}
In the residue field, the equation \(r=0\) pulls the Klein four cover back to the \(u\)-line by \(z=-(u^3+1)/u\). The branch points are the roots of \(u^3+cu+1\) for \(c=1,\zeta,\zeta^2\). Each cubic has discriminant \(-31\), nonzero in characteristic \(13\). Subtracting two cubics shows their only possible common root would be zero, where both have value one. The nine branches are distinct and their inertia subgroups generate \(N\), so the cover upstairs is geometrically connected. The two fixed \(u\)-values \(0,\infty\) map to the unramified value \(z=\infty\), as required for the genus-two calculation.

The projective quotient base over the valuation ring is \((\PP^1\times\PP^1)/H\). The action extends and is free where \(u\) is finite and nonzero, in particular at the generic point of the marker and at the reduction of \(y_0\). On the free open the quotient is smooth and the cover is finite \'etale. Near the generic marker, the two maps \(u\mapsto a\) and \(t\mapsto z\) are \'etale, and \(r=a+1+uz\) is transverse in \(z\). Thus the map to the \((a,r)\)-plane is \'etale there and \(r=0\) cuts the marker transversely. This verifies (i), since the quotient marker again has genus two and its cubic cover is geometrically connected.

\Needspace{6\baselineskip}
\begin{mainproof}{Theorem}{thm:tetrahedral}
Apply Proposition~\ref{prop:tetrahedral-criterion} to the plane action of Section~\ref{subsec:tetra-plane} over \(\QQ\) and to the action of Section~\ref{subsec:tetra-product} over \(\QQ(i,\sqrt{-3})\). In each case the rational split chart maps to \(T\) with degree three, and the proposition gives the integral diagonal and both degree sets for the image of \(y_0\). Every comparison point admitting a rational lift to this parametrization lies in the same \(R\)-class by Proposition~\ref{prop:invariance}\textup{(3)}. This equivalence persists over every extension of the ground field.
\end{mainproof}

\section{Cyclic norms and the dimension bound}\label{subsec:shared-cyclic}

Theorems~\ref{thm:prescribed-degrees} and~\ref{thm:arithmetic-degrees} construct varieties with both degree sets equal to \(N\ZZ_{>0}\). Two covers of the same base give the integral diagonal by transfer. The first has degree \(N\) and makes the total space rational after pullback. The second has degree prime to \(N\) and makes the generic fibre rational over the marker field. To rule out the other witness degrees, we specialize to a marked pair whose witnesses must split an algebra of index \(N\).

Consider first the row \((2,3)\) over \(\QQ\). A cyclic cover of degree six, \(a=f_6(u)\), has subcovers of degrees two and three. Over the common base \(\QQ(a,c)\), they supply the two norm algebras. Pulling back by the full cover allows us to eliminate one norm coordinate in each equation since each algebra has a linear factor there. The resulting degree-six source is rational. It has a shared coordinate \(c\), two row coordinates \(u,z\), and \((2-1)+(3-1)\) free norm coordinates, giving dimension six.

For the marker we can take a cover of degree a power of five. Over its function field the norm factorizations give a multisection. In the reduction, the two cyclic algebras combine to one of index six, and passing to the reduced marker field preserves this index. Thus this one row contains the two Chow transfers and the degree obstruction.

For several rows, put \(b_j=\prod_i d_{ji}\) and \(N=\prod_j b_j\). Each row has its own cover of degree \(b_j\) and uses a different shift of the common parameter \(c\). Sharing \(c\) saves coordinates while the distinct shifts separate the ramification. We give the norm and index calculations here, then construct the covers and their markers in Section~\ref{subsec:prescribed-arithmetic}.

\subsection{Cyclic covers and norm factorizations}

Over the field of a root \(\theta\), the factors other than \(z-\theta\) must form a norm, as in Lemma~\ref{lem:shifted-norm}. Here \(A\) is the group of the extension over which the row cover becomes cyclic. Assigning the other roots equivariantly to cosets of \(A\) groups their factors into a norm while keeping track of descent.

\Needspace{8\baselineskip}
\begin{lemma}[Norm factorization from the root action]\label{lem:root-norm}
Let \(M/K\) be a finite Galois extension with group \(P\rtimes\Gamma\), where \(\Gamma=C_b\rtimes A\), \(C_b\) is cyclic of order \(b\), and \(|A|\) is prime to \(b\). Suppose every nonidentity element of \(C_b\) has no fixed point on \(P\setminus\{1\}\). If \(\theta\) generates \(E=M^\Gamma\) over \(K\) and \(g\) is its monic minimal polynomial, then
\[
 g(z)=(z-\theta)\Nm_{M^A/E}(h(z))
 \quad\text{for some }h\in M^A[z].
\]
\end{lemma}

\begin{proof}
Index the roots by \(P\), with \(\theta\) at the identity. For any other root, let \(S\subset\Gamma\) be its stabilizer. The fixed-point hypothesis gives \(S\cap C_b=\{1\}\), so \(S\) injects into \(A\) and has order prime to \(b\). In the affine action on \(\Gamma/A\simeq\ZZ/b\ZZ\), we can therefore average any \(S\)-orbit to find an \(S\)-fixed coset.

Send the chosen root to that coset and extend equivariantly over its orbit. Doing this for every orbit except \(\{\theta\}\) assigns all the remaining roots. The product of the linear factors over the identity coset is \(A\)-invariant and hence defines \(h\in M^A[z]\). The \(b\) embeddings of \(M^A\) over \(E\) are indexed by \(\Gamma/A\), so the norm multiplies these products over all cosets. This works even when \(M^A/E\) is non-Galois.
\end{proof}

\subsection{The obstruction algebra}

For the index calculation we work over algebraically closed constants, where the covers are cyclic. Let \(c_j=c-\delta_j\). At \(c_j=0\), the field from row \(j\) is totally ramified and the other row fields split locally. This determines the degree of their compositum, which we will use to compute the index of the tensor product.

\begin{lemma}[Index of the tensor product]\label{lem:shared-index}
Let \(k\) be algebraically closed of characteristic zero or prime to \(N=\prod_{j,i}d_{ji}\), and let the entries within each row be pairwise coprime. Set \(K_0=k(a_1,\ldots,a_r,c)\) and \(c_j=c-\delta_j\) for distinct \(\delta_j\in k\). The tensor product of all \((a_j,c_j)_{d_{ji}}\) has index \(N\) over \(K_0\). The index remains \(N\) over any finite extension \(E/K_0\) of degree prime to \(N\).
\end{lemma}

\begin{proof}
Write \(b_j=\prod_i d_{ji}\), \(F=k(c)\) and \(L_j=F(c_j^{1/b_j})\). At \(c=\delta_j\), a root of \(c_j\) gives an Eisenstein extension of the completion of degree \(b_j\). For \(j'\ne j\), the element \(c_{j'}\) is a unit whose residue has \(b_{j'}\) distinct \(b_{j'}\)-th roots in \(k\), since \(k\) is algebraically closed and its characteristic is prime to \(b_{j'}\). Hensel's lemma splits the latter root polynomials over \(k((c-\delta_j))\). Thus \(L_j\) still has degree \(b_j\) after adjoining the other row fields. Their compositum has degree \(\prod_j b_j\).

The tensor factors in row \(j\) combine to one cyclic algebra. Because the \(d_{ji}\) are pairwise coprime, the generators \(y_{ji}\) with \(y_{ji}^{d_{ji}}=c_j\) together generate \(L_j\). Choose integers \(u_{ji}\) with \(\sum_i u_{ji} b_j/d_{ji}=1\) and form \(x_j=\prod_i x_{ji}^{u_{ji}}\) from the complementary generators \(x_{ji}^{d_{ji}}=a_j\). Then \(x_j^{b_j}=a_j\). The B\'ezout identity modulo \(d_{ji}\) makes \(u_{ji}\) prime to \(d_{ji}\), so conjugation by \(x_j\) generates \(\Gal(L_j/F)\). The row algebra over \(K_0\) is therefore cyclic for \(L_jK_0/K_0\) with parameter \(a_j\).

Along the flag \(a_1=\cdots=a_r=0\) over \(F\), let \(A\) be the valuation ring. The tensor product of the coefficient algebras \(B_j=A\otimes_F L_j\) has residue field the compositum just computed. Lemma~\ref{lem:independent-index} therefore gives index \(N\) for the tensor product over \(K_0\).

Over a finite extension \(E/K_0\), the new index divides \(N\). A splitting field of degree the new index over \(E\) also splits the algebra over \(K_0\). Hence \(N\) divides the product of the new index and \([E:K_0]\), forcing the new index to be \(N\) when \([E:K_0]\) is prime to \(N\).
\end{proof}

\subsection{The affine chart in a proper norm model}\label{subsec:cyclic-proper-model}

For the confinement argument, a point off the marker must split the cyclic algebra. In composite degree, the projective norm hypersurface can have a point at infinity from a nonzero element of norm zero even when the algebra is nonsplit. The scheme of left ideals has the required splitting property and retains the affine norm equation in a Grassmannian chart.

Let \(\mathcal E/\mathcal O\) be a cyclic finite \'etale algebra of rank \(d\) with generator \(\sigma\), and let \(\xi\) be a regular norm value. Form the rank-\(d^2\) algebra \(\bigoplus_{\nu=0}^{d-1}\mathcal E y^\nu\) with \(y\lambda=\sigma(\lambda)y\) for \(\lambda\in\mathcal E\) and \(y^d=\xi\). Its left-ideal scheme is the closed subscheme of the Grassmannian of rank-\(d\) subbundles cut out by stability under left multiplication. Over \(\xi\ne0\) it is the Severi--Brauer scheme of the cyclic algebra. At \(\xi=0\) it contains the marked ideal \(\mathcal E y^{d-1}\).

In the chart where projection onto \(\mathcal E y^{d-1}\) is an isomorphism, the ideal is generated over \(\mathcal E\) by
\[
 w=y^{d-1}+w_{d-2}y^{d-2}+\cdots+w_0 .
\]
Starting with \(\sigma(w_{d-2})=U\), the condition \(yw=Uw\) recursively gives \(\sigma(w_{i-1})=Uw_i\) for \(1\leq i\leq d-2\) and ends with \(\xi=Uw_0\). Eliminating the coefficients gives \(\Nm_{\mathcal E/\mathcal O}(U)=\xi\). Conversely the same recursion makes \(\mathcal E w\) a left ideal, and at \(\xi=0\) its marked ideal is the point \(U=0\).

Over a field with \(\xi\ne0\), the chart is nonempty after splitting the algebra and hence dense in the geometrically integral Severi--Brauer variety. Left ideals here are right ideals of the opposite algebra, whose class generates the same Brauer subgroup. For the norm description over perfect fields, see \cite[Proposition~7.1.12]{CTSkorobogatov}.

\subsection{The common norm value and the marked point}\label{subsec:row-lift}

Over the marker field we can choose the directions of the norm variables freely and then scale them to have equal norms. The one remaining scalar parameter will give us the curve through the marked point.

\emph{Rationality over the marker field.}
Let \(E\) have characteristic zero and let the row entries \(d_i\) be pairwise coprime, with product \(b\). Let \(L_i\) be a finite \'etale \(E\)-algebra of degree \(d_i\) with norm \(\Nm_i\). Suppose that for some \(\theta\in E\) the nonzero polynomial \(g\) factors as \(g(z)=(z-\theta)\Nm_i(h_i(z))\) with \(h_i\in L_i[z]\) for every \(i\). For \(c,s\in E^\times\), Lemma~\ref{lem:shifted-norm} brings \(\Nm_i(U_i)=c\,g(z)g(z-s)^{d_i-1}\) to
\begin{equation}\label{eq:common-norm-values}
 \Nm_i(w_i)=c\,\frac{z-\theta}{z-\theta-s}.
\end{equation}

We separate the scalar and projective coordinates as in \cite[\S0(c), Lemma~1]{BCTSSD}. In each algebra choose a basis beginning with \(1\) and write \(w_i=\lambda_i v_i\) on the open where the first coordinate \(\lambda_i\) and the norm are nonzero. The first coordinate of \(v_i\) is \(1\).

For the row \((2,3)\), index the two norms by their degrees and put \(p_i=\Nm_i(v_i)\). We need \(p_2\lambda_2^2=p_3\lambda_3^3\). Taking \(t=\lambda_2/\lambda_3\) gives
\[
 \lambda_2=t^3\frac{p_2}{p_3},\qquad
 \lambda_3=t^2\frac{p_2}{p_3},\qquad
 \Nm_2(w_2)=\Nm_3(w_3)=t^6\frac{p_2^3}{p_3^2}.
\]
Thus the two directions and \(t\) determine the common norm and, when this differs from \(c\), also \(z\).

For a general row let \(B\) be the function field over \(E\) of the product \(\prod_i\PP^{d_i-1}\) of the spaces of directions. Write \(p_i=\Nm_i(v_i)\in B^\times\) and let \(u\) be the common norm in \eqref{eq:common-norm-values}. As \(u\) is a fractional linear coordinate in \(z\), we have \(B(u)=B(z)\). Over \(B(u)\) the equations \(\lambda_i^{d_i}=u/p_i\) define an algebra of dimension \(b=\prod_i d_i\) by successive monic relations.

Put \(e_i=b/d_i\). Pairwise coprimality of the \(d_i\) gives \(\gcd_i e_i=1\), so we can choose integers \(m_i\) with \(\sum_i m_i e_i=1\). The \(\lambda_i\) are units, and
\[
 t=\prod_i\lambda_i^{m_i}
 \qquad\text{satisfies}\qquad
 t^b=\frac{u}{\prod_i p_i^{m_i e_i}}.
\]
The polynomial for \(t\) is Eisenstein at \(u=0\). Hence \(B(u)[t]\) is a field of degree \(b\) over \(B(u)\) and exhausts the algebra. Solving for \(u\) identifies this field with \(B(t)\), proving rationality of the row over \(E\). For \((2,3)\), the identity \(3-2=1\) recovers \(t=\lambda_2/\lambda_3\).

\emph{The scalar curve.}
Taking \(v_i=1\) and \(\lambda_i=t^{e_i}\) gives common norm \(t^b\). Solving \eqref{eq:common-norm-values} for \(z\) yields
\begin{equation}\label{eq:formal-arc}
 z(t)=\theta+\frac{s t^b}{t^b-c},
 \qquad w_i(t)=t^{b/d_i}.
\end{equation}
The factors multiplying the \(w_i\) back to the \(U_i\) are polynomial in \(z\). Thus the curve extends to \(t=0\), where \(z=\theta\) and \(U_i=0\) for every \(i\). Because \(z(t)\) is nonconstant, only finitely many \(t\) meet a zero or pole in the change of coordinates. At a general \(t\) the norms are nonzero, so each equation has nonzero derivative in the radial direction of its own norm variables. The point on the original chart is smooth.

Use the same \(t\) in every row. A general value gives a point in the common smooth chart over the simultaneous marker field. Properness extends the lift of the curve to \(t=0\), giving a point over that field above the simultaneous marked point.

\subsection{Least dimension of the array construction}\label{subsec:dimension-bound}

Each new row adds two base coordinates. If splitting an entry requires a new row, the dimension drops only when we save more than two norm coordinates. At a minimum we can take all entries to be prime or equal to \(4\).

\Needspace{11\baselineskip}
\begin{proposition}[Minimum over arrays]\label{prop:array-dimension}
Fix \(N\geq2\). Write \(e_p=v_p(N)\) for each prime \(p\), and put
\[
 r_*=\max\bigl(\{1,\lceil e_2/2\rceil\}\cup\{e_p:p>2,\ p\mid N\}\bigr).
\]
The minimum of \(1+2r+\sum_{j,i}(d_{ji}-1)\) over the arrays with product \(N\) in Theorem~\ref{thm:prescribed-degrees} is
\[
 1+2r_*+\sum_{\substack{p>2\\p\mid N}}e_p(p-1)
   +e_2+\max(0,e_2-r_*).
\]
\end{proposition}

\begin{proof}
First replace any entry with several prime divisors by its coprime prime-power factors in the same row, decreasing \(\sum_{j,i}(d_{ji}-1)\). Splitting \(p^a\) into \(p^{a-1}\) and \(p\) saves \((p-1)(p^{a-1}-1)\) in that sum. This covers the two dimensions needed for a separate row whenever \(p\) is odd and \(a\geq2\), or \(p=2\) and \(a\geq3\). Repeating the operation leaves only primes and \(4\).

The \(e_p\) copies of each odd prime \(p\) occupy distinct rows, and the factors of two occupy at least \(\lceil e_2/2\rceil\) rows. With \(r\) rows, each entry \(4\) combines two factors of two in one row, so the fewest such entries is \(\max(0,e_2-r)\). The contribution at two is then \(e_2+\max(0,e_2-r)\).

Distinct primes can be placed independently, and at \(r=r_*\) the count attaining the maximum in its definition fills every row. An additional row costs two dimensions and saves at most one in the contribution at two, so \(r_*\) attains the minimum.
\end{proof}

For \(N=4,6\), the one-row arrays \((4)\) and \((2,3)\) give dimension six over \(\QQ\). For \(N=12\), the row \((4,3)\) gives dimension eight over \(\QQ(\sqrt{3})\) and \(\CC\), and the two rows \((2,3)\) and \((2)\) give dimension nine over \(\QQ\). The smallest arrays for \(N=2,3\) have dimensions four and five, respectively. The dedicated constructions in Sections~\ref{sec:threefold} and~\ref{subsec:tetrahedral} give dimensions three and four.

\section{Arithmetic realizations of the cyclic norm construction}\label{subsec:prescribed-arithmetic}

Fix an array with \(d_{ji}\geq2\) pairwise coprime within each row, and let \(N=\prod_{j,i}d_{ji}\). We construct one cover of degree \(b_j\) for each row, over the fields in Theorem~\ref{thm:arithmetic-degrees}. Its subcovers supply the individual norm algebras. Together the row covers yield the degree-\(N\) parametrization, while the marker fields supply a multisection of degree prime to \(N\). To use all the markers in one specialization, we need a common prime at which each retains its degree and its map to a product of positive-genus curves.

\subsection{Row covers and their markers}

Let \(b\) be the product of the entries of a row and \(\zeta_b\) a primitive \(b\)-th root of unity. Over \(\QQ\), we seek a degree-\(b\) map \(a=f_b(u)\) that becomes cyclic over a field \(k_b\subseteq\QQ(\zeta_b)\) of degree prime to \(b\). Write \(\sigma\) for the deck generator and use its diagonal action on independent variables \(u,v\) to choose an invariant \(c'\) with \(\QQ(u,v)=\QQ(u,c')\). The extension \(k_b(u,c')/K\), with \(K=\QQ(a,c')\), then has group \(\Gamma=C_b\rtimes A\). Here \(C_b=\langle\sigma\rangle\), and \(A=\Gal(k_b/\QQ)\) fixes \(u,c'\) and acts on \(C_b\) by conjugation.

For a row of distinct primes with \(\gcd(b,\varphi(b))=1\), use \(f_b(u)=u^b\), \(c'=v/u\), and \(k_b=\QQ(\zeta_b)\).

For the singleton \(4\) and the pair \((2,p_0)\) with \(p_0\equiv3\bmod 4\), take multiplication by \(b\) on a quadratic norm-one torus. In degree \(4\) choose \(\alpha=\zeta_4=\sqrt{-1}\). In degree \(2p_0\), take a generator \(\alpha\) of the quadratic subfield of \(\QQ(\zeta_{p_0})\) with \(\alpha^2\in\QQ^\times\). This field is imaginary because \(-1\) is a nonsquare modulo \(p_0\). The coordinate \(x\) identifies the torus with the multiplicative group after extending scalars, and the torus power maps and diagonal invariant are
\[
 x(t)=\frac{1+\alpha t}{1-\alpha t},
 \qquad f_m(t)=x^{-1}(x(t)^m),
 \qquad c'=\frac{v-u}{1-\alpha^2uv}.
\]
Here \(m\geq1\) and \(x^{-1}\) is the inverse fractional linear map. Quadratic conjugation inverts \(x(t)\), so \(f_m\) is defined over \(\QQ\). In the \(t\)-coordinate, multiplication by \(\zeta_b\) becomes
\[
 \sigma(t)=\frac{t+\lambda_b}{1+\alpha^2\lambda_b t},
 \qquad \lambda_b=\frac{\zeta_b-1}{\alpha(\zeta_b+1)}.
\]
Complex conjugation inverts \(\zeta_b\) and negates \(\alpha\), so the coefficients of \(\sigma\) belong to the real subfield \(k_b\) of \(\QQ(\zeta_b)\). In degree \(4\), \(\sigma(t)=(t+1)/(1-t)\) is defined over \(\QQ\). In degree \(2p_0\), \([k_b:\QQ]=(p_0-1)/2\) is odd and prime to \(p_0\). In particular, the row \((2,3)\) uses \(\alpha^2=-3\) and \(\lambda_6=1/3\), so its degree-six cover is already cyclic over \(\QQ\). For the diagonal action, \(x(c')=x(v)/x(u)\) shows that \(c'\) is invariant, and \(v=(u+c')/(1+\alpha^2uc')\) shows that it recovers \(v\) over \(\QQ(u)\).

For the degree-\(d\) subcover \(u_d\mapsto a\), take \(u_d=u^{b/d}\) for the power map and \(u_d=f_{b/d}(u)\) for the torus. Over algebraically closed constants these are Kummer covers of \(a\) and \(x(a)\), respectively.

For arbitrary rows take \(k=\QQ(\zeta_N+\zeta_N^{-1})\). For \(b>2\) put \(\alpha=\zeta_b-\zeta_b^{-1}\) with \(\zeta_b\in\QQ(\zeta_N)\). As before, conjugation defines \(f_m\) and \(c'\) over \(k\). Now \(\lambda_b=\zeta_b/(\zeta_b+1)^2\) lies in \(k\) as well. For \(b=2\) use the square map. In both cases \(k_b=k\), so the cover and all its subcovers are cyclic over \(k\).

We need a marker of degree prime to \(b\). To obtain the norm factorization of Lemma~\ref{lem:root-norm}, we arrange that no nonidentity rotation fixes a nonzero vector in the new deck group. The quotient curves will control rational links after reduction.

\Needspace{10\baselineskip}

\begin{lemma}[A cover defining the marker]\label{lem:arithmetic-auxiliary}
Let \(k\) be a number field and \(a=f_b(u)\) a rational row cover of degree \(b\geq2\) with the following properties. Over a finite Galois extension \(k_b/k\) of degree prime to \(b\), the deck group is \(C_b=\langle\sigma\rangle\), acting by fractional linear transformations. In independent coordinates \(u,v\), let \(c'\) be an invariant of the diagonal deck action with \(k(u,c')=k(u,v)\). Suppose \(k_b(u,c')/K\), with \(K=k(a,c')\), has group \(C_b\rtimes A\), where \(A=\Gal(k_b/k)\) fixes \(u,c'\).

Take a prime \(\ell\nmid b\) for which \(k(\zeta_\ell)\) and \(k_b\) are linearly disjoint over \(k\). There is a monic \(g\in K[z]\) whose root \(\theta\) generates a field \(E=K(\theta)\) of degree a power of \(\ell\) over \(K\), geometrically integral over \(k\), with
\[
 g(z)=(z-\theta)\Nm_{E(u)/E}(h(z))
 \quad\text{for some }h\in E(u)[z].
\]
At all but finitely many places of \(k\), the reduction of \(g\) is geometrically irreducible and separable. Over algebraically closed residue constants its marker maps generically finitely to a product of positive-genus curves.
\end{lemma}

\begin{proof}
\emph{Construction of the cover.} Write \(\Gamma=C_b\rtimes A\) with \(A=\Gal(k_b/k)\), choose a primitive \(\ell\)-th root of unity \(\zeta_\ell\), and work first over \(k'=k_b(\zeta_\ell)\). Let \(J=\Gal(k(\zeta_\ell)/k)\) with character \(\chi\colon J\to\mathbb F_\ell^\times\) on \(\zeta_\ell\). The assumed disjointness of the two constant extensions gives an action of \(\Gamma\times J\) on \(k'(t)\). The subgroup \(C_b\) acts by deck transformations, and \(A\times J\) acts on the constants.

To obtain independent Kummer classes, choose \(b_0,b_1\in k'\) with disjoint free orbits that avoid the orbit of infinity. Such points can be chosen among rational translates of a primitive element of \(k'/k\). If a group element fixed infinitely many translates, its fractional linear part would be a translation because the constant automorphism fixes the rational numbers. A finite-order deck transformation that is a translation in characteristic zero is the identity. The primitive element then forces the constant automorphism to be trivial as well. Thus each nontrivial stabilizer condition excludes only finitely many translates, and so do the other orbit exclusions.

The conjugates of \((t-b_0)/(t-b_1)\) have distinct simple zeros, all disjoint from the poles. Their classes modulo \(\ell\)-th powers in \(k'(t)^\times\) are thus independent and span a regular permutation module \(V\) for \(\Gamma\times J\) over \(\mathbb F_\ell\).

\emph{Selecting the radicals that descend.} The rotations must act freely on the nonzero elements of the new deck group, while the cyclotomic group \(J\) must act trivially on it for descent to \(k_b\). We meet both requirements by taking
\[
 W=\{w\in V:\ \Phi_b(\sigma)w=0,\quad j w=\chi(j)w\ \text{for all }j\in J\},
\]
where \(\Phi_b\) is the \(b\)-th cyclotomic polynomial. The \(\chi\)-eigenspace of \(J\) contains a regular \(C_b\)-module, and \(T^b-1\) is separable over \(\mathbb F_\ell\), so \(W\ne0\). Since only primitive \(b\)-th eigenvalues occur, no nonidentity element of \(C_b\) fixes a nonzero vector of \(W\). Conjugation preserves the set of primitive eigenvalues, so \(\Gamma\) preserves \(W\).

Write \(f=(t-b_0)/(t-b_1)\). For the full orbit, adjoin radicals \(r_h\) with \(r_h^\ell=h(f)\) for \(h\in\Gamma\times J\). Independence of the Kummer classes makes the monomials in the \(r_h\) with exponents from \(0\) to \(\ell-1\) a basis over \(k'(t)\). For \(g\in\Gamma\times J\), extend its action on \(k'(t)\) by \(g(r_h)=r_{gh}\). This respects the power relations and defines an action on the full radical extension. Because \(W\) is stable, the action restricts to the subextension obtained by adjoining the \(\ell\)-th roots of \(W\). The action of \(J\) on \(W\) has the same character as its action on \(\mu_\ell\), so \(J\) acts trivially on \(P=\operatorname{Hom}(W,\mu_\ell)\). Taking \(J\)-invariants gives a \(P\)-Galois cover \(C\to\PP^1_{k_b}\). The lifted semilinear action of \(\Gamma\) splits the restriction map \(\Gal(k_b(C)/k(f_b(t)))\to\Gamma\) with kernel \(P\).

Use \(C\) in both variables \(u,v\) and let \(\Gamma\) act diagonally. The two sets of branch valuations are independent, so the combined Galois field \(M/K\) has group \(P^2\rtimes\Gamma\). Put \(E=M^\Gamma\) and \(m=|P|\). The stabilizer of \(u\) in \(\Gamma\) is \(A\), so \(E(u)=M^A\). In the tower
\[
 K\subset E\subset E(u),\qquad [E:K]=m^2,\qquad [E(u):E]=b
\]
the first extension defines the marker and the second supplies the norm. The marker retains its degree over algebraically closed constants. Choose a primitive element \(\theta\) of \(E/K\) with minimal polynomial \(g\). The action of \(C_b\) on \(P\) is dual to its action on \(W\), so \(C_b\) acts freely on \(P^2\setminus\{1\}\). Lemma~\ref{lem:root-norm} now gives the required factorization of \(g\).

\emph{Genus of the quotient curves.} Over algebraically closed constants the marker maps generically finitely to \((C/\langle\sigma\rangle)^2\). The cover of the \(t\)-line branches at \(n_{\mathrm{br}}=2|\Gamma\times J|\ge 2b\) points, each with inertia of order \(\ell\), since transitivity makes every coordinate projection of \(W\) nonzero. The two fixed points of \(\sigma\) on the line are unramified. Choose an origin in each of the two \(P\)-torsors above them. For \(0<j<b\), the affine action \(x\mapsto\sigma^jx+a_j\) has a unique fixed point since \(1-\sigma^j\) is invertible on \(P\). Riemann--Hurwitz for the two covers gives
\[
 b\bigl(2g(C/\langle\sigma\rangle)-2\bigr)
 =m\bigl(n_{\mathrm{br}}(1-1/\ell)-2\bigr)-2(b-1).
\]
As \(n_{\mathrm{br}}\ge 2b\) and \(b,\ell\ge2\), the genus is positive. Indeed,
\[
 g(C/\langle\sigma\rangle)
 =\frac{m n_{\mathrm{br}}}{2b}\left(1-\frac1\ell\right)-\frac{m-1}{b}
 \ \ge\ \frac m2-\frac{m-1}{2}=\frac12.
\]

\emph{Good reduction.} Choose \(H\in k[a,c']\setminus\{0\}\) so that the coefficients of \(g\) and the inverse of its discriminant lie in \(k[a,c',1/H]\). Over \(H\ne0\), the equation \(g(z)=0\) then defines a geometrically integral finite \'etale cover \(D^\circ\) of degree \(|P|^2\). Spread out this cover over a localization of the ring of integers of \(k\), keeping a nonzero coefficient of \(H\) a unit so the base open has nonempty fibres. After further localization the fibres of \(D^\circ\) are geometrically irreducible \cite[Tag~0559]{Stacks}. They are smooth by the finite \'etale description. Hence \(\bar g\) is geometrically irreducible and separable over the reduced rational base field.

To retain the map to a product of curves after reduction, work over \(k_b\). The marker field is that of the quotient of \(C\times C\) by diagonal rotation, so it is finite over the field of \(C_0^2\), where \(C_0=C/\langle\sigma\rangle\). By normalizing \(C_0^2\) in the marker field and shrinking, we represent the extension by a finite \'etale map from an open of \(D^\circ_{k_b}\). Spread out \(C_0\) and this map over a localization of the ring of integers of \(k_b\) \cite[Tags~06AC, 07RP, 0EUU]{Stacks}. After further localization, \(C_0\) is smooth and geometrically integral with the same genus in every fibre, the opens remain nonempty and the map retains positive degree. This gives the dominant generically finite map on the geometric reduced marker, excluding only finitely many places of \(k_b\) and hence of \(k\).
\end{proof}

\subsection{Combining the rows}

\begin{mainproof}{Theorem}{thm:arithmetic-degrees}
Take the covers \(a_j=f_{b_j}(u_j)\) of degree \(b_j\) over \(k=\QQ\) for the three stated row types and over \(k=\QQ(\zeta_N+\zeta_N^{-1})\) for arbitrary rows. Choose distinct primes \(\ell_j\nmid N\) so that the marker fields have coprime degrees. Choose distinct integers \(\delta_j\) and set \(c_j=c-\delta_j\). Now each row has its own divisor \(c=\delta_j\) for the index calculation. Apply Lemma~\ref{lem:arithmetic-auxiliary} in row \(j\) with \(a=a_j\) and \(c'=c_j\). The disjointness needed over \(\QQ\) follows from \(k_{b_j}\subseteq\QQ(\zeta_{b_j})\) and \(\ell_j\nmid b_j\). Over the real cyclotomic field it follows from \(k_{b_j}=k\).

Write \(B_0=(\PP^1_k)^{r+1}\) for the shared base, with function field \(K_0=k(a_1,\ldots,a_r,c)\). Let \(g_j\) be the marker polynomial of row \(j\) and choose a root \(\theta_j\). Because the individual degrees are powers of distinct primes \(\ell_j\), the simultaneous marker has field \(E=K_0(\theta_1,\ldots,\theta_r)\) of degree \(Q=\prod_j\deg(g_j)\), prime to \(N\). The degree calculation is the same over algebraically closed constants. In particular the simultaneous marker is geometrically integral.

\emph{A model at a common prime.} Choose a place satisfying Lemma~\ref{lem:arithmetic-auxiliary} in every row and away from the poles of the row coordinate changes and the zeros of their determinants. Also exclude the primes dividing \(N\prod_{j<j'}(\delta_j-\delta_{j'})\), so the shifts stay distinct in the residue field. Write \(A\) for the valuation ring and \(p\) for the residue characteristic. With \(p\) as the shift in the marker polynomials, the norm charts are
\begin{equation}\label{eq:shared-equations}
 \Nm_{ji}(U_{ji})=c_j g_j(z_j)g_j(z_j-p)^{d_{ji}-1}.
\end{equation}
Here \(\Nm_{ji}\) is the norm of the algebra of the degree-\(d_{ji}\) subcover of \(a_j=f_{b_j}(u_j)\), and \(U_{ji}\) lies in that algebra. On \(B_j'=(\PP^1_A)^3_{a_j,c_j,z_j}\), restrict to the open where the algebras are finite \'etale, \(z_j\) is finite, the coefficients of \(g_j\) are regular, and \(c_j\) is a unit. We may shrink to choose bases for these algebras. By Section~\ref{subsec:norm-model}, the common chart is flat over the shared base open with coordinates \(a_1,\ldots,a_r,c,z_1,\ldots,z_r\) and over \(A\). Its special fibre, including the points above the reduced marker, therefore lies in the closure of the generic chart.

To keep the projections to the individual factors on the special fibre, compactify each factor first. In prime degree \(d_{ji}\), homogenize by multiplying the right-hand side by \(W_{ji}^{d_{ji}}\). In composite degree, use the left-ideal construction of Section~\ref{subsec:cyclic-proper-model}. The composite-degree subcovers are cyclic over \(k\), including the degree-four cover over \(\QQ\). With the exclusions on the place, their deck actions extend over the chosen \'etale open.

Take the closures in the projective spaces or Grassmannians over \(B_j'\) and pull them back to the compactification of the shared base by \((a_j,c-\delta_j,z_j)\). In their fibre product take the closure of the common norm chart. Its projection to each factor is still defined in the special fibre. Let \(X\) be a smooth projective resolution of the characteristic-zero fibre preserving its smooth locus.

\emph{The rational source.}
The generic fibre over \(B_0\) is geometrically integral, as one sees by splitting the norms over the independent \(z_j\). Thus pulling it back to the joint row cover \(k(u_1,\ldots,u_r,c)/K_0\) preserves the degree \(N\) of that cover. Every norm algebra now has a linear factor whose coordinate can be solved for. The rational source has one shared coordinate \(c\), two coordinates \(u_j,z_j\) per row, and \(d_{ji}-1\) free norm coordinates per entry. This gives the degree-\(N\) parametrization and the dimension count
\begin{equation}\label{eq:row-dimension}
 \dim X=1+2r+\sum_{j,i}(d_{ji}-1).
\end{equation}

\emph{The multisection and the marked point.}
Transitivity of norms supplies the individual factorizations over \(E\). Over this field the generic fibre is birational to a product of rows, each rational by Section~\ref{subsec:row-lift}. Since \([E:K_0]=Q\) is prime to the parametrization degree \(N\), Lemma~\ref{lem:transfer} gives the integral diagonal over \(k\).

The simultaneous vertex \(z_j=\theta_j,\ U_{ji}=0\) may be singular on the norm model. At \(t=0\) the scalar curve \eqref{eq:formal-arc} lifts it to an \(E\)-point of \(X\) with image \(m\) on the generic fibre. Since \(z_j(m)=\theta_j\) for every \(j\), the residue field \(\kappa(m)\subseteq E\) contains all the generators of \(E/K_0\). Hence \(\kappa(m)=E\). The closure of \(m\) in \(X\) is a multisection of degree \(Q\). We use this same multisection for the specialization flag.

Choose \(o\) as the image of a \(k\)-point in the domain of the degree-\(N\) parametrization. Its reduction on the proper model has constant base coordinates.

\emph{The degree restriction in the reduction.} Work over algebraically closed constants of characteristic \(p\). The shifted and unshifted polynomials agree in the reduced charts, giving the norm value \(c_j\bar g_j(z_j)^{d_{ji}}\) in entry \((j,i)\). Its cyclic algebra with parameter \(c_j\) is Azumaya on the chosen open of the row base. Away from \(\bar g_j(z_j)=0\), dividing the norm variable by \(\bar g_j(z_j)\) makes \(c_j\) the norm value.

In prime degree a point with \(W_{ji}\ne0\) now gives \(c_j\) as a norm. If \(W_{ji}=0\), its nonzero norm variable has norm zero, so the prime-degree Kummer algebra is split. In either case the cyclic algebra splits. In composite degree rescale the cyclic generator to \(y/\bar g_j(z_j)\). The left-ideal model away from the marker then becomes the Severi--Brauer scheme, so a point there again forces splitting.

The marked point projects to the generic point of the reduced marker in each proper factor, while \(\bar o\) has constant base coordinates. Each reduced marker maps generically finitely to a product of positive-genus curves. Lemma~\ref{lem:marked-splitting} therefore forces a witness for the special pair to split every entry algebra and hence their tensor product.

In a torus row, \(x(a_j)\) is the common Kummer coordinate. These coordinates remain independent over the algebraically closed residue constants, the shifts \(c_j=c-\delta_j\) are distinct and \(p\nmid N\). Lemma~\ref{lem:shared-index} therefore gives index \(N\) for the tensor product. Passing to the simultaneous marker field of degree \(Q\) prime to \(N\) preserves the index, so \(N\) divides every witness degree for the special pair over algebraically closed residue constants.

\emph{From the reduced marked pair to the smooth model.}
We first specialize \(\eta_X\) to \(m\) in characteristic zero. Since \(\kappa(m)=E\), we can then reduce at the generic point of the special fibre of the simultaneous marker.

The finite \'etale covers \(g_j(z_j)=0\) over the shared base open give a model of this marker by fibre product. In both the generic and the special fibre, the row markers are geometrically integral of pairwise coprime degrees. Hence both fibres of the product are geometrically integral, and the model is smooth at the generic point of the reduced marker. The vertex \(z_j=\theta_j,\ U_{ji}=0\) specializes to the marked point used above. Proposition~\ref{prop:additive-degree-bounds} transfers divisibility by \(N\) to the marked pair in characteristic zero over every extension of \(k\).

The multisection is geometrically integral because it is birational to the simultaneous marker. Lemma~\ref{lem:mark-valuation} at \(m\) now gives the same divisibility for the generic pair. Since \(o\) lifts to the degree-\(N\) parametrization, Corollary~\ref{cor:exact-degrees} gives both exact degree sets. By Proposition~\ref{prop:invariance} every comparison point in Theorem~\ref{thm:arithmetic-degrees} lifting to this parametrization is \(R\)-equivalent to \(o\), also after extension of \(k\).

Taking a singleton row for each prime factor, with multiplicity, gives examples over \(\QQ\) for every \(N\geq2\). In addition to the row \((2,3)\) from Section~\ref{subsec:shared-cyclic}, the rows \((2,7)\) and \((3,5)\) give \(N=14\) in dimension ten and \(N=15\) in dimension nine.
\end{mainproof}

\subsection{The complex exact-degree theorem}\label{subsec:complex-exact-degree}

\begin{mainproof}{Theorem}{thm:prescribed-degrees}
For the given array, take the model of Theorem~\ref{thm:arithmetic-degrees} over the real cyclotomic field and extend scalars to \(\CC\). The dimension formula and the integral diagonal hold after base change, and the degree sets have the stated values at the image of \(o\). The complex variety is unirational and hence rationally connected, so Proposition~\ref{prop:invariance} allows any complex comparison point.
\end{mainproof}

\section{\texorpdfstring{Prescribing the least degree with coprime \mbox{parametrizations}}{Prescribing the least degree with coprime parametrizations}}\label{sec:minima}

For each prime \(q\mid N\), we construct a variety with least witness degree \(q\) and parametrizations of degrees \(q\) and \(n\), where \(n\) is prime to \(N\). Two covers of a rational base supply the parametrizations.

The same two degrees appear in the reduction. A witness field must split an algebra of index \(q\) or contain a root of degree \(n\). With the factors taken according to their multiplicities in \(N\), Proposition~\ref{prop:product-degree-bounds} combines these alternatives to give the lower bound \(N\). The product of the degree-\(q\) sources attains it.

\subsection{Two base covers from a projective torus}

Fix \(N\geq 2\) and choose a positive integer \(c\) divisible by every prime factor of \(N\). For each prime \(q\mid N\), we use a monomial map of projective tori whose kernel has order
\[
 n=1+c+\cdots+c^{q-1}.
\]
Thus \(n>q\) and \(n\equiv1\) modulo every prime dividing \(N\). Work over a number field \(k_0\) containing the \(n\)-th and \(q\)-th roots of unity for every factor.

On the dense torus of \(\PP^{q-1}\) over \(k_0\), let \(T\) multiply the homogeneous coordinate \(x_j\) by \(\zeta_n^{c^j}\), and let \(\sigma\) send \(x_j\) to \(x_{j+1}\), with indices modulo \(q\). Since \(c^q\equiv1\pmod n\), on coordinate functions we have \(\sigma T\sigma^{-1}=T^{c^{-1}}\), with the inverse taken modulo \(n\). The character on \(x_1/x_0\) has exponent \(c-1\), and \(\gcd(n,c-1)=\gcd(q,c-1)=1\). Thus \(T\) has order \(n\), and the transformations generate \(G=C_n\rtimes C_q\).

The action of \(G\) on \(G/\langle\sigma\rangle\simeq\ZZ/n\) will control the norm factorization. Every element outside \(C_n\) has exactly one fixed point. Indeed, for \(0<j<q\) the identity \(\gcd(c^j-1,c^q-1)=c-1\) makes \(c^j-1\) invertible modulo \(n\).

The two covers will come from the fixed fields of \(C_n\) and \(\langle\sigma\rangle\) over the full invariant field. For the quotient by \(C_n\), use the monomial map of projective tori
\[
 [x_0:\cdots:x_{q-1}]\longmapsto[y_0:\cdots:y_{q-1}],
 \qquad y_j=x_j^c/x_{j+1},
\]
which is invariant under \(T\) and commutes with cyclic permutation. In its kernel all \(y_j\) equal some \(\lambda\) after normalizing \(x_0=1\). Iterating \(x_{j+1}=x_j^c/\lambda\) gives \(x_q=\lambda^{-n}\). Since \(x_q=x_0\), the kernel has \(n\) points, exactly the translates of the identity by \(T\). The quotient by \(T\) is therefore the torus with coordinates \([y_0:\cdots:y_{q-1}]\).

The remaining cyclic permutation is diagonal in the Fourier linear forms in the \(y_j\). Divide by the invariant form to obtain coordinates \(f_j\) for \(1\leq j<q\), with \(\sigma(f_j)=\zeta_q^j f_j\) for a primitive \(q\)-th root of unity \(\zeta_q\). The full fixed field \(F\) is then rational with coordinates
\[
 b=f_1^q,\qquad b_j=f_j/f_1^j\quad (2\leq j<q).
\]
The \(C_n\)-fixed field is \(F(\sqrt[q]{b})\). Diagonalizing the cyclic permutation in the \(x_j\) gives the rational fixed field \(F'\) of \(\langle\sigma\rangle\), of degree \(n\) over \(F\). Choose a primitive element \(\theta\) of \(F'/F\) and write \(h_{\mathbf b}(v)\) for its minimal polynomial. Its roots are indexed by \(G/\langle\sigma\rangle\), with the fixed-point property just proved.

For \(q=2\) we recover the two base covers of Section~\ref{subsec:coprime-covers}. Put \(u=x_1/x_0\). Then \(y_1/y_0=u^{c+1}=u^n\) and \(\sigma\) sends \(u\) to \(u^{-1}\). Taking \(\theta=u+u^{-1}\) and \(f_1=(y_0-y_1)/(y_0+y_1)\), we get
\[
 \beta=u^n+u^{-n}=T_n(\theta),\qquad b=f_1^2=\frac{\beta-2}{\beta+2}.
\]
Thus \(\beta\) is another coordinate on the base. Since \(\beta^2-4=(\beta+2)^2b\), the quadratic norm forms agree after rescaling one coordinate. The two constructions use different markers and shifts.

\subsection{The block and its exceptional fibre}

\begin{proposition}[The prime-degree block]\label{prop:prime-degree-block}
For each prime \(q\mid N\) and \(n=1+c+\cdots+c^{q-1}\), the two covers above give a smooth projective norm variety \(X(q)\) of dimension \(2q\) with unirational parametrizations of degrees \(q\) and \(n\) over \(\CC\). In the \(t=0\) fibre of the degeneration of \eqref{eq:prime-block}, a witness field for the exceptional generic point and the reduced comparison point must split the cyclic class of order \(q\) or contain a root of \(h_{\mathbf b}\). Every such root has degree \(n\) over the function field of the exceptional component.
\end{proposition}

\begin{proof}
The degree-\(q\) cover splits the norm. Over the degree-\(n\) cover we will absorb all but one of the linear factors of \(h_{\mathbf b}\) into the norm. The marker is a third cover. It controls rational links in the reduction. To keep \(h_{\mathbf b}\) irreducible over the marker, we can use any prime exponent coprime to \(n\) in the covers below. Double covers suffice for every factor. Indeed, \(n\) is odd when \(c\) is even. When \(c\) is odd, its divisor \(q\) is odd as well and \(n\) is a sum of \(q\) odd terms.

Let \(B\) be the product of projective lines with coordinates \(\mathbf b=(b,b_2,\ldots,b_{q-1})\) and function field \(F\). Put \(b_1=b\). Over each coordinate line take the double cover
\[
 z_j^2=\frac{(b_j-1)(b_j-3)}{(b_j-4)(b_j-5)}.
\]
It is \'etale over zero and has genus one by Riemann--Hurwitz, since there are four simple branch points. The product \(D\) of these curves is geometrically integral over \(k_0\), with \([k_0(D):F]=2^{q-1}\). Write \(g_{\mathbf b}(z)\) for the minimal polynomial of a primitive element of \(k_0(D)/F\).

Use the same parameter \(t\) for all prime factors \(q\). At \(t=0\) the translated marker polynomials in every factor coalesce. Choose \(t_*\in\CC\) transcendental over \(k_0\) and put
\[
 c_t(\mathbf b,z)=\prod_{j=0}^{2q-1}g_{\mathbf b}(z-jt)
\]
and take \(X(q)\) to be a smooth projective model at \(t=t_*\) of
\begin{equation}\label{eq:prime-block}
 N_b(U)= c_t(\mathbf b,z)h_{\mathbf b}(v)^{q-1}h_{\mathbf b}(v-t).
\end{equation}
The generic fibre over the rational base with coordinates \(\mathbf b,z,v\) is geometrically integral, since over a splitting field the nonzero norm value makes the fibre a torus. In particular, extending \(F\) in either of the two ways above preserves the extension degree on the norm hypersurface. Adjoining \(\sqrt[q]b\) splits the norm and already gives a rational source of degree \(q\).

The two fields \(F(\sqrt[q]b)\) and \(F'\) have compositum \(F'(\sqrt[q]b)\), the full Galois field, since their fixing subgroups have trivial intersection. Apply Lemma~\ref{lem:root-norm} with \(P=C_n\), \(\Gamma=C_q\) and \(A=1\). By the affine fixed-point calculation, \(\langle\sigma\rangle\) fixes \(\theta\) and permutes the other roots in orbits of length \(q\). Taking one root from each such orbit gives
\[
 h_{\mathbf b}(v)=(v-\theta)\Nm_{F'(\sqrt[q]b)/F'}(Q(v))
\]
for a polynomial \(Q(v)\) over \(F'(\sqrt[q]b)\). The reversed form of Lemma~\ref{lem:shifted-norm}, with shift \(t\), now gives the equation over \(F'\)
\[
 N_b(U')=c_t(\mathbf b,z)\,\frac{v-\theta-t}{v-\theta}.
\]
The remaining dependence on \(v\) is linear fractional and nonconstant, so solving for \(v\) gives the rational source of degree \(n\). This degree is coprime to \(q\) since \(n\equiv1\pmod q\). The \(q-1\) coordinates of \(B\), the two further variables \(z,v\), and the \((q-1)\)-dimensional norm fibre together give dimension \(2q\).

Apply the degeneration of Section~\ref{subsec:prime-degeneration} with \(a=b\) and \(\tau=\delta=t\). Every link projecting to \(D\) is constant on the base because each factor curve has positive genus. The marker degree \(2^{q-1}\) is prime to \(n\), which gives (i) of Section~\ref{subsec:coprime-products}. The cover is \'etale above \(b=0\), so there is a prime divisor with \(b\) of valuation one, giving (ii). Lemma~\ref{lem:brauer-or-root} yields the two alternatives for a witness, with root degree \(n\) by Lemma~\ref{lem:independent-marked-symbols}.
\end{proof}

\Needspace{9\baselineskip}
\subsection{The minimum on the product}

\begin{mainproof}{Theorem}{thm:prescribed-minimum}
Let \(X\) be the product with \(e_q=v_q(N)\) copies of \(X(q)\) for each prime \(q\mid N\). Index its factors by \(i\), with covering degrees \(q_i<n_i\). Since \(n_i\equiv1\) modulo every prime dividing \(N\), each \(n_i\) is prime to every \(q_j\), as required in \eqref{eq:ordered-factor-bound}.

Use the place \(t=0\) of \(k_0(t)\), with the complex model given by \(t\mapsto t_*\). The product of the comparison sections from Section~\ref{subsec:prime-degeneration} at \(t_*\) lifts to a smooth projective model mapping to the proper product model. We may use any complex comparison point by unirationality and Proposition~\ref{prop:invariance}.

The marker and valuation checks in Proposition~\ref{prop:prime-degree-block} let us apply Proposition~\ref{prop:product-degree-bounds}. Let \(B\) consist of the products obtained by choosing a degree from \(\{q_i,n_i\}\) in each factor. The product parametrizations realize every degree in \(B\), so
\[
 B\subseteq \DR(X)\subseteq\langle B\rangle_+,
 \qquad \rho_R(X)=\min B=\prod_i q_i=N.
\]
The product of the larger degrees \(n_i\) is prime to \(N\) and belongs to \(B\). Thus \(g_R(X)=1\), and transfer gives the integral diagonal with \(\Tor(X)=1\). The dimensions add to \(2\sum_{q\mid N}q\,e_q\).
\end{mainproof}

\section{A smooth fourfold of Fano type and its products}\label{sec:fano}

We first compute the degree sets on a smooth model \(X_1\) of the norm field. A rational double cover supplies the degree-two witness, and a rational quotient gives the Chow equality. In Section~\ref{sec:threefold} a Brauer class obstructed passage through a crossing. Here the marked point specializes at \(13\) to the vertex of a conic. The vertex is rational even when the quaternion on the base is nonsplit. The first link leaving the marker forces the quaternion to split. On the \(m\)-fold product a single residue witness field must split all \(m\) quaternions. Their tensor product has index \(2^m\), giving the required divisibility.

The second part of the proof constructs a smooth model \(X\) of Fano type in the same birational class. We arrange that the comparison point lies in an open common to \(X_1\) and \(X\), so that the degree calculation carries over to \(X\).

\subsection{The norm field and its rational quotient}\label{subsec:fano-field}

Let \(\varpi:S\to\PP^2\) be the quotient of \(S=\PP^1_x\times\PP^1_y\) by interchange of its factors. In plane coordinates \([A:B:C]\), the affine coordinates \(b=B/A\) and \(c=C/A\) pull back to \(x+y\) and \(xy\). The norm equation will use the forms
\[
 L=B,\qquad D=\prod_{j=1}^5(j^2 A-j B+C),\qquad
 a=B^2-4AC,\qquad \delta=D/L.
\]
In the trivialization \(A=1\), the function \(u=y-x\) satisfies \(u^2=a\), and \(D\) pulls back to the product of the ten ruling factors \(x-j\) and \(y-j\).

Set \(p=13\) and take plane quadrics \(P,P_0\) over \(\ZZ_{(13)}\). We impose the congruence \(P\equiv A^2+C^2\pmod{13}\) to separate the two variables on the reduced marker. The compactification in characteristic zero requires a general pair, with \(P_0\) nonzero at the images of the intersections of distinct ruling divisors in \(D=0\). Lemma~\ref{lem:fano-central-factor} verifies that the central divisor is smooth for a general pair subject to this congruence.

\emph{The degree-six base extension.}
Use the same action on the \(t\)-line as in Proposition~\ref{prop:threefold-tower}. On \(S\times\PP^1_t\) put
\[
 \beta(t)=\frac{(t-1)(2t+1)(t+2)}{t(t+1)},\qquad
 r=P+uL\beta(t).
\]
Both terms defining \(r\) are rational sections of the pullback of \(\mathcal O_{\PP^2}(2)\). In the norm equation below, \(\delta\) must therefore have degree four to match \(r(r+pP_0)\). With \(L\) as denominator, this forces the numerator \(D\) to be a quintic. The five pairs of rulings in \(D\) will let the involution reverse the order of the factors in the graph construction. The pole along \(L=0\) stays simple modulo \(13\). On products these poles give independent valuations for the second entries of the quaternions in Section~\ref{subsec:fano-product-index}.

The transformations \(t\mapsto-1/(t+1)\) and \(J:(x,y,t)\mapsto(y,x,1/t)\) generate \(S_3\) and fix \(b,c,r\). The first fixes \(\beta\), and \(J\) changes the signs of \(\beta\) and \(u\) together. Over \(\QQ(b,c,r)\) we recover \(x,y\) by adjoining \(u\) and then solve the cubic equation \(\beta(t)=(r-P)/(uL)\) for \(t\). Thus the degree is at most six, and the six automorphisms force equality. The full invariant field is \(\QQ(b,c,r)\).

\emph{The rational source and the rational quotient.}
As in Proposition~\ref{prop:threefold-tower}, the involution \(J\) fixes \(z=u(t+1)/(t-1)\) and negates \(u\). Since \(t=(z+u)/(z-u)\), we obtain
\[
 \QQ(x,y,t)^{\langle J\rangle}=\QQ(b,c,z),\qquad
 r=P+La\,\frac{9z^2-a}{z(z^2-a)} .
\]
Over this intermediate field take the conic
\begin{equation}\label{eq:fano-norm}
 \xi^2-a\eta^2=\delta\bigl(r(r+pP_0)+p^2\delta\bigr)W^2.
\end{equation}
The generic norm value is nonzero, so the conic is geometrically integral over the base field. Over \(\QQ(x,y,t)\), the norm splits as the product of \(U=\xi+u\eta\) and \(V=\xi-u\eta\). On \(W=1\) we can solve for \(V\), leaving the rational field with coordinates \(x,y,t,U\). Write \(Y\) for the split source, whose smooth projective model for the quotient construction is given in Section~\ref{subsec:fano-boundary}. The \(S_3\)-action on the split field fixes \(\xi,\eta\), and \(J\) interchanges \(U,V\). Its \(J\)-fixed field is the conic field of \eqref{eq:fano-norm}, realized on the model \(X_1\) in Section~\ref{subsec:fano-indices}.

For the full quotient, work over \(\QQ(b,c)\) and use \(r\) as a coordinate of the quadric surface in \([\xi:\eta:r:W]\) with equation
\[
 \xi^2-a\eta^2=\delta\bigl(r^2+pP_0rW+p^2\delta W^2\bigr).
\]
The simple pole of \(\delta\) along \(L=0\) gives \(P_0^2-4\delta\ne0\). Since also \(a\delta\ne0\), the quadric is nonsingular over the plane function field.

The term \(p^2\delta\) in the norm equation gives the rational point \([\xi:\eta:r:W]=[p\delta:0:0:1]\). Projection from it gives rationality of the full quotient \(Z\) over \(\QQ(b,c)\), and hence over \(\QQ\). The same coordinates on the conic over the characteristic-zero marker \(r=0\) give the starting point for specialization. At \(13\) this point reduces to the vertex (Section~\ref{subsec:fano-indices}).

We have obtained the tower \(Y\dashrightarrow X_1\dashrightarrow Z\) of degrees two and three. The subgroup \(\langle J\rangle\) is malnormal in \(S_3\). As in the threefold construction, over \(\QQ(X_1)\) the fibre above the image of the generic point has one point of degree one and one of degree two. To compare it with a split fibre by Lemma~\ref{lem:quotient}, we take a comparison point in the finite \'etale open with a rational lift to \(Y\).

\emph{The comparison point.}
Choose \(y_0\) on the split source in the open of Lemma~\ref{lem:quotient}, with image in the open common to \(X_1\), the norm chart and the eventual Fano-type model \(X\). To arrange that its image reduces away from \(r=0\), impose
\[
 x\equiv6,\qquad y\equiv8,\qquad t\equiv2,\qquad U\equiv1\pmod {13}.
\]
The rational points satisfying these congruences are Zariski dense in the split coordinates, so all the open conditions can be imposed at once.

With \(A=1\), the congruences give \(b=1,\ c=9,\ a=4,\ P=4\) in the residue field. The value of \(\beta\) is defined and is \(\beta(2)\equiv-1\). Since \(u\equiv2\), this gives \(r=2\). The ruling factors of \(D\) are units because \(6,8\) are outside \(1,\ldots,5\), so \(a,L,\delta,r\) are all units. The image \(o\) of \(y_0\) therefore reduces away from the marker and has the required lift to the degree-two source. Lemma~\ref{lem:quotient} gives the integral diagonal on \(X_1\) over \(\QQ\).

\subsection{The marker at \(13\)}\label{subsec:fano-marker}

The congruence for \(P\) separates \(x\) and \(y\) in the equation of the marker. The resulting cyclic covers identify its field with the function field of a quotient of a genus-two Jacobian. To prove non-uniruledness we can therefore work with Frobenius on the invariant cohomology of the Jacobian.

\begin{lemma}[Non-uniruled reduction]\label{lem:fano-marker}
For \(p=13\) and \(P\equiv A^2+C^2\pmod{13}\), the reduced marker \(r=0\) on the \(J\)-quotient of the base is geometrically integral and generically of degree three over the plane. Its smooth projective model is geometrically non-uniruled.
\end{lemma}

\begin{proof}
\emph{The marker as a quotient of a Jacobian.}
Work over \(k_0=\overline{\FF}_{13}\). On \(S\times\PP^1_t\) the marker has affine equation
\begin{equation}\label{eq:fano-marker}
 (y^2-x^2)N(t)+(1+x^2y^2)D_t(t)=0,\qquad
 N(t)=(t-1)(2t+1)(t+2),\quad D_t(t)=t(t+1).
\end{equation}
Write \(R(t)=-1/(t+1)\). Choose a coordinate \(v\) on the \(t\)-line that sends the fixed points of \(R\) to \(0,\infty\) and satisfies \(v(-1)=1\). Then \(R\) multiplies \(v\) by a primitive cube root of unity, and \(J(v)=1/v\) since inversion swaps the two fixed points and fixes \(-1\). The poles of \(\beta\) form the orbit \(v^3=1\). By \(R\)-invariance and inversion anti-invariance,
\[
 \beta=\kappa\frac{v^3+1}{v^3-1}.
\]
\Needspace{8\baselineskip}
The two branch values \(\pm\kappa\) explain the choice of prime. At either fixed point of \(R\) we have \(t^2+t+1=0\) and \(\beta(t)=3(2t+1)\), so \(\kappa^2=-27\). To separate \(x\) and \(y\) in \(1+x^2y^2+\kappa(y^2-x^2)\) we need \(\kappa^2=-1\). The two conditions agree exactly when the characteristic divides \(26\), whose only odd prime factor is \(13\). Thus, with \(A_X=X^2+\kappa\) and \(B_X=X^2-\kappa\), we have
\[
 P+\kappa uL=A_x B_y,\qquad P-\kappa uL=B_x A_y.
\]
It follows that \(v^3=(B_x/A_x)/(B_y/A_y)\). A simple zero along a ruling makes the generic cover integral. The coefficients have only finitely many common zeros on \(S\), and the fibres there have dimension at most one. Thus the closure has no other surface components. Its degree over the plane is six upstairs and three after quotienting by \(J\).

To identify the surface, let \(C_{13}\) be the curve with equation \(s^3=B_X/A_X\). The four simple zeros and poles give genus two, and the deck generator acts by \(\sigma(s)=\zeta_3s\). On \(C_{13}\times C_{13}\), the two radicals \(s_x,s_y\) are independent because they have separate branch divisors. Their ratio \(s_x/s_y\) gives \(v\) and generates the diagonal deck invariants over \(k_0(x,y)\). The factor interchange induces \(J\), leaving the marker downstairs birational to \((\operatorname{Sym}^2 C_{13})/\langle\sigma\rangle\).

By Riemann--Roch, a general line bundle of degree two has a unique effective divisor. The Abel map \(\operatorname{Sym}^2 C_{13}\to\operatorname{Pic}^2(C_{13})\) is therefore birational. Translation by the canonical class then identifies \(\operatorname{Pic}^2(C_{13})\) equivariantly with the Jacobian \(J_{13}\).

\emph{Ordinarity.}
Choose \(\sqrt{\kappa}\) in \(k_0\). Since \(X^2(1-s^3)=\kappa(1+s^3)\), the substitution \(Y=X(1-s^3)/\sqrt{\kappa}\) gives the hyperelliptic equation \(Y^2=1-s^6\) for \(C_{13}\).

Write \(c_j\) for the coefficient of \(s^j\) in \((1-s^6)^6\). The Hasse--Witt matrix on \(H^1(\OO)\) has entries \(c_{13i-j}\) for \(1\le i,j\le2\) \cite[pp.~257--258]{HarveySutherland}. Only multiples of six occur, so the off-diagonal entries vanish. The diagonal coefficients are \(c_{12}=\binom{6}{2}=2\) and \(c_{24}=\binom{6}{4}=2\) in \(\FF_{13}\). Thus the matrix is \(2I\), and Frobenius on \(H^1(C_{13},\OO)\) is bijective.

In these coordinates the deck action sends \(s\) to \(\zeta_3s\) and fixes \(Y\), hence fixes the point \((s,Y)=(0,1)\). The Abel--Jacobi map based there identifies \(H^1(J_{13},\OO)\) equivariantly with \(H^1(C_{13},\OO)\). The regular differentials \(ds/Y,s\,ds/Y\) have characters \(\zeta_3,\zeta_3^2\), so the characters on \(H^1(J_{13},\OO)\) are nontrivial and multiply to one. Its exterior square \(H^2(J_{13},\OO)\) is therefore an invariant line on which Frobenius is bijective. This supplies the hypothesis of Lemma~\ref{lem:ordinary-quotient}, which gives geometric non-uniruledness of the quotient.
\end{proof}

\subsection{The marked pair and its reduction}\label{subsec:fano-indices}

We specialize first to a point over the characteristic-zero marker. It lies in the smooth locus of the generic norm model, so it lifts to \(X_1\) and a flag can reach that lift. At \(13\) it reduces to the vertex of the conic. The comparison point reduces away from the marker, so a chain between the reductions must leave the marker.

\emph{The conic model and the marked pair.}
Take the projective quotient of \(S\times\PP^1_t\) by \(J\) over \(\ZZ_{(13)}\). The conic \eqref{eq:fano-norm} is defined on the open where \(A\ne0\), \(a,\delta\) are units and \(r\) and the conic coefficients are regular. Its projective closure \(\mathcal X\) retains the flat norm chart of Section~\ref{subsec:norm-model} in both fibres. We choose \(X_1\) to be a smooth projective resolution of \(\mathcal X_{\QQ}\) that is an isomorphism on the smooth locus.

Write \(M_\eta\) and \(M_0\) for the characteristic-zero and reduced markers \(r=0\) on the quotient base. Above the generic point of \(M_\eta\) take
\[
 [\xi:\eta:W]=[p\delta:0:1].
\]
Here \(a\ne0\) makes the \(J\)-action free, so the quotient base is smooth. The \(\xi\)-derivative \(2p\delta\ne0\) gives smoothness of the conic at the marked point. Thus this point lifts to \(X_1\) with residue field \(\QQ(M_\eta)\). Our comparison point \(o\) is the point of Section~\ref{subsec:fano-field} with \(r(o)\) a unit.

\emph{Smoothness at the generic marker.}
For the second specialization we need the local ring of the marker model at the generic point of its special fibre. We check smoothness there before passing to the quotient. On the \(x,y\)-chart upstairs the marker equation is \(uL N(t)+P D_t(t)=0\), with \(N,D_t\) from \eqref{eq:fano-marker}. Divide by \(2uL\), a unit at the Gauss valuation in \(x,y\), to make the cubic monic. Its reduction is geometrically irreducible and separable by Lemma~\ref{lem:fano-marker}. Any monic factorization over the algebraic closure of the constants would descend to a number field. At a place above \(13\) the factors would have integral coefficients in the Gauss valuation ring, since it is integrally closed and the cubic is monic. The monic factors would retain their degrees on reduction, contradicting geometric irreducibility.

The nonzero \(t\)-derivative gives smoothness at the reduced generic point, which descends because \(J\) acts freely there. Over the local ring at that point, \([p\delta:0:1]\) extends and specializes to the vertex.

\Needspace{10\baselineskip}
\emph{The two points in characteristic \(13\).}
Work over \(k_0=\overline{\FF}_{13}\). In the reduced conic
\[
 \xi^2-a\eta^2=\delta r^2W^2
\]
the marked point is the vertex \([0:0:1]\) over the generic point of \(M_0\). Away from \(r=0\), dividing the first two coordinates by \(r\) gives the smooth Severi--Brauer conic of \(\alpha=(a,\delta)_2\), so a point there forces splitting. The quaternion is Azumaya where \(a,\delta\) are units.

Lemma~\ref{lem:fano-marker} forces a rational link through the generic point of \(M_0\) to project constantly as long as it stays over \(M_0\). The comparison point reduces outside \(M_0\), so a chain to it must leave the marker. The first link to do so forces \(\alpha\) to split over the witness field by Lemma~\ref{lem:marked-splitting}. We compute its index as the case \(m=1\) of the product calculation.

\subsection{The index on products}\label{subsec:fano-product-index}

Each residue extension carrying a chain must split all \(m\) quaternions simultaneously. With two factors, each quaternion requires an even degree and their tensor product requires divisibility by four. We calculate the tensor-product index over the function field of the product of the planes, using valuations at coordinate divisors. Passage to the marker product preserves this index because its degree over the product of the planes is \(3^m\).

\emph{Independence of the quaternions.}
Work over \(k_0=\overline{\FF}_{13}\), and write \(b_j,c_j\) for the independent coordinates of the \(j\)-th plane. Along the flag \(b_j=0\), the first entries \(a_j=b_j^2-4c_j\) are units with residues \(-4c_j\). Valuations at \(c_j=0\) show that their square classes in \(k_0(c_1,\ldots,c_m)\) are independent. For the second entries \(\delta_j=D_j/b_j\), the numerator \(D_j\) is a unit because \(D_j(0,0)=\prod_{i=1}^5 i^2\ne0\). Their values therefore form a basis of the value group.

Let \(A\) be the valuation ring of the flag. The independence of the residue square classes means that the tensor product of the coefficient algebras \(A[\sqrt{a_j}]\) has field reduction. Lemma~\ref{lem:independent-index} gives index \(2^m\) for the tensor product of \(\alpha_j=(a_j,\delta_j)_2\) over the product of the planes. The reduced marker product has degree \(3^m\) over this base and thus has the same index.

\emph{The product of the marked pairs.}
The marked point on the reduction of \(\mathcal X^m\) is the product of the vertices over the generic point of \(M_0^m\), and the reduction of \(o^m\) projects outside the marker in each factor. Geometric non-uniruledness and the Severi--Brauer charts let us apply Lemma~\ref{lem:marked-splitting} in each factor to the same residue witness. A field splitting every \(\alpha_j\) splits their tensor product, so its degree is divisible by \(2^m\).

We now pass back through the two specializations. The product of the marker models is geometrically integral in characteristic zero and smooth over \(\ZZ_{(13)}\) at the generic point of its geometrically integral reduction. Proposition~\ref{prop:additive-degree-bounds} therefore gives divisibility by \(2^m\) for the marked pair after every extension of the characteristic-zero constants. The product of the marked points lifts to \(X_1^m\) with the function field of the marker product. Lemma~\ref{lem:mark-valuation} thus gives the same divisibility for the generic pair after every extension of \(\QQ\).

\emph{Attainment of the degrees.}
The product of the quadratic sources realizes the degree \(2^m\) with rational lift \(y_0^m\) of the comparison point. Together with the lower bound over every extension of \(\QQ\), Corollary~\ref{cor:exact-degrees} gives both exact degree sets. Taking external products of the diagonal decomposition on \(X_1\) gives the integral diagonal over \(\QQ\) for every power.

\subsection{A base with ample anti-log canonical class}\label{subsec:fano-base}

We can replace \(X_1\) by any smooth projective birational model with \(o\) in the common open without changing the degree sets of its powers. Fano type, however, depends on the model.

We first resolve the indeterminacy of \(r\) over its pole fibres and construct a log Fano boundary on the base. Ordering the factors of the split norm equation then gives a smooth model \(Y\) with a regular involution and a log Fano boundary. Finally we make the boundary invariant, descend it to the quotient and resolve the quotient singularities.

\emph{Perturbing a crepant pullback.}
We use the same perturbation on the base, on the graph and on the final resolution. Suppose a projective birational morphism \(\pi\) pulls a klt log Fano pair back crepantly to an effective boundary \(\Gamma\), and \(E\) is an effective exceptional \(\QQ\)-Cartier divisor with \(-E\) relatively ample. For sufficiently small rational \(\varepsilon>0\), \(\Gamma+\varepsilon E\) is klt by openness on a log resolution. Its anti-log canonical divisor is \(\pi^*H-\varepsilon E\), where \(H\) is the ample anti-log canonical divisor downstairs. Relative ampleness gives ampleness for such \(\varepsilon\).

\emph{The centres over the poles.}
On \(B_0=S\times\PP^1_t\), the diagonal \(R=(u=0)\) and \(L=0\) are smooth divisors of class \(H_S=\varpi^*\mathcal O_{\PP^2}(1)\), of bidegree \((1,1)\) on \(S\). They meet transversely at \((0,0)\) and \((\infty,\infty)\). Write \(T\) for the point class of \(\PP^1_t\) and also for its pullback to \(B_0\).

Homogenize \(N,D_t\) in \eqref{eq:fano-marker} to cubics \(N_h,h\), so that \(\beta=N_h/h\) and \(r\) has numerator \(g_r=uL N_h+Ph\). The denominator \(h\) vanishes at \(0,-1,\infty\). Interchanging the homogeneous \(t\)-coordinates fixes \(h\) and negates \(N_h\). Near any pole we may trivialize with \(N_h=e\) a unit, so the ideal \((g_r,h)\) is \((uL,h)\).

The first blow-up is along \((u,h)\). Its \(h\)-chart has \(u=hv\), and canceling \(h\) makes the denominator one. In the \(u\)-chart we have \(h=uh_1\). The generators after canceling \(u\) are \(Le+Ph_1\) and \(h_1\), giving the ideal \((L,h_1)\). This ideal defines the strict transform of \(L=h=0\), and the second blow-up resolves it.

\emph{The boundary on the base.}
Include the fibre over \(1\) as well as the three pole fibres, so that we blow up the fixed curves over both fixed values of \(t\mapsto1/t\). Give \(R\) and \(L=0\) coefficient \(2/3\) in \(\Delta_0\), and each of the four fibres coefficient \(1/3\). These weights add to one at the generic point of each centre and leave the same positive coefficient in both directions on \(B_0\). Indeed, \(\Delta_0\) has simple normal crossings and
\[
 -(K_{B_0}+\Delta_0)=\tfrac23(H_S+T).
\]

For the first blow-up take the four disjoint curves \(R\times\{t_j\}\). For the second take the three disjoint intersections of the strict transform of \(L=0\) with the strict pole fibres. Each union of centres is \(J\)-invariant. Since each centre has codimension two, the sum of the two coefficients minus one is the coefficient of the exceptional divisor in the crepant pullback. It is therefore zero. The reduced union of strict transforms and exceptional divisors has simple normal crossings.

At each step the negative of the sum of the new exceptional divisors is relatively ample. Increase their coefficients by a common small rational number \(\varepsilon_1>0\) for the first blow-up. Apply the perturbation again to the second blow-up with \(\varepsilon_2>0\) chosen sufficiently small after \(\varepsilon_1\). The second centres lie generically off the first exceptional divisors, so the new crepant coefficients are still zero. The resulting pair \((B',\Delta_{B'})\) is log Fano with \(J\)-invariant boundary.

\emph{The split conic on \(B'\).}
Let \(E\) be the sum of the first and second exceptional divisors over the three poles. After canceling the common exceptional factors, the numerator and denominator of \(r\) become sections
\[
 G\in \Gamma\bigl(B',\mathcal O(2H_S+3T-E)\bigr),\qquad
 H_0\in \Gamma\bigl(B',\mathcal O(3T-E)\bigr).
\]
The sections have no common zero, and \(H_0=0\) is the strict transform of the union of the pole fibres. In a local trivialization substitute \(r=G/H_0\) and \(\delta=D/L\) into the split conic equation, then rescale each norm coordinate by \(LH_0\). We obtain
\begin{equation}\label{eq:fano-split-model}
 UV=D F W^2,\qquad F=L G(G+pP_0H_0)+p^2D H_0^2 .
\end{equation}
Here \(U,V\) are the rescaled coordinates and \(D,L\) come from the plane. Both terms of \(F\) have class \(5H_S+6T-2E\). Thus \(DF\) is a section of the square of the line bundle of class \(5H_S+3T-E\), as the split norm equation requires.

The graph construction will use the factors of \(DF\) one at a time. Each of the ten rulings \(x=j\) and \(y=j\), for \(1\leq j\leq5\), is transverse to every blow-up centre it meets, so its pullback is its smooth strict transform. On each ruling \(uL\ne0\) generically and \(r\) varies with \(t\), so \(Lr(r+pP_0)+p^2D\) cannot vanish identically there. We now check the smoothness of the central factor \(F\), which is needed for the corresponding blow-up in the graph construction.

\Needspace{8\baselineskip}
\begin{lemma}[The central divisor of the split norm]\label{lem:fano-central-factor}
Take general quadrics \(P,P_0\) over \(\QQ\) with coefficients integral at \(13\) and \(P\equiv A^2+C^2\pmod{13}\). Require \(P_0\) to be nonzero at the images of the intersections of distinct ruling factors of \(D\). On \(B'\) the divisor \(F=0\) of \eqref{eq:fano-split-model} is smooth.
\end{lemma}

\begin{proof}
\emph{Away from the strict pole fibres.}
On \(H_0L\ne0\), the equation is
\[
 Lr(r+pP_0)+p^2D=0.
\]
Differentiating with respect to the values of \(P,P_0\) gives \(L(2r+pP_0)\) and \(pLr\). At a zero of the equation where both vanish we have \(r=P_0=D=0\). Since \(P_0\) is nonzero at intersections of distinct rulings, just one ruling vanishes there, and the base differential \(p^2dD\) is nonzero.

Where \(H_0\ne0\) and \(L=0\), the restricted equation is \(p^2D=0\). The rulings meet \(L=0\) away from \(R\), and the independence of the local ruling equation from \(L\) and the pole parameter persists on the blow-up charts. Since \(j+j'\ne0\) for \(1\leq j,j'\leq5\), only one ruling vanishes at any such zero and its derivative along \(L=0\) is nonzero. Thus the incidence hypersurface in the product of the base open \(H_0\ne0\) and the parameter space of quadrics is smooth. Generic smoothness gives smooth fibres on this open for general quadrics.

\emph{At the strict pole fibres.}
Along the strict pole fibres \(H_0=0\), the numerator \(G\) is a unit, so \(F\) vanishes only at \(L=H_0=0\). In the \(L\)-chart of the second blow-up write \(h_1=Lh_2\). This gives \(H_0=h_2\) and \(G=e+Ph_2\). The equations \(L=0\) and \(h_2=0\) now define the second exceptional divisor and the strict pole fibre, respectively. Near their intersection we have
\begin{equation}\label{eq:fano-forced-stratum}
 F=L\cdot\text{unit}+p^2D h_2^2 .
\end{equation}
The \(L\)-derivative is a unit on this stratum, so \(F=0\) is smooth there.

We have obtained a nonempty Zariski open in the space of pairs of quadrics in characteristic zero. The integral choices for \(P_0\) and the choices for \(P\) over \(\ZZ_{(13)}\) with the required congruence are both Zariski dense. We can therefore choose the pair in the open.
\end{proof}

\subsection{The smooth split cover and its log boundary}\label{subsec:fano-boundary}

Where several factors of \(DF\) vanish, \(UV=DFW^2\) can be singular. Resolving the factors in order gives a chain of projective lines with one node for each vanishing factor. We choose the order so that exchanging \(U,V\) reverses the chain. At each blow-up, a small exceptional coefficient preserves the log Fano property.

\begin{proposition}[A log Fano compactification of the split cover]\label{prop:fano-split-pair}
Keep the base \(B'\) with its klt boundary \(\Delta_{B'}\) and ample anti-log canonical divisor. For the ten smooth ruling factors of \(D\) and the central factor \(F\) of Lemma~\ref{lem:fano-central-factor}, the split norm field of \eqref{eq:fano-split-model} has a smooth projective model \(f:Y\to B'\). It carries an effective rational boundary \(\Delta_Y\) for which \((Y,\Delta_Y)\) is klt and \(-\bigl(K_Y+\Delta_Y\bigr)\) is ample.
\end{proposition}

\begin{proof}
\emph{The ordered graph.}
Order the factors by taking the five \(x\)-rulings, then \(F\), then the five \(y\)-rulings in reverse order. Denote the corresponding sections of their line bundles by \(f_1,\ldots,f_{11}\). We take the graph of
\[
 U,\quad U/f_1,\quad U/(f_1f_2),\quad\ldots,\quad U/(f_1\cdots f_{11})
\]
in the corresponding projective line bundles. Begin with the bundle with coordinate \(U\). At step \(i\) blow up the current zero section over \(f_i=0\). Since the zero section is isomorphic to \(B'\) and \(f_i=0\) is smooth, the centre is smooth of codimension two.

Only the individual divisors \(f_i=0\) need to be smooth. Their union need not have normal crossings. To see this, work in a local trivialization and put \(\lambda=U/\prod_{\nu<i}f_\nu\) before the \(i\)-th blow-up. The node chart \(\lambda\mu=f_i\) has smooth total space because \(f_i=0\) is smooth. The other chart, with coordinate \(\lambda/f_i\), contains the new zero section, disjoint from the node and again isomorphic to \(B'\). Thus each vanishing factor adds one component and one node at the zero end of the fibre chain.

In the node chart the map to \(UV=DF\) is given by \(U=\lambda\prod_{\nu<i}f_\nu\), \(V=\mu\prod_{\nu>i}f_\nu\), and it extends on the two section charts using the projective coordinate \(W\). The graph is therefore a smooth projective model of the split field.

\emph{The boundary through the blow-ups.}
Let \(\mathcal D_i=(f_i=0)\) on \(B'\). For a sufficiently small rational \(c>0\), the effective boundary \(\Gamma=\Delta_{B'}+c\sum_i\mathcal D_i\) is klt and \(-\bigl(K_{B'}+\Gamma\bigr)\) is ample. Indeed, on a log resolution of the combined support all log discrepancies are positive at \(c=0\) and hence stay positive for small \(c\). Ampleness is open.

On the initial bundle \(f_0:Y_0\to B'\), write \(S_0^{(0)}\) and \(S_\infty^{(0)}\) for the two sections. The relative logarithmic differential \(dU/U\) gives
\[
 K_{Y_0}+S_0^{(0)}+S_\infty^{(0)}\sim f_0^*K_{B'} .
\]
Add the two sections to \(f_0^*\Gamma\), each with coefficient \(1-\epsilon\). For \(0<\epsilon<c\) the resulting pair is klt by the local product structure of the bundle and the disjointness of the sections. Its anti-log canonical class is the pullback of \(-\bigl(K_{B'}+\Gamma\bigr)\) plus \(\epsilon(S_0^{(0)}+S_\infty^{(0)})\). The sum of the sections is relatively ample, so the class is ample for sufficiently small \(\epsilon>0\).

At the \(i\)-th blow-up the zero section still has coefficient \(1-\epsilon\). The divisor over \(\mathcal D_i\) has coefficient at least \(c\), since the factor divisors share no components and the earlier blow-ups are isomorphisms over its generic point. The centre has codimension two, so the exceptional coefficient in the crepant pullback is at least \(c-\epsilon>0\). The negative of the exceptional divisor is relatively ample. Applying the perturbation of Section~\ref{subsec:fano-base} at each step, with the preceding coefficients fixed, gives the log Fano pair \((Y,\Delta_Y)\).
\end{proof}

\subsection{Descent and a smooth resolution}\label{subsec:fano-descent}

The order of the factors makes the involution reverse the graph coordinates. At a fixed point the reflection on the base and the swap in the fibre each contribute one tangent direction of eigenvalue \(-1\). This gives a transverse \(A_1\) singularity on the quotient.

\emph{The action on the graph.}
The action of \(J\) on the base exchanges the \(x\)- and \(y\)-rulings. In the numerator \(g_r\) the signs of \(u\) and \(N_h\) cancel. The common exceptional divisor is invariant, so \(G,H_0\) in their natural linearizations are invariant and \(F\) is preserved. Thus the combined action on the base and on \(U,V\) in \eqref{eq:fano-split-model} reverses the order of the factors. For \(0\leq i\leq11\), the graph coordinate \(U/\prod_{\nu\leq i}f_\nu\) goes to
\[
 \frac{V}{\prod_{\nu>11-i} f_\nu}
   =\left(\frac{U}{\prod_{\nu\leq11-i}f_\nu}\right)^{-1}.
\]
The sum of the factor divisors is twice the norm line, so the complementary coordinate bundles become dual after pullback by \(J\). Reciprocation is defined also at zero and infinity in their projective line bundles. It thus defines a regular involution of the whole graph.

\emph{Fixed divisors on the base.}
On \(B_0=S\times\PP^1_t\) the fixed locus is \(R\times\{-1,1\}\). The involution acts by \(-1\) on both normal directions to each curve, the directions from \(u\) and from the \(t\)-line. Blowing up either curve gives a pointwise fixed exceptional divisor because the action on the projectivized normal bundle is scalar. On the normal line to this divisor the action is \(-1\). The first centres over \(0,\infty\) are exchanged.

At the fixed pole \(t=-1\) choose an odd local pole parameter \(h\), differing from the previous one by a unit. In the \(u\)-chart, \(u\) changes sign while \(h_1=h/u\) and \(L\) are invariant. The second blow-up is along \((L,h_1)\). In both charts only the normal \(u\)-direction changes sign near the reflecting divisor, so its strict transform is still a reflecting divisor. The other second centres are away from the fixed base points and create no fixed points. The fixed locus on \(B'\) thus consists of the two reflecting divisors.

\emph{Fixed tangents on the split model.}
In local trivializations put \(z_i=U/\prod_{\nu\le i}f_\nu\) for \(0\le i\le11\), so \(z_0=U\). The involution exchanges \(\lambda=z_5\) and \(\mu=z_6^{-1}\) in their respective bundles. At a fixed point both are finite or both are infinite. The homogenized equation \(\lambda\mu=f_6=F\) excludes the latter possibility. Where both are finite, the graph relations recover all the other coordinates by multiplication alone,
\[
 z_i=\lambda\!\prod_{i<\nu\le5} f_\nu\quad(0\le i\le5),
 \qquad
 z_i^{-1}=\mu\!\prod_{6<\nu\le i}f_\nu\quad(6\le i\le11).
\]
Thus the middle chart \(\lambda\mu=F\) contains every fixed point, even where several factor divisors meet.

\Needspace{6\baselineskip}
Trivialize the \(\lambda\) line bundle near the fixed base point and use its \(J\)-translate for \(\mu\). Then \(J\) swaps \(\lambda,\mu\), and the equation becomes \(\lambda\mu=F'\) with \(F'\) invariant. Over each geometric fixed point of the base, the equations \(\lambda=\mu\) and \(\lambda^2=F'\) have a solution, including \(\lambda=\mu=0\) when \(F'=0\). The ambient \(-1\) eigenspace has dimension two, one direction from the base reflection and one from the swap. The differential \(d(\lambda\mu-F')\) is nonzero by smoothness and annihilates this eigenspace by invariance. Thus both directions lie in the tangent space of \(Y\).

Lift an eigenbasis of the cotangent space to local functions and take their invariant or anti-invariant parts. This gives equivariant \'etale coordinates. The two invariant coordinates parametrize the fixed locus, while \(w_1^2,w_1w_2,w_2^2\) in the two negative directions give an \(A_1\) surface singularity. Thus \(\bar X=Y/\langle J\rangle\) has transverse \(A_1\) singularities along a smooth locus of codimension two, and the quotient map is \'etale in codimension one.

\begin{mainproof}{Theorem}{thm:fano}
Sections~\ref{subsec:fano-field}--\ref{subsec:fano-product-index} give the diagonal and both degree sets on \(X_1^m\). To obtain a smooth model of Fano type, we descend the boundary of Proposition~\ref{prop:fano-split-pair} to the quotient \(\bar X\) and resolve its singularities.

Replace \(\Delta_Y\) by \((\Delta_Y+J^*\Delta_Y)/2\). Effectivity, positive log discrepancies and ampleness persist under averaging. The invariant boundary descends to an effective \(\QQ\)-Cartier boundary \(\bar\Delta\) on \(\bar X\). The quotient map is finite and \'etale in codimension one, so it pulls back \(K_{\bar X}+\bar\Delta\) to \(K_Y+\Delta_Y\). Thus \((\bar X,\bar\Delta)\) is klt~\cite[Proposition~5.20]{KollarMori} and its anti-log canonical class is ample by finite descent.

Blow up the singular locus of \(\bar X\). On a transverse slice this resolves the vertex of a quadratic surface cone. The ambient blow-up contributes twice the exceptional divisor to the canonical class. Since the cone has multiplicity two, adjunction cancels this contribution. We obtain a smooth projective crepant resolution \(\pi:X\to\bar X\) over \(\QQ\) with
\[
 K_X+\pi^*\bar\Delta=\pi^*(K_{\bar X}+\bar\Delta).
\]
Since \(\pi^*\bar\Delta\) is effective and the negative of the exceptional divisor \(E_X\) is \(\pi\)-ample, Section~\ref{subsec:fano-base} gives a log Fano pair \((X,\Delta)\) with \(\Delta=\pi^*\bar\Delta+sE_X\) for small positive rational \(s\). Thus \(X\) is of Fano type. Since \(\pi\) is crepant, \(-K_X\) has degree zero on the exceptional curves. Hence \(X\) is not Fano.

\emph{The degree sets and the diagonal.}
The models \(X_1\) and \(X\) have the same function field and share an open containing the image \(o\) of \(y_0\) (Section~\ref{subsec:fano-field}). Proposition~\ref{prop:invariance} transports the generic Chow equality and the pointed witness degrees from \(X_1^m\) to \(X^m\). The birational map also preserves parametrization degrees in both directions. Thus Section~\ref{subsec:fano-product-index} gives an integral diagonal on \(X^m\) over \(\QQ\) and, for every \(m\geq1\) and every extension \(F/\QQ\),
\[
 \DR(X_F^m;F,o_F^m)=\Dunir(X_F^m;F)=2^m\ZZ_{>0}.
\]
The degree-two parametrization of \(X\) still sends \(y_0\) to \(o\). By Proposition~\ref{prop:invariance}\textup{(3)}, every point with a rational lift to this parametrization is \(R\)-equivalent to \(o\). Taking products gives the formula for every comparison point in the theorem.

Finally, put \(\Delta_m=\sum_{j=1}^m\operatorname{pr}_j^*\Delta\). A product of log resolutions shows that \((X^m,\Delta_m)\) is klt. Its anti-log canonical class is ample as the sum of the pullbacks of \(-\bigl(K_X+\Delta\bigr)\) from all factors.
\end{mainproof}

\subsubsection*{Acknowledgements.}
I used OpenAI's ChatGPT to explore mathematical arguments and help prepare the manuscript. I take full responsibility for the mathematics and the final text.

\begingroup
\small\raggedright\setstretch{1}

\endgroup

\enlargethispage{\baselineskip}
\bigskip
\noindent\textsc{Nuno Filipe Cardoso}\\[2pt]
\textit{Email address:} \href{mailto:nuno.caardoso@gmail.com}{\texttt{nuno.caardoso@gmail.com}}

\end{document}